\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,hmargin=1.19in,top=1.09in,bottom=1.05in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\definecolor{refcolor}{rgb}{0.08,0.22,0.32}
\usepackage[colorlinks=true,linkcolor=refcolor,urlcolor=refcolor,citecolor=refcolor,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Polynomial inverse theorems for the Gowers norms in every characteristic},pdfauthor={Dogukan Arisan},pdfsubject={Additive combinatorics and higher-order Fourier analysis},pdfkeywords={Gowers norms, finite fields, partition rank, polynomial phases}}
\allowdisplaybreaks[1]
\newcommand{\F}{\mathbb F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cod}{\operatorname{codim}}
\newcommand{\one}{\mathbf 1}
\newcommand{\test}{\mathcal C}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\title{Polynomial inverse theorems for the Gowers norms in every characteristic}
\author{Dogukan Arisan\thanks{Carnegie Mellon University, Pittsburgh, Pennsylvania, USA.}}
\date{16 December 2026}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Polynomial inverse theorems for the Gowers norms in every characteristic\par}
\medskip
{\large Dogukan Arisan\par}
{\itshape Carnegie Mellon University\par}
\smallskip
{\small 16 December 2026\par}
\end{center}

\begin{abstract}
We propose a polynomial inverse bound for the Gowers norms over finite
prime fields. For each fixed prime $p$ and order $s\ge2$, the proposed
bound gives correlation at least $c_{p,s}\delta^{C_{p,s}}$ with a
circle-valued polynomial phase of additive degree at most $s-1$
whenever a $1$-bounded function on $\mathbb F_p^n$ has $U^s$-norm at
least $\delta$. The central problem is to correct permutation defects
in a family of multilinear forms using a common list of factors.
We filter equivariant cochains by products on disjoint sets of
variables. Repeated factors give divided powers, and the degree-two
calculation isolates a binary exchange term for ordinary symmetry.
A rectangle argument tests this term against derivatives of the
original function. A separate argument using repeated directions
then gives the additional symmetry required for integration in small
characteristic.
\end{abstract}

\section{Introduction}\label{intro}
Let $p$ be prime and put $V=\F^n$. Write $\T$ for the circle,
$e(t)=\exp(2\pi i t)$ and $e_p(a)=e(a/p)$ for $a\in\F$. All
averages are normalized. For $f\colon V\to\mathbb C$ and $P\colon
V\to\mathbb R/\mathbb Z$ set
\[
 \Delta_h f(x)=f(x+h)\overline{f(x)},\qquad
 D_hP(x)=P(x+h)-P(x).
\]
The Gowers norm of order $s\ge2$ is defined by
\[
  \|f\|_{U^s}^{2^s}
    =\E_{x,h_1,\ldots,h_s\in V}\Delta_{h_1}\cdots\Delta_{h_s}f(x).
\]
We call $P$ a polynomial of additive degree at most $s-1$ if
$D_{h_1}\cdots D_{h_s}P(x)=0$ for all $x,h_1,\ldots,h_s$.
For such a polynomial, $e(P)$ has $U^s$-norm one. The inverse
problem asks how much of one such phase can be detected in a
function with large $U^s$-norm.

\begin{thm}[Proposed polynomial inverse bound]\label{main}
For every prime $p$ and integer $s\ge2$ there are constants
$c_{p,s}>0$ and $C_{p,s}>0$ with the following property.
Let $0<\delta\le1$. If $f\colon\F^n\to\mathbb C$ satisfies
$|f|\le1$ and $\|f\|_{U^s}\ge\delta$, then there is a polynomial
$P\colon\F^n\to\mathbb R/\mathbb Z$ of additive degree at most
$s-1$ such that
\[
                  \left|\E_x f(x)e(-P(x))\right|
                        \ge c_{p,s}\delta^{C_{p,s}} .
\]
\end{thm}

The constants are independent of $n$. No uniformity in $p$ or $s$
is asserted. The argument below is a proposed proof. Its dependence
on the simultaneous symmetry calculation is made explicit in
Corollary~\ref{scalar-sym} and Section~\ref{sec:closing}.

\par\noindent\begin{minipage}{\linewidth}
\small\tableofcontents
\end{minipage}\par

\subsection{Background and scope}
The qualitative theorem of Tao and Ziegler \cite{TZ} gives a
positive correlation depending on $p,s,\delta$. The range of the
phase is important. Berger, Sah, Sawhney and Tidor \cite{BSST} show
that when $s\ge p+2$ the qualitative conclusion can fail if the
phase is required to be $e_p(Q)$ for an $\F$-valued polynomial $Q$
of degree at most $s-1$.

For $s=2$ the polynomial dependence follows from Parseval. At
order three the relevant additive input is the polynomial
Freiman--Ruzsa theorem, in the form of an affine approximation to
a map with many additive quadruples \cite{GGMT,GP,M3}. At order
four Tidor \cite{T} obtained quantitative bounds in low
characteristic, and Green and Peluse \cite{GP} give a polynomial
bound. In higher orders Mili\'cevi\'c \cite{M3} gives a
quasipolynomial bound for $p\ge s$. The preprint of Anonymous
\cite{H} gives a polynomial bound in that range by combining a
tensor induction with affine approximation. Our question is
whether one can retain the polynomial dependence when $p<s$.

\subsection{The cost of symmetry}
Put $d=s-1$ and $L=1+\log_p(1/\delta)$. For a polynomial bound
one can afford a loss $O_{p,d}(L)$ in the negative logarithm of
the correlation. An additional factor of $\log(2+L)$ in a rank
estimate passed to the exponent would already exceed this budget.

The derivative argument gives an approximately symmetric
$d$-linear form $M$. Each transposition changes $M$ by a sum
of $O_{p,d}(L)$ products on complementary nonempty sets of
slots. For $p>d$ one can average the translates of $M$ over
the symmetric group. For $p\le d$ the order of this group vanishes
in the field. The substitute for averaging in this paper is an
induction that permits a parameter space of unrestricted dimension.
It is essential to produce one list of factors for the entire
parameter space. Separate lists of size $O(L)$ for $O(L)$
parameters could have total size of order $L^2$.

The first exceptional case illustrates the issue. In characteristic
two let $B$ be a symmetric bilinear form. The expression
\[
     B(x,z)B(y,w)+B(x,w)B(y,z)
\]
is a possible difference between two translates of a four-linear
form fixed by permutations of its last three variables. The
difference has partition rank at most two, even when $B$ has
arbitrarily large rank. In higher even arity the same expression
is replaced by a sum over separating bipartitions
\eqref{eq:shuffle}. The analysis must retain information about the
original function to control the rank of the form occurring on
one half.

\subsection{Structure of the argument}
There are three inductions. We describe their order to distinguish
the algebraic inputs from the steps that use lower-order inversion.

\paragraph{Tensor estimates.}
Sections~\ref{hex:section}--\ref{sec:fit} give common factors for
a pencil of multilinear forms, free coordinates for their ideals,
and an affine fit to a table of tensors. The two uses of this
argument later are Corollary~\ref{hex:reg} for symmetry and
Proposition~\ref{hex:fit} for the passage from many derivatives
to one tensor. The proof of the mean matrix rank estimate used
in the fit is in Appendix~\ref{hex:app:mean}. This induction uses
the comparison of partition rank with analytic rank \cite{CY}.
It has no inverse theorem as an input.

\paragraph{Simultaneous symmetry.}
Sections~\ref{sec:sym}--\ref{sec:close-sym} work with products of
symmetric groups. Passing to a point stabilizer replaces the defect
by an array indexed by pairs. We ask when this array is the
difference of entries of a one-index array with a common list of
proper factors. A filtration records how many factors appear and
how many physical slots they occupy. The differential of a divided
power can vanish in the field even when the differential of the
underlying factor is nonzero. A larger block can supply a primitive
for such a power until that block would occupy the whole set of
slots. The resulting degree-two obstruction for the ordinary
action occurs only at $p=2$. A signed action at $p=3$ must also be
treated because stabilizers of selected indices involve signs.

\paragraph{Inversion.}
Sections~\ref{sec:compression}--\ref{sec:closing} use induction on
the order of the norm. We first prepare two estimates, one for
repeated directions and one for the binary exchange term. In the
application their order is reversed. The rectangle argument
controls the binary source, then repeated directions give an
integrable form. Finally we fit the derivative table, apply the
cube estimate and integrate. The last invocation of scalar
inversion has order $s-1$.

\paragraph{Reading the proof.}
The distinction between an individual tensor and a linear family
is essential at three steps. The common factors in
Proposition~\ref{hex:cap} must work for a whole pencil.
Lemma~\ref{lem:family-lifts} specifies how to lift diagrams
without making an independent choice for each parameter after
passage to a limit. Finally, the exceptional-source test in
Section~\ref{sec:close-sym} requires a primitive on the kernel of
one linear map. The polarization identity \eqref{eq:polar-primitive}
is used there before taking any quotient. The remaining analytic
argument uses the resulting estimate \eqref{small-source} for a
single tensor.

\section{Rank, cube tests and integration}\label{sec:tools}
Except for the limiting construction beginning in
Section~\ref{sec:sym}, unqualified vector spaces are
finite-dimensional over $F=\F$. Implicit constants may depend on
the prime and all fixed arities. Write $[m]=\{1,\ldots,m\}$. A
slot is one argument of a multilinear form. The support of a
factor is the prescribed set of its slots.

A partition product is a product of two multilinear forms on
nonempty complementary sets of slots. The partition rank $\pr(M)$
is the least number of such products in a sum equal to $M$.
Write
\[
          b(M)=\E_h e_p(M(h)),\qquad a(M)=-\log_p b(M)
\]
for the bias and analytic rank, with $a(M)=+\infty$ at zero
bias. Averaging over one slot identifies the bias with the
probability that contraction in the other slots gives the zero
functional. In particular a nonzero one-slot form has bias zero.
For $m\ge2$ we use
$a(M)\le\pr(M)\le C_m a(M)$ by \cite{Lov,CY}.

For $|f|\le1$ and an $m$-linear form $T$, put
\[
 \test_m(f,T)=\E_{x,h}\Delta_{h_1}\cdots\Delta_{h_m} f(x)e_p(-T(h)).
\]
For $m\ge1$ this is nonnegative. Indeed fix $z=(h_1,\ldots,h_{m-1})$
and write $g_z=\Delta_{h_1}\cdots\Delta_{h_{m-1}} f$ with the
empty product of operators interpreted as the identity. Substituting
$y=x+h_m$ gives
\begin{equation}\label{eq:test-square}
 \test_m(f,T)=\E_z\left|\E_y g_z(y)e_p(-T(z,y))\right|^2 .
\end{equation}

\begin{lem}[Removing a rank error]\label{strip}
Let $m\ge2$ and $\pr(T-T')\le R$. Then
\[
  \test_m(f,T')\ge\big(p^{-R}\test_m(f,T)\big)^{2^m}.
\]
More generally take a $1$-bounded $G$ on $V$, $x_0\in V$, and
$1$-bounded weights $W_i$ independent of $h_i$. If
\[
 \rho=\left|\E_h G(x_0+\textstyle\sum_i h_i)e_p(-T(h))
                        \prod_i W_i(h_{\ne i})\right|,
\]
then $\test_m(G,T')\ge(p^{-R}\rho)^{2^m}$.
\end{lem}
\begin{proof}
For the first assertion choose a base point $x_0$ for which
the conditional average has modulus at least $\test_m(f,T)$.
On expanding the multiplicative derivatives, the full vertex
contributes $f(x_0+\sum h_i)$ with no conjugation. Assign each
other vertex to a weight indexed by a coordinate it misses.

To prove the weighted assertion replace $T$ by $T'$ and expand
each product in the error phase by the identity
\[
 e_p(ab)=p^{-1}\sum_{u,v\in F} e_p(ua+vb-uv).
\]
It follows by summing first over $v$. Absorb the sign of the
error into one of the factors. Each factor in a partition
product misses a coordinate, so the two resulting variable
phases are absorbed into weights. The total absolute mass
of the coefficients is at most $p^R$. Thus with
$D(h)=G(x_0+\sum_i h_i)e_p(-T'(h))$ the new weighted average
has modulus at least $p^{-R}\rho$ for some choice of weights.

Here is the Cauchy--Schwarz iteration including the orientation.
Double coordinates in order. At step $i$ the product of all
copies of $W_i$ is independent of $h_i$. Average in $h_i$ first,
drop this product by Cauchy--Schwarz on the other variables, and
write the squared inner modulus using two independent values
$h_i^1,h_i^0$, conjugating the copy with index zero. The copies
of every remaining $W_j$ still miss $h_j$. After $m$ steps this gives
\[
 (p^{-R}\rho)^{2^m}\le
 \E_{h^0,h^1}\prod_{\omega\in\{0,1\}^m}
        \mathfrak c^{m-|\omega|}D(h_1^{\omega_1},\ldots,h_m^{\omega_m}),
 \qquad \mathfrak c z=\overline z .
\]
Put $b_i=h_i^1-h_i^0$ and $y=x_0+\sum_i h_i^0$. The $b_i$
are uniform and independent of $h^0$, and $y$ is uniform.
The alternating sum of $T'$ at the vertices equals $T'(b)$
by multilinearity. The product of the $G$ terms is the
$m$-fold derivative at $y$. Thus the right side is
$\test_m(G,T')$.
\end{proof}

\paragraph{Integrable forms.}
For $k\ge1$ and a circle-valued polynomial $Q$ of degree at most $k$, write $\mathrm d^kQ$ for the $F$-valued tensor obtained by identifying the $k$th difference with an element of $\frac1p\mathbb Z/\mathbb Z$ and then identifying this group with $F$. Following \cite[Definition~3.1]{T}, a symmetric $k$-linear tensor is nonclassical symmetric if for $k>p$ it also satisfies
\[
 S(x^{[p]},y,\vec z)=S(y^{[p]},x,\vec z),
\]
where $x^{[p]}$ denotes $p$ copies of $x$. The extra requirement is vacuous through order $p$. These tensors are precisely the top differences of circle-valued polynomials of degree at most $k$ by \cite[Propositions~3.4 and~3.5]{T}.

In the weighted version of Lemma~\ref{strip} one may absorb an
integrable twist $\mathrm d^m Q$ into the full vertex by multiplying
$G$ by $e(-Q)$. All remaining polynomial phases belong to proper
vertices and hence to the weights. In an ordinary cube test the
exact identity is
\[
 \test_m(f,T)=\test_m\big(f\,e(-Q),T-\mathrm d^m Q\big)
\]
because the $m$th difference of $Q$ is constant in the base
point. We use this identity also for $m=1$.

\paragraph{Logarithmic parameters.}
If a test has value at least $p^{-L}$ and the rank error is at
most $C L$, Lemma~\ref{strip} retains a test of value at least
$p^{-2^m(1+C)L}$. In particular any bounded number of such
changes preserves linear dependence on $L$ in the exponent.

\section{Tensor estimates in arbitrary characteristic}\label{hex:section}

We adapt the tensor proofs in Sections 2--6.1 and
Appendices A--B of Anonymous \cite{H}, under the
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} license.
We modify both matrix compressions, extract polar coefficients
on distinct blocks and work with rectangular output matrices.
The separate-block interpolation and the rectangular argument
also draw on the earlier draft \cite{A}. No scalar inverse theorem
is needed here.

\subsection{Statements and order of induction}

All spaces are finite dimensional over $\F$. The prime $p$ and the
arity $d$ are fixed, with no relation between them. Constants may
depend on both. Put $W_I=\bigotimes_{i\in I}X_i^*$ and
$W_\varnothing=\F$. For a list $B$ of forms $b$ with nonempty
supports $J_b$, write
\[
 (B)_I=\sum_{b\colon J_b\subseteq I} b W_{I\setminus J_b},
 \qquad
 (B_{<I})_I=\sum_{b\colon J_b\subsetneq I} b W_{I\setminus J_b}.
\]
These are components of ideals in the formal polynomial ring on
$\bigoplus_i X_i$, in degrees at most one per slot. Relative rank is
the minimum partition rank in a coset modulo the indicated ideal.
On each singleton support we first replace the unary equations by
a basis of their span. Imposing these equations means restricting
each slot to their common kernel. The defining unaries are retained
in the ideal when we lift to the original product.

For each support $I$ of size at least two let $\Lambda_I$ have
one basis vector per listed generator on $I$, and denote by $b(a)$
the corresponding linear combination for $a\in\Lambda_I$.
The list is \emph{strong} at thresholds $L_I>0$ if on the product
left after imposing the unaries one has
\[
 \max_{a\in D}\ \min_{T\in(B_{<I})_I}\pr(b(a)-T)>L_I\dim D
 \qquad(0\ne D\le\Lambda_I).
\]
The lower generators in this formula are themselves restricted.
In particular the generator classes at $I$ are linearly independent
modulo the strict lower ideal. We call the $L_I$ slopes. They are
lower bounds, so a list satisfying higher thresholds may also be
used at lower ones. A sublist inherits strength at the same
thresholds, since omitting lower generators can only increase the
minimum. If a unary equation is omitted, restrict back to its kernel
to see this last assertion.

\begin{prop}[Common factors]\label{hex:cap}
For $d\ge2$ and a linear map $a\mapsto T_a$ from a label space
$\Lambda$ to $W_{[d]}$, one list of $O_{p,d}(\E_a\pr T_a)$ forms on
nonempty proper supports generates an ideal containing the image.
If $\dim\Lambda=b$ and $K\le\Lambda$ has any random law with
$\max_{a\in K}\pr T_a\le r$ almost surely, one fixed list of
$O_{p,d}(r)$ such factors captures $T(K)$ with probability at least
$p^{-O_{p,d}(1+b)}$.

In the deterministic assertion, given an initial ideal on proper
supports strong at sufficiently high fixed thresholds and maximum
relative rank $r$, it suffices to adjoin $O_{p,d}(r)$ factors.
\end{prop}

\begin{prop}[Free coordinates]\label{hex:free}
For sufficiently large fixed thresholds, a strong list on proper
supports admits the following decomposition for every $I\subseteq[d]$.
Take $E_J$ to be the span of lifts of a basis of the
generator classes on $J$ modulo $(B_{<J})_J$ and $R_J$ a linear
complement to $(B)_J$ in $W_J$. Multiplication gives an isomorphism
\[
 \bigoplus_{\mathcal P}
 \left(\bigotimes_{J\in\mathcal P} E_J\right)
 \otimes R_{I\setminus\bigcup_{J\in\mathcal P} J}
 \ \longrightarrow\ W_I .
\]
Here $\mathcal P$ runs over unordered collections of pairwise
disjoint generator supports in $I$, including the empty collection.
The choices of lifts and complements are arbitrary.
\end{prop}

\begin{prop}[Simultaneous interpolation]\label{hex:chart}
For an integer $r\ge0$, let at most $r$ equations per index $e$ be given, each multilinear
on some nonempty subset of $[d]$, including possibly $[d]$.
Put $U=\bigotimes_{i=1}^d X_i$. There is a random linear map
$\psi_e\colon U\to U$ such that the partial contraction
$(E\otimes 1_{I^c})\psi_e$ vanishes for each equation $E$ on $I$.
It sends a pure input to a sum of $O_d(1)$ pure tensors. For every
extra slot $Y$ and every $(d+1)$-linear form $T$,
\[
  \pr\bigl(T-T\circ(\psi_e,1_Y)\bigr)\ll_{p,d} r .
\]
For any fixed $m$ and any joint law of $m$ pure inputs independent
of the index and map randomness, the conditional law of the $m$
outputs given $e$, using the same map, is bounded on every event
by $p^{O_{p,d,m}(1+r)}$ times one probability law independent of $e$.

More precisely, with $t_j^2=0$ and $t_J=\prod_{j\in J}t_j$,
one may take
\[
 \psi_e\Big(\bigotimes_j x_j\Big)
   =[t_{[d]}]\bigotimes_{j=1}^d
      \left(a_j+t_jx_j+\sum_{\varnothing\ne J\subseteq[d]}
                  t_J c_{j,J}(x_J)\right).
\]
For each realization the $a_j$ are fixed. The maps $c_{j,J}$
are multilinear in the indicated inputs and for each $j$ their
images lie in one fixed subspace $N_j\le X_j$ of dimension
$O_{p,d}(r)$.
\end{prop}

We follow the induction of \cite[\S1.2]{H}. At arity $d$ we first
prove Proposition~\ref{hex:free} with the marked coefficient estimate
below, using common factors and interpolation only at lower arities.
We then prove Proposition~\ref{hex:cap} at $d$ and finally
Proposition~\ref{hex:chart} at $d$. We refer to the interpolation map as a chart. The proof needs
the specific expansion in square-free auxiliary parameters given
in Section~\ref{sec:chart}. We use
$\pr T\ll_d-\log_p\E e_p(T)$ for scalar multilinear forms on at
least two slots, by \cite[Theorem~1.1]{CY}. The bias is a
zero-contraction probability by averaging in one argument.

The kernel of restriction to a product of subspaces
is generated by unaries in the annihilators of those subspaces,
as follows by tensoring splittings. Grouping by bases of these
annihilators costs at most one partition product per unit of total
codimension on two or more slots. Write $\mathrm{Det}_d$ and
$\mathrm{Ran}_d$ for the deterministic and random conclusions of
Proposition~\ref{hex:cap}, respectively.

\section{Matrix compression and free coordinates}\label{hex:start}

At one slot independent linear forms are ordinary coordinates.
For the chart let $A_e$ evaluate the equations, and draw $r+3$
independent uniform vectors. Condition on their images spanning
$\operatorname{im} A_e$. A union bound over nonzero functionals
on that image gives failure probability at most $p^{-3}$.
Choose a linear section $s_e$ of $A_e$ on its image with values
in the span of the draws. Then $1-s_eA_e$ is a projection to
the desired kernel, and its difference from the identity has rank
at most $r$. For domination use unconditioned draws and subtract
a fresh uniform linear combination of them for each query. Given
the inputs and the successful draws, the chance to match all $m$
prescribed subtractions is at least $p^{-m(r+3)}$. For $r=0$
use the identity. This is the asserted expansion with zero
anchor and correction $-s_eA_e$ for $r>0$, zero otherwise.

On two slots freeness reduces to unary coordinates. For the matrix
step of \cite[\S2]{H} use the following version of
\cite[\S3, Lemma~5]{A}. For a matrix pencil of maximum rank $v$
over $\F$, let $g$ be its generic rank over the function field of
the labels. Over a grid $\mathbb F_q$ in a field extension, a nonzero
$g$-minor has mean multiplicity at most $g/q$. Indeed the general
bound for degree $D$ is $D/q$, by the leading coefficient induction
in the proof of Lemma~\ref{hex:pencilrankcompare} in the appendix. At a matrix of rank $s$ the multiplicity is
at least $g-s$, by reducing the specialized matrix. Thus $g\le2v$,
and some matrix $L$ over $\mathbb F_{p^3}$ has rank
$s\ge(1-p^{-3})g$. In bases adapted to $L$, a nonzero residual
minor of size $t$ outside its row and column spaces gives a nonzero
$(s+t)$-minor of $uL+M$ for the generic matrix $M$, by its coefficient
of $u^s$ in a formal variable $u$. The matrix $uL+M$ is still in the
extended pencil, so the residual generic rank is at most $g-s$.
Expand the label of $L$ in an $\F$-basis of $\mathbb F_{p^3}$.
The three component labels belong to the base label space. Their
matrices have combined row and column dimension at most $6v$.
After scalar extension these spaces contain both supports of $L$.
Quotienting by them thus leaves maximum rank at most
$g/p^3\le 2v/p^3\le v/4$ over $\F$. The random subspace argument
below applies with three labels per halving.

For a preexisting unary ideal perform this argument on its kernel,
lifting the new unary factors afterward. At each halving take labels
in the given subspace. Their row and column spaces are determined
from the ambient pencil. Thus Section~\ref{hex:scaleiteration} applies
already in this base case.

\paragraph{The square-free syzygy criterion.}
Write $R=\operatorname{Sym}(\bigoplus_i X_i^*)$ and let
$A=F[y_1,\ldots,y_b]$ act on $R$ by $y_i\mapsto g_i$, with the
support multidegree of $g_i$ assigned to $y_i$. All degrees considered
belong to the coordinatewise downset of $(1,\ldots,1)$.
Choose homogeneous lifts $E\subset R$ of a vector-space basis of
$R/(g)$. The multiplication map $A\otimes_F\langle E\rangle\to R$
is onto by induction on degree. With $N$ its kernel, the exact
sequence obtained by tensoring with $A/A_+=F$ identifies
$N/A_+N$ with $\operatorname{Tor}_1^A(F,R)$, since the free source
modulo $A_+$ maps isomorphically to $R/(g)$. The polynomial-ring
Koszul resolution computes the latter group as first syzygies
$\sum_i g_i a_i=0$ modulo sums of the relations with entries
$g_k b,-g_i b$ in positions $i,k$. If this homology vanishes in the downset
then $N$ is zero there. Otherwise take a nonzero homogeneous element
in a least total degree, so it cannot come from $A_+N$.
Conversely the resulting coordinate expansions turn the Koszul
complex in those degrees into the corresponding pieces of a direct
sum of copies of the polynomial-ring complex. This gives the
syzygy criterion in both directions. In particular powers of the
coordinate ideal and ideals generated by sublists have their ordinary
monomial descriptions in those degrees. For disjoint sublists $O,N'$
this gives $(O)\cap(N')=(O)(N')$ there. On grouping one basis
variable for each support in a square-free monomial, its coefficient
class modulo the unused variables is tested separately for every
choice of the individual basis indices.

\paragraph{Regularization and its cost.}
We use the following accounting throughout
Sections~\ref{hex:start} and~\ref{hex:pack}. Fix desired working
thresholds for the proper supports. Increase thresholds at smaller
sizes, proceeding from larger sizes downwards, so that the strict
lower list of a grade meeting these requirements at all smaller
sizes satisfies the strong-start hypothesis of the deterministic
capture theorem at that grade. These are calls on fewer than $d$
slots. All constants in this paragraph may depend on these fixed
working thresholds.

After imposing the unaries, select a failing grade of smallest
size. Some $t$-space of labels there has maximum relative rank
at most the working threshold times $t$. By relative deterministic
capture on that support, $O_{p,d}(t)$ new factors on strict subsets
put every member of the $t$-space in the enlarged lower ideal.
Adjoin these factors and remove those $t$ labels in a basis adapted
to the space. Impose new unaries and restart with the smallest
failing size. Zero classes and dependencies are included as
failures. The effective ideal on the original product only increases,
since a restriction lifts modulo its defining unaries. The vector
of live nonlinear dimensions in decreasing order of support size
decreases lexicographically at each step. In particular each
normalization terminates.

Here is the cumulative estimate for repeated normalizations.
Suppose initially we restrict to a product of codimension $c$
and supply $a$ additional generators in total. At grade $I$ let
$z_I$ be the dimension of the kernel on the \emph{original} labels
modulo the final strict lower ideal, including all restrictions.
Write $z=\sum_{|I|\ge2}z_I$. At every stage retain representatives
from the original list first when choosing a basis modulo the
current strict lower ideal. The kernels on original labels increase.
If $b_I$ nonoriginal labels have ever been added in a grade, at most
$b_I+z_I$ dimensions can have been removed there. Indeed at least
$\dim\Lambda_I-z_I$ independent original classes remain. A removal
at one grade produces only a bounded multiple of that many additions
in strictly smaller grades. Descending in size bounds all new
generators, including additional unary restrictions, by
$O_{p,d}(a+z)$. The same estimate holds when a bounded number of
additional partners per newly lost original direction is supplied
between normalizations, since these constitute $O_{p,d}(z)$ more
inputs. Such a process stops if it continues only on a strict
increase of an original kernel.

Suppose now that the original list has slopes $L_I$. Each vector
of the lost subspace at $I$ has original relative rank
$O_{p,d}(c+a+z)$. Indeed, lift its final expression in the strict
lower ideal, retaining original lower factors for free. Group by
each new factor and each defining unary to pay once per factor
or dimension, regardless of the number of original labels.
The slope inequalities give
\[
 z\le C(c+a+z)\sigma,\qquad
 \sigma=\sum_{2\le |I|<d}L_I^{-1}.
\]
Here $C$ is independent of the original slopes. Taking these
slopes sufficiently high absorbs $C\sigma z$. With an arbitrary
initial list the unsimplified $O_{p,d}(a+z)$ count still applies.

\subsection{The marked estimate}\label{hex:coeffstep}
Distinguish one slot $j$. A row missing $j$ is \emph{scalar}
and a row containing $j$ is \emph{marked}. Degree is the size of the
support. In this subsection all generators are on proper supports.

\begin{lem}[Marked coefficients]\label{hex:marked}
Let the original list be strong at sufficiently high slopes $L_I$.
Let $H_i$ be all marked rows of maximal marked degree $h\ge2$,
$S$ the scalar list and $V$ the remaining marked rows. Scalar
degrees up to $d-1$ are permitted. Let $Y_i\le X_i$ have total
codimension $c$, and write $Y$ for their product. Suppose on $Y$
that
\[
  \sum_i H_iP_i\in (S,V)_{[d]}+E,\qquad \pr E=w ,
\]
with $P_i$ multilinear on the complementary slots. For a support
$I$ of the $H_i$, form the coefficient tensor
\[
 P^I(u,y)=\sum_{i:\,\operatorname{supp} H_i=I}u_i P_i(y_{I^c})
\]
on a single label slot $u$ and the physical slots $Y_k$, $k\notin I$.
Let $v$ be the sum over $I$ of the relative partition ranks of these
tensors modulo the original scalar generators on subsets of $I^c$,
restricted to $Y$. Multipliers of these generators may involve
the label slot. Both $v$ and $w$ are measured on $Y$ before any
further restrictions. Then, with $\sigma$ as above,
\[
             v\ll_{p,d} w+c\sigma .
\]
The constant is uniform in the slopes above their thresholds.
\end{lem}

We prove this estimate and freeness jointly, following
\cite[\S3, (M)]{H}. The domain in the estimate matters. If $H$ is
a nonsingular bilinear form of rank $n$ and $P$ is a nonzero linear
form on a third slot, imposing $P=0$ gives $w=0$, $c=1$. The
coefficient tensor has rank zero there, whereas its ambient rank
one cannot be bounded uniformly by $O(1/(n-1))$ at slope $n-1$.

\begin{proof}[Proof of Lemma~\ref{hex:marked} and the coordinate induction]
Induct at fixed arity $d$ on $h$. Without marked rows tensor the
lower-arity assertion with the free slot. A full-support generator
on the remaining slots has only constant multipliers in the top
degree, so its independence modulo the lower generators suffices.
The same observation handles full-support generators in any proper
subgrade. For marked degree one use independent unary coordinates.

To justify removing original unaries, let $U_i$ be their joint kernel
in slot $i$. Restrict first to $\prod U_i$ and then to
$\prod(U_i\cap Y_i)$, of codimension at most $c$ inside $\prod U_i$.
For coefficients, lift back to $Y$ by a section in each complementary
slot. Restoring a restricted scalar generator to its original
restriction on $Y$ costs only the defining unaries of $U_i\cap Y_i$
inside $Y_i$. Every such unary on a coefficient slot is in the
span of original scalar unaries, so this costs zero in relative
rank. For freeness, filter by the ideal of the independent unaries.
Its associated graded ring is a polynomial extension of the
restricted ring, by a choice of complementary coordinates. The
least unary order of a putative relation between coordinate
monomials would contradict independence on the kernel. This also
justifies lifting after subsequent unary restrictions.

\paragraph{One factor in the old ideal.}\phantomsection\label{hex:oldside}
We first establish an auxiliary assertion. Let $X$ be of partition
rank $e$ on $2\le m\le d$ slots and belong to the ideal of an old
strong list on proper supports there. If $m=d$ assume its marked
degrees are $<h$. At sufficiently high entering slopes, $X$ is a sum
of $O_{p,d}(e)$ partition products each with a whole factor in the
old ideal on its side.

From each product in a shortest presentation append the side
missing $j$ if $m=d$, and either side otherwise. Normalize jointly.
No larger marked degree is introduced, since any new factor has
support inside the grade being replaced. The preceding inner step
gives free coordinates for $m=d$, and the outer induction suffices
for $m<d$. Take the actual surviving old rows first as variables
$O$ and call the remaining variables $N$, including extra deleted
unaries on lifting. The loss estimate at $c=0$, $a=e$ gives
$O_{p,d}(e)$ lost old directions and $|N|=O_{p,d}(e)$.

In a presentation by old generators, grouped with one multiplier
per old basis label, write each lost row $g=g_O+g_N$ with
$g_O\in(O)$, $g_N\in(N)$. The difference $g_N=g-g_O$ is itself
old. Set aside the $g_N$ terms as $R_o\in(N)$, so $X-R_o\in(O)$.
In the short presentation split each appended side the same way.
Set aside the $(O)$ parts times their opposite sides as $R_s\in(O)$,
so $X-R_s\in(N)$. The two set-aside sums have the required form.
Now
\[
             X-R_o-R_s\in(O)\cap(N)=(O)(N).
\]
Group the last expression by the $O_{p,d}(e)$ variables in $N$.
Each multiplier belongs to $(O)$, and proper support makes the
opposite side nonempty. This proves the auxiliary assertion.

\paragraph{Preparing the relation.}
Change each coefficient tuple by a member of its original scalar ideal
so as to realize the minimum defining $v$. Transfer the discarded
pieces to the scalar terms of the relation. Append the side missing
the index in each
product of the minimizing tuple presentations and the side missing
$j$ in each error product. These are all scalar. Cleaning with
$a=O(v+w)$ leaves $z$ lost original directions as above. Apart from
surviving highest marked rows $H'_i$, the working list $B$ has
smaller marked degree. Quotient by its marked rows and its literal
surviving original scalars. The relation becomes
\[
 \sum_i H'_i P_i=\sum_{\nu=1}^{O(z+w)} \gamma_\nu A_\nu,
 \qquad P_i,\gamma_\nu\in(B).
\]
Here the equality is in the indicated quotient. The $P_i$ are
now the coefficients after the inverse transpose basis change on
the high rows. They belong to $(B)$ since the appended sides lie
in its scalar ideal. On the right use one product per lost original
direction, including each lost high row, and one per original
error product. The first side $\gamma_\nu$ is the lost row or
the selected error factor. Each belongs to $(B)$ by normalization
and lifting. The other side $A_\nu$ is its actual multiplier,
with no rank requirement. We work on the initially restricted
product, having included the extra unaries in $B$ on lifting.
The simultaneous list consisting of $B$ and $H'$ has the working
slopes. We only use freeness of $B$, already available since its
marked degrees are strictly smaller than $h$.

\paragraph{Comparing coefficients.}
Expand each coefficient $P_i$ and each $\gamma_\nu$ by one factor of
$B$, leaving its multiplier unexpanded. Terms with a quotiented
factor vanish. In $P_i$ any such factor was an original scalar
and can be set aside for free. At each order in the remaining
working variables, a displayed
disjoint collection $Q$ of scalar supports contributes one new
index slot per support. Denote the resulting coefficient on
the right by $S_Q$ and the coefficient of $H'_i$ by $p_{i,Q}$
(zero if $Q$ meets its support). In the associated graded ring for
the ideal of the remaining variables, the direct summand for $Q$
is the product of these label spaces tensored with the unused
multidegree modulo $(B)$, by the coordinate expansion. Thus the
coordinate comparison
\cite[\S3.3, (2)]{H} reads
\[
 S_Q-\sum_i H'_i p_{i,Q}\in(B_{\rm unused}).
\]
This means membership coefficient by coefficient in the \emph{full}
working ideal on the unused physical slots, including generators
killed by the quotient. It follows from the free monomial coordinates
for $B$. Put $q=z+w$. Initially $S_Q$ has partition rank
$O_{p,d}(q)$ in the displayed slots and the remaining physical
slots, since only the $\gamma_\nu$ side was expanded and its new
label is still on that side. We retain this property as the
displayed order increases.

If no high row can occur in this summand, $S_Q$ already belongs to
the unused ideal. Skip directly to advancing the order. Otherwise
there are between one and $d-h$ displayed slots. Use the lower
chart on these slots to kill every factor in a short presentation
of $S_Q$ supported entirely on displayed slots. At fixed displayed
inputs the resulting raw tensor has rank $O_{p,d}(q)$. Pure-label
sides vanish by partial contraction, and all remaining products
retain two nonempty physical sides on each of the boundedly many
pure terms. The ideal membership survives, since its generators
are independent of all displayed inputs.

If more than $h$ physical slots remain, apply the smaller-arity
marked estimate to these raw slots with $c=0$, imposing working
unaries for free. Their sublist has the requisite slopes. This
bounds each high-label tuple of charted coefficients modulo the
working scalar ideal on the remaining coefficient slots. If
exactly $h$ physical slots remain, keep one displayed slot live and
fix the others. The resulting combinations of $H'_i$ have relative
rank $O_{p,d}(q)$ modulo the strict lower working ideal at their
support. They run through a linear image, so the working slope
bounds its dimension by $O_{p,d}(q)$. This is precisely a matrix
bound on the high label and the one live slot.

Restore the other displayed inputs one at a time. Immediately
before restoring $u$, the current coefficient tensor has at least
two and at most $d-h$ slots. Its scalar ideal is on proper supports
since the high-label slot is present. For fixed outer inputs the
pencil in $u$ has maximum relative rank $O_{p,d}(q)$ by the preceding
step. Apply lower-arity deterministic capture with this strong
initial scalar ideal. The multiplication map from complementary
multiplier spaces onto the enlarged ideal component admits a linear
section. Composing with the pencil gives, modulo the scalar ideal,
\[
                p(u,t)=\sum_{D\in\mathcal D}
                    D(t_{I_D})M_D(u,t_{I_D^c}),
       \qquad |\mathcal D|\ll_{p,d}q ,
\]
where $\mathcal D$ is the list of new factors. This is a rank
bound with $u$ restored. When $q=0$ one may instead test on basis
tuples and use linearity of the ideal. Undo the chart at cost
$O_{p,d}(q)$ by grouping the nondisplayed coefficient slots as one
extra slot. Splitting this slot back into its constituents preserves
each resulting cut.

\paragraph{Advancing the displayed order.}
For each high support we now have a lift $p^\sharp_{i,Q}$ of the
tuple modulo the unused scalar ideal with rank $O_{p,d}(q)$.
Subtract it on the left and subtract $\sum_i H'_i p^\sharp_{i,Q}$
from $S_Q$. Substituting the whole tuple of forms for the high
label preserves every partition cut. The resulting right coefficient
has rank $O_{p,d}(q)$ and lies in the full unused working ideal.
There is at least one displayed slot, so even a generator filling
all remaining physical slots is properly supported for this
application. Apply the one-old-side assertion with these physical
generators and the displayed slots. At equal effective arity $d$
all displayed supports were unary and all remaining marked
generators have degree $<h$. The slot $j$ is still available.
This is the only same-arity invocation.

On the right expand only the ideal side of each product by one
more generator, grouping by its grade. The opposite side is
untouched and the expanded side has a new label, so the rank
bound persists at the next order. On the left expand residual
coefficients in the unused scalar ideal. Discard terms with killed
generators, recording each discarded original scalar on the
coefficient side for reconstruction. These operations preserve
the relation in the quotient. There are at most $d$ orders and
boundedly many patterns. Substituting actual generators for each
displayed label replaces one slot of a cut by its entire nonempty
support. Including the discarded scalar terms for free and restoring
the lost high rows by index slices gives $v\ll_{p,d}w+z$.
Here are the thresholds in order. First take the preceding
inner and outer thresholds for the cleanup in the one-factor
argument. Choose its entering slopes large enough for that cleanup
to lose $O(e)$ rows. Choose the working slopes for the relation
above these and every smaller-arity requirement. Finally, the loss
inequality has the form $z\le C(c+v+w+z)\sum_I L_I^{-1}$ and
$v\le C'(w+z)$ with $C,C'$ now fixed. Take the original slopes with
$C(1+C')\sum_I L_I^{-1}<1/2$ and absorb, as required.

With $w=c=0$ all the top marked coefficients are in the scalar
ideal. Transfer them to the scalar rows by the two-row Koszul
relations. The previous inner step handles the remaining relation.
The syzygy criterion gives freeness. This also
proves the assertion for any choice of lifts, since changing a
generator by a lower-ideal term preserves the slopes and ideal.
\end{proof}
\paragraph{Conclusion of the coordinate induction.}
\phantomsection\label{hex:fulloldside}
This proves Proposition~\ref{hex:free} at arity $d$.
The one-factor presentation in Section~\ref{hex:coeffstep} now
holds for every strong proper list at that arity, since we may use
the completed coordinate result after adjoining the factors
missing the distinguished slot.

\section{Common factors for tensor pencils}\label{hex:pack}
Fix $d\ge3$. We prove Proposition~\ref{hex:cap} using
Proposition~\ref{hex:free} at arity $d$, and common factors and
interpolation at strictly smaller arities. The argument applies
in every square-free physical grade. For a pencil $h\mapsto T_h$
and a fixed ideal $\mathfrak a$ on proper supports, write
$\pr_{\mathfrak a}$ for relative partition rank. The basic step
starts with a prescribed bound $v$ on the maximum relative rank
over a subspace of labels. It enlarges the fixed ideal to give a
bound $v/2$ on the same subspace. We keep track of which label
values are needed to reconstruct the enlargement. This will also
prove the assertion about a random subspace.

A packing $P$ is a collection of pairwise disjoint nonempty subsets of
$[d]$. A term supported on $P$ lies in
\[
 \left(\bigotimes_{I\in P}U^I\right)\otimes
 \left(\bigotimes_{j\notin\cup P} X_j^*\right),\qquad U^I\le W_I .
\]
The spaces $U^I$ may depend on the parameter $h$. Their dimensions
are bounded in the construction. Replacing each $U^I$ by a formal
label space for a basis of its factors gives one tensor slot for every
$I\in P$ and one ordinary slot for each unused physical variable.
Substitution of the basis forms reconstructs the original term.
In what follows the native space of an occupied block $I$ means $W_I$,
and its native support means the mode support inside $W_I$, equivalently
the image of the complementary flattening. A strict subblock is a
nonempty proper subset of $I$. Put $\Phi(P)=\sum_{I\in P}(d+1)^{d-|I|}$. There are finitely
many types at fixed $d$. In particular, moving to a proper nonempty
subblock of one occupied block or adding a disjoint occupied block
strictly raises $\Phi$.

\subsection{Regularization and competing partitions}
A triangle refers to the labels $h,a,h+a$ of the pencil. The
fixed ideal is chosen for the whole pencil on the label subspace
being tested. A moving support may depend on a single label, and
the auxiliary deletions within a comparison may depend on the
entire triangle. Before each stage impose the unaries of the fixed
ideal. There are two distinct normalizations. Inside a comparison
we normalize to \emph{working} slopes fixed using only the preceding
coordinate and lower-arity estimates. Between stages we normalize
the enlarged fixed dictionary to \emph{upper} slopes $L_I$, to be
chosen after the error estimates. These stationary operations may
cost constants depending on the upper slopes. They do not enter the
moving support bounds.

More precisely, for a test with $O(R+w)$ supplied inputs and
restriction cost $O(R+w)$, set $L_*=\min_I L_I$ over nonlinear
proper grades. The count in Section~\ref{hex:start} gives
$O_{p,d}((R+w)/L_*)$ lost old directions and $O_{p,d}(R+w)$
new directions and extra unaries. The implied constants use
the working slopes alone. This permits appending one extra partner
per lost original direction. Keep every previously lost direction
as a separate basis vector. Change basis only in the complement
and change its partners contragrediently. After each normalization
append partners of newly lost
directions and repeat. The lost subspace grows strictly on each
continuation, so this stops. No bound on the original list length is
required.
\paragraph{The lower-order crossing lemma used at initialization.}
If $T$ has flattening rank $\le u$ on $I|J$, $|I|,|J|\ge2$,
and is a sum of at most $u$ products on other cuts, it belongs to
the ideal of $O_{p,d}(u)$ factors on proper nonempty subsets of $I$
or of $J$. The inputs are $\mathrm{Ran}_{|I|}$, $\mathrm{Det}_{|I|}$,
$\mathrm{Det}_{|J|}$ and the proper base-field jet chart for subsets
of $J$. Take $u$ integral by replacing it with its integer part.
If $u=0$ the conclusion holds immediately. Group the products
whose cut does not split $I$. Each has a factor on a proper nonempty
subset of $J$. Put those factors into $D_0$ and remove the grouped
terms to get $T_0$. Every remaining term splits $I$. At every pure
$J$ input, $T_0$ as an $I$ form has partition rank $\le u$.

Use one full jet chart on $J$ killing $D_0$. Once its data are fixed
it is $\psi(y)=[t_J]\bigotimes_{j\in J}(a_j+t_j y_j+c_j(t))$
where square-free jet variables are used, each nonconstant
$[t_S]c_j$ has values in a fixed space $N_j$ of dimension $O(u)$
and is multilinear in its raw inputs in $S$. Constant terms may be
absorbed into $a_j$. Its value is a bounded sum of pure tensors.
Write $E$ for the flattening image on $I$, of dimension $\le u$,
and $\bar T=T\circ\psi=T_0\circ\psi$. At every pure $J$ input,
$\bar T$ lies in $E$ and has $I$-partition rank $O_d(u)$. Fix
one raw $j\in J$. Varying that input, with all other $J$ arguments
uniform and fixed, gives a random subspace of $E$. Apply
$\mathrm{Ran}_{|I|}$ to capture it by $O(u)$ proper $I$-factors $D_I$
on an event of probability $p^{-O_{p,d}(u)}$, since the label
space $E$ has dimension at most $u$ and $u\ge1$. Modulo
$E\cap(D_I)$, $\bar T$ vanishes for every $y_j$ on that event.
Averaging $y_j$ for any fixed other inputs gives zero or one
for each scalar phase of this quotient tensor, and gives one
throughout the event. Thus every scalar contraction has bias
at least $p^{-O_{p,d}(u)}$. The linear analytic-rank comparison
on the $|J|\ge2$ raw arguments gives partition rank $O_{p,d}(u)$,
and $\mathrm{Det}_{|J|}$ captures the resulting scalar pencil with
$O(u)$ proper $J$ factors. Using any vector-space section to lift
from $E/(E\cap(D_I))$ shows that $\bar T$ is in the joint ideal.
For $T_0-\bar T$ expand the jet. Every term has a nonconstant
correction $[t_S]c_j$. If $S\subsetneq J$ its $O(u)$ coordinates
in $N_j$ are allowed proper $J$ factors. If $S=J$, all other
$J$ inputs in this term are fixed constants. The linear pencil
of $I$-forms obtained as $[t_J]c_j$ ranges in $N_j$ has maximum
rank $u$ by the pure-input property of $T_0$. Its $O(u)$ proper
$I$ factors follow from $\mathrm{Det}_{|I|}$. The removed products
with factors in $D_0$ also qualify.

\paragraph{Initializing the fixed ideal.}
For the relative assertion with an arbitrary starting list, normalize
that list before the first halving. Use the fixed upper thresholds
chosen in the parameter argument below, increasing those at
smaller grades as in Section~\ref{hex:start}. Choose a failing
grade $I$ of smallest size, with a $t$-space of maximum relative
rank at most $L_I t$. The strict lower list is strong enough for
relative capture at $|I|<d$. Adjoin the resulting factors and discard
the $t$ directions now expressible in those lower factors. Impose
new fixed unaries on their kernels, retaining the unaries in the
ideal on the original spaces. On that product the enlarged ideal
contains the preceding ideal, so every relative rank can only
decrease. Termination follows by ordering the numbers of live
nonlinear directions lexicographically from highest degree to lowest.
A capture removes directions at its own degree and adds directions
only in smaller degrees. Include these initial losses in the same
degree-by-degree count as the later normalizations
(Section~\ref{hex:scaleiteration}). This first pass depends only on the
starting list. If the list already meets the upper thresholds, it
requires no additions. In particular, for the strong-starting-list
bound the entering slopes may be chosen above these thresholds, and
for the absolute theorem the starting list is empty.

\paragraph{The bounded-span argument with strict-subblock deletions.}
Let $\mathfrak a$ be the old ideal, and let $R_h$ be canonical
minimum representatives modulo it, with $\operatorname{pr}R_h\le v$.
For a balanced cut $I|J$, meaning $|I|,|J|\ge2$, let $F_h$ be the component on just that cut.
In a triangle the old element $G=R_h+R_a-R_{h+a}$ has ordinary
partition rank $\le3v$. The current ideal is generated on proper supports and was normalized
before this step. The \hyperref[hex:fulloldside]{full-arity presentation} at the end of
Section~\ref{hex:coeffstep} therefore gives a presentation of length
$O(v)$ with one factor of each term in the old ideal. Its terms on $I|J$ give an aggregate $G_0$
of native rank $O(v)$ in $\mathfrak a_I\otimes W_J+W_I\otimes
\mathfrak a_J$. Subtracting all other terms from the short
representations gives both native flattening rank $O(v)$ and an
$O(v)$-term representation on competing cuts for $\delta F-G_0$.
Apply the preceding crossing lemma. In the two side spaces initially
quotiented by $\mathfrak a_I,\mathfrak a_J$, each triangle of $F$
therefore becomes exact after deleting the degree-side ideal of
at most $C v$ strict-subblock factors.

Fix the representative and a shortest presentation by deterministic
choices on the ambient label space. In particular $F_0=0$.
A deletion on $I$ means quotienting by the component in
$W_I$ of the ideal generated by one form on a nonempty strict subset
of $I$, and likewise on $J$. All compression steps use these two
spaces modulo their old ideals.

\paragraph{A refinement on at most six base labels.}
The contraction factor $p/(2(p-1))$ in \cite[\S4.1]{H} equals one
when $p=2$. An extension-field matrix chosen after a local quotient
could depend on the test label. We need a fixed choice before the
local quotient. Put $q=p^3$ and choose a basis
$(\alpha_1,\alpha_2,\alpha_3)$ of $\mathbb F_q$ over $\F$ with
$\alpha_1=1$. For a triple $\vec a$ of base labels put
$F[\vec a]=\sum_i\alpha_i F_{a_i}$. Given fixed base-field
subspaces $D$ on the two sides, measured in the quotients by
$\mathfrak a_I,\mathfrak a_J$, set
\[
 R_u(D)=\max_{\vec a}\ \min_{|\mathcal L|\le u}
   \rk_{\mathbb F_q}\bigl(F[\vec a]\bmod(D,\mathcal L)\bigr).
\]
The triples range over the label subspace under consideration.
All lists $\mathcal L$ consist of base-field deletions. Quotient
first over $\F$, then extend scalars. Initially $R_0(0)\le3v$.
For an integer budget $u$ put $u'=p^{18}u+p^{12}\lceil Cv\rceil$.
Here $C$ is the uniform constant from the triangle bound. Choose
a triple attaining $R_{u'}(D)$ \emph{before} seeing the test triple.

For any test triple form the base span of its labels and the
three anchor labels. Its size is at most $p^6$. Refine by taking
the union of minimizing lists at budget $u$ for every triple in this
span and the triangle lists for every pair. This costs at most $u'$
deletions, since there are at most $p^{18}$ ordered triples
and $p^{12}$ ordered pairs. The quotient table is additive on
the span, hence $\F$-linear. Every point of its scalar extension
has a label $\sum_i\alpha_i b_i$ with the $b_i$ in that base span.
Its matrix is the image of $F[\vec b]$, whose rank in the common
quotient is at most $R_u(D)$. The anchor still has rank at least
$R_{u'}(D)$, since the common list fits the larger budget.
The multiplicity and bordered-minor arguments above bound the
residual generic rank after removing both anchor supports by
\[
                  \frac{q}{q-1}R_u(D)-R_{u'}(D).
\]
Adjoin to $D$ the original supports of the three base matrices
of the anchor. Their total dimension is at most $6v$. Their images
contain both anchor supports for every refinement, so the displayed
bound holds for the new robust rank at $u'$, uniformly in the test
triple. If $R_{u'}(D)\le qR_u(D)/(2(q-1))$, simply increase the
budget with no fixed additions. In either case the factor is
$q/(2(q-1))<1$. After $O_{p,\epsilon}(1)$ rounds the rank is at most
$\epsilon v$ at a deletion budget $O_{p,d,\epsilon}(v)$. Testing
$(h,0,0)$ gives the desired base-field conclusion, since $F_0=0$
and matrix rank is unchanged by scalar extension. Only three base labels and a binary choice per
round are needed to specify the fixed additions.

Use the same initial presentation to perform the compression for every
balanced cut, then unite the resulting fixed lists.

Both sides have at most $d-2$ slots, and every chart on $J$ tests
strict subblocks of $J$. For canonical length-$v$ representatives
modulo the old ideal this yields $O_{p,d,\epsilon}(v)$ fixed
generators, ordinary residual error $O_d(\epsilon v)$, and moving
strict-subblock deletions of the same bounded size on the individual
sides. The ranks in these compressions are native flattening ranks.
Indeed in lifting a residual modulo native ideals $A,B$ on the two
sides, lift its small matrix inside the two original supports $L,H$.
The remaining tensor belongs to
$(L\cap A)\otimes H+L\otimes(H\cap B)$. Splitting either ideal
by a linear section retains the whole opposite support. The
resulting nonunary packings therefore have two genuine occupied
blocks, one a strict subblock of its cut side, and all of their
native support dimensions are $O_{p,d,\epsilon}(v)$. Send any
term with a bounded singleton factor to its ordinary unary pool.
The initial singleton cuts are covered by that pool as well. When
there are no balanced cuts this is already the initial presentation,
with zero rank error.

\subsection{Partition rank after grouping coefficient indices}\label{hex:packcoeff}
For each generator support $I$, displaying one factor means
replacing its physical arguments by one formal label slot with a
basis indexed by the generators on $I$. Its substitution map sends
each basis vector back to its generator. Other physical arguments
are called raw slots.

\begin{lem}[Coefficient comparison]\label{hex:coefficient-lift}
Let $B$ be a working list with free monomial coordinates, on
supports of size at least two. Choose the working slopes sufficiently
high for the one-old-side assertion at all smaller effective arities.
Kill an arbitrary sublist of the variables by quotienting by its
ideal. In the quotient let $\mathcal J$ be the ideal generated by
the surviving variables. Suppose
\[
           X=\sum_{\nu=1}^w A_\nu C_\nu,\qquad
           X\in\mathcal J^m,\qquad m\ge2 ,
\]
where the equality and membership hold in the quotient and the
products are represented by actual physical partition products
with both factors in $(B)$. For any collection $P$ of $m$ disjoint
surviving grades, the order-$m$ coefficient of $X$ at $P$ has a
lift of partition rank $O_{p,d}(w)$ on the $m$ distinct label
slots and the unused raw slots, modulo the full working ideal
on those unused slots.
\end{lem}

\begin{proof}
Write $D_I$ for the span of the surviving formal labels on $I$.
The degree-$[d]$ component of $\mathcal J^\ell/\mathcal J^{\ell+1}$
is, by the free coordinates, the direct sum over disjoint collections
$Q$ of $\ell$ supports of
\[
       \left(\bigotimes_{I\in Q}D_I\right)\otimes
       \bigl(W_{T_Q}/(B)_{T_Q}\bigr),\qquad
       T_Q=[d]\setminus\bigcup_{I\in Q}I .
\]
In particular the coefficient quotient uses \emph{all} working
variables on the leftover slots. A multiplier containing a
killed variable already vanishes in the first quotient, and a
multiplier containing a surviving variable raises the order.
For vanishing of the class one may therefore test every tuple
of basis labels independently.

Expand each of the two factors in every product on the right as
a sum of one listed working generator times an
arbitrary remaining coefficient, summing over grade and basis label.
Discard summands with a displayed killed variable, then group
products by the unordered grades $Q=\{I,J\}$ displayed from the
two sides. The coefficient $H_Q$ is an actual tensor on effective
slots. There is a separate label slot for each displayed grade and one ordinary
slot for each unused physical variable. It has partition rank
$O_d(w)$, since each original product contributes a bounded number of
products across its original cut, now with the original sides' new
labels in the respective sides. No quotient-coordinate section is
applied to the uncontracted leftover argument.

Inductively suppose the right side is expressed by terms with
$\ell$ displayed generators, with the sum of the effective partition ranks
of the grouped $H_Q$ at most $C_{p,d,\ell}w$. If $\ell<m$, the
order-$\ell$ part of the relation vanishes. Independence of the
monomial blocks over $R/(B)$ says each $H_Q$ belongs as an actual
effective tensor to the ideal generated by all working generators
whose supports are among the unused raw slots. Here every coordinate
in the displayed labels is independently in that leftover ideal, so
there is membership in the polynomial ideal even with the labels
present as genuine separate variables. There are strictly fewer than
$d$ effective slots, since a displayed generator replaced a block of at
least two variables. Every unused generator is properly supported
on these effective slots, and its strength is unchanged by adding
independent label slots to the ambient product. Apply the
\hyperref[hex:oldside]{one-old-side presentation} to $H_Q$ there. For each resulting product expand just its
old-ideal side as a sum over the unused-slot generators occurring on
that side. For a given newly displayed grade $K$, group all labels of
that grade. After replacing its raw variables by the new label on
the same side this is still one partition product, since the other
side was untouched and is nonempty, and the first still has the new
label. A newly displayed killed variable again contributes zero.
Regrouping over the finitely many $(Q,K)$ gives the induction with
$C_{p,d,\ell+1}w$. This procedure produces actual multilinear coefficient
tensors without requiring multiplicative sections on the leftover quotient.

At order $m$ the actual $H_P$ on any specified target block $P$ has
partition rank $O_{p,d}(w)$. It is the required lift of the
associated-graded class, modulo the full leftover ideal.
\end{proof}

Independent linear maps in the displayed slots, including
projections followed by sections to selected original labels,
preserve every cut in such a lift. No assertion about an arbitrary
linear section in the combined leftover arguments is needed.

\paragraph{Isolating any nonunary packing.}
At a stage let $R$ bound the sum of dimensions of the moving occupied
supports and the number of unary slices in a triangle. Let $w$ be
its partition-rank error. When $w>R$, the component of interest
can be charged to the rank error of the triangle, since expanding
on any one of its native supports costs at most $R$ products.
Assume henceforth that $w\le R$. Work on the product killing the supplied
unary slices and unary sides of the error. These are moving true
deletions of cost $O(R+w)$. Append bases of the active factor
spaces and both sides of every other error product. On this
product the relation between
the active packings includes a member of the old ideal. Use one
arbitrary old expansion, grouped by its old grade and basis label
with a single complementary partner per label. When an original
direction becomes expressible in lower working factors, apply a
constant basis change to the current unmarked old generator space,
with the contragredient change on the arbitrary partner list. Split
off that direction times its actual transformed partner as one
exceptional product, and append the partner to the working system.
If the partner is unary impose its kernel. Repeat the preceding
cleanup until the remaining formal old directions have independent
leading symbols with lift equal to the actual old forms. Mod out by
these literal surviving old variables. The right side of the relation
there has $O_{p,d}(w+R/L_*)$ actual partition products both of whose
sides are in the working ideal. An exceptional old factor belongs
to working lower factors, while its own partner was appended.
There is no estimate involving the dimension of the initial old
list, and no expansion cost per coefficient monomial.

Take a target packing $P$ of smallest remaining $\Phi$ and also
quotient by all working variables whose grade does not belong
to $P$. A surviving term from a competitor $P'$ must show at
least one target variable within each of its occupied blocks.
Each supported factor is, modulo the strict lower working ideal,
a linear combination of working generators on its own grade.
Every term of the remainder has a working factor on a strict
subblock, since the appended bases lie in the working ideal. Thus there is an injection
from the blocks of $P'$ to distinct blocks of $P$, with the latter
contained in the former. It follows that $\Phi(P)\ge\Phi(P')$,
strict unless the packings agree. Minimality leaves only the target.
Each of its native factors can only contribute its own leading
coordinate. Thus a surviving summand has order at least $m=|P|$,
with its leading coefficient read modulo the leftover ideal.
Associated grades in the quotient are valid because the removed
variables are a sublist of the free monomial coordinates. Thus
Lemma~\ref{hex:coefficient-lift} applies with $m=|P|\ge2$ and
gives a lift of the tested leading coefficient of partition rank
$O_{p,d}(w+R/L_*)$ modulo the full working ideal on unused slots.
The only projections required will act separately in the displayed
modes. To identify the native quotient, fix $I\in P$ and put
$U=U_h^I+U_a^I+U_{h+a}^I$. The appended bases span $U$, so every
element of $U$ has a working expression. Map $U$ to the working
degree-$I$ label space
modulo the actual surviving old directions there, by restriction
and passage to the quotient by the strict lower working ideal.
Write $\pi_I$ for the resulting map. On $U$ its kernel is exactly
\[
 U\cap\bigl(\mathfrak a_I+(N_{<I})_I\bigr).
\]
Here $N_{<I}$ consists of the nonold working factors strictly inside
$I$ and the unaries inside $I$ defining the test product, lifted
homogeneously before restriction. Indeed a zero symbol is a sum
of literal old representatives on $I$ and strict lower working
factors on the test product. On lifting, every discrepancy lies
in those defining unaries. Conversely every factor in the displayed
ideal either is old, has strict lower working grade, or vanishes
on the test product. Lost old directions of grade $I$ already lie
in strict lower working factors there. For $w\le R$ the number of listed generators in
$N_{<I}$ is $O_{p,d}(R)$, and every one is on a strict subblock
because $|I|\ge2$. Project the effective coefficient separately onto
each $\pi_I(U)$ and identify it with the image of $U$ in this native
quotient. No section on the space of all unused arguments is needed.
The leftover nonold factors likewise number $O_{p,d}(R)$.

\paragraph{Restriction to prescribed unary supports.}
Work on the product after imposing all the fixed unary constraints.
Every original occupied block therefore has size at least two.
Suppose $A$ has unary support dimension $\le R$ on each member of a
nonempty subset $S$, equals outside unary nuisance of size $b$ plus
an error of partition rank $e$ plus an old-ideal element. Start
with that old expansion grouped by support grades as one-factor
packings in nonfree old variables (their supports meet $S$), and
the separate free ideal made of old generators disjoint from $S$.
Process smallest remaining $\Phi$. Previous promotions take a
current packing to one with at least one extra nonfree old factor.
The target has some occupied $I$ intersecting $S$. In this test
kill $A$ in $s\in I\cap S$, all outside unary nuisance and all
unary factors of the error terms. Append both sides of every residual
error product. Clean to the weak working thresholds. No moving
active supports are appended in this test. On setting $M=R+b+e$,
the numbers of additional working labels and further unary deletions
and the kernel dimension of the original-to-leading-label map at
each grade are all $O_{p,d}(e+M/L_*)$ by the same old-loss
accounting with initial restriction cost $O(M)$, input width $O(e)$.
These statements hold even if the formal original-old labels of a
target packing have unbounded total dimension. A genuinely free
old generator can have lower terms only on its own raw subgrades,
all disjoint from $S$. Kill all free working variables and variables
of non-target grade, retaining all same-grade leading coordinate
directions at nonfree occupied grades. Thus the original free ideal
is zero in this test. An arbitrary free partner costs nothing.
Competitors cannot contribute by the same injection/minimality
argument. With $m=1$ the right side has order at least two and
supplies no error coefficient. When $m\ge2$,
Lemma~\ref{hex:coefficient-lift} supplies a lift of partition
rank $O_{p,d}(e+M/L_*)$ modulo the entire leftover ideal.
Project each leading slot onto the image of its original label
space and lift there by a linear section, separately in every
slot. The kernel of the tensor product of these label maps is the
sum of the single-slot kernels tensored with the remaining slots.
After substitution of the original generators a missing direction
therefore costs one physical partition product, since its occupied
block is proper. In the raw remainder group \emph{all} label
coefficients multiplying each nonold generator. This costs one
physical partition product per generator, as at least one occupied
block remains on the multiplier side. There are only
$O_{p,d}(e+M/L_*)$ such generators. A genuine original leftover
generator either belongs to the free ideal or adds one old
factor to the target packing. Lift its restriction using the
original generator, charging discrepancies to the defining unaries.
Restoring restrictions
on unused slots costs outside unaries for the original large outside
deletions and rank error for the remaining small ones. The large
deletion of $A$ at $s$ lies inside an occupied block and requires
no raw-slot restoration, since one substitutes original forms for
their abstract labels. Repeating the bounded number of tests gives
the claimed restriction estimate with $O_{p,d}(R+b)$ outside slices and small error
$O_{p,d}(e+(R+b)/L_*)$, relative to the original free ideal.
This argument uses the same coefficient comparison in every generator degree.

\subsection{Removing a moving support by one translation}
\paragraph{Invariant at the start of a stage.}
Work on the product left after imposing the fixed unaries. Use
the same fixed ideal $\mathfrak a$ and table throughout all
comparisons in a stage. We have
\[
 T_h\equiv \sum_P A_{h,P}+\sum_S B_{h,S}+E_h\pmod{\mathfrak a},
 \qquad r_h=\pr E_h,\qquad e=\E_h r_h .
\]
The first sum ranges over the remaining nonunary packings, the
second over unary components with bounded supports on every slot
of $S$. Only the rank of the final error is estimated in mean.
Choose a uniform bound $R$ incorporating the sums of the supported
dimensions over all types and all three labels of a triangle.
It suffices to multiply the individual caps by a constant depending
only on $d$. In the nonunary stages the unary components are held
in a pool with singleton $S$. Every nonunary packing has at least
two blocks of size at least two, by initialization. The operations
below retain the number of blocks or add a disjoint block, except
when a singleton sends the whole term to the unary pool.

Write $A_h=A_{h,P}$ for one target component. For $m=|P|\ge2$
it has the form
\[
 A_h\in\bigotimes_{I\in P}U_h^I\ \otimes              \bigotimes_{j\notin\bigcup P}W_{\{j\}},
 \qquad U_h^I\subset W_I,\quad \dim U_h^I\le R .
\]
The preceding isolation certificate for the signed triangle of this
component uses $w=r_h+r_a+r_{h+a}$. It quotients each occupied
mode by its fixed native ideal and moving strict-subblock ideals
of budget $D R$, makes moving true deletions on the unused physical
slots, and leaves an error of effective partition rank
$D(w+R/L_*)$ modulo the ideal on the unused raw slots. The latter
ideal is generated by the old factors there and $D R$ moving
proper physical factors on those slots (a support may be the whole
unused set). All bounds here can be taken uniform for $w\le R$,
with $D=D_{p,d}$ independent of training and upper slopes. If
$w>R$, the whole current $A_h$ is paid for by $w$ since expansion at one native support costs at most $R$
partition products and no local deletions are needed. The
certificate comes before additional training or anchor quotients.

\paragraph{Training and the common shift.}
Fix $I\in P$. In $W_I/\mathfrak a_I$ let $U_h$ be the image of
$U_h^I$. A deletion of budget $u$ is the image of the degree-$I$
component of an ideal generated by at most $u$ forms on strict
subblocks. Two deletions can be combined by adding their budgets.
For a fixed subspace $Z$ put
\[
 a_u(U;Z)=\min_{L}\dim\big((U+Z+L)/(Z+L)\big),
 \qquad \mu_u(Z)=\E_h a_u(U_h;Z),
\]
where $L$ ranges over these deletions. Set $Z=0$, $u_0=0$ and
$u_{t+1}=u_t+\lceil DR\rceil$. If $R=0$ the component is zero.
Otherwise, for $\beta>0$, whenever some label $b$ satisfies
\[
             \mu_{u_t}(Z)-\mu_{u_{t+1}}(Z+U_b)>\beta R,
\]
adjoin $U_b$ to $Z$ and increase $t$ by one. This costs the
original basis vectors of one support. At most
$\lceil 1/\beta\rceil$ continuations are possible since the mean
starts at most $R$ and remains nonnegative.

At stopping choose for each $h$ a minimizing $L_h$ at budget $u_t$,
without knowledge of a second label $b$. In the quotient by
$Z+L_h+B$ for \emph{any} further deletion $B$ of budget $\lceil
DR\rceil$, denote images by bars. Then
\[
 \dim(\bar U_h\cap\bar U_b)
 \le a_{u_t}(U_h;Z)-a_{u_{t+1}}(U_h;Z+U_b)=:f(h,b).
\]
Indeed $\dim\bar U_h$ is at most the first minimum. Its image on
further quotienting by $\bar U_b$ has dimension at least the second
minimum since the combined deletion is admissible. Their difference
is the intersection dimension. Thus $f\ge0$ and
$\E_h f(h,b)\le\beta R$ for every fixed $b$. This bound permits
$B$ to depend on both labels. Training costs $O_\beta(R)$ fixed
factors, and the minimizing deletions cost $O_{p,d,\beta}(R)$
moving factors per label.

For independent uniform $h,a$ the pair $(h,h+a)$ is independent
uniform. Thus $\E_{h,a}f(h,h+a)\le\beta R$, and
$\E_{h,a}(r_h+r_a+r_{h+a})=3e$. Average the sum of these two
quantities divided by their respective upper bounds to choose a
single $a$ for which
\[
        \E_h f(h,h+a)\le2\beta R,\qquad
        \E_h(r_h+r_a+r_{h+a})\le6e .
\]
If $e=0$, the second quantity vanishes identically and only the
first is used in selecting $a$. Add the support of
$A_a$ on a distinct $I'\in P$ to the fixed list, using at most $R$
factors. For each $h$ with $w\le R$ form the certified local
quotient, with the additional training span and minimizing deletions
in $I$, and the anchor support in $I'$. The anchor is now zero.
In the resulting quotient write $\bar U,\bar V$ for the images
of $U_h,U_{h+a}$. Choose $W$ complementary to
$\bar U\cap\bar V$ in $\bar U$ and $C$ complementary to
$\bar U+\bar V$ in the ambient quotient. Project onto $W$ along
$\bar V+C$. This projection $\Pi$ kills the shifted support and
$(1-\Pi)\bar U=\bar U\cap\bar V$, costing at most
$f(h,h+a)$ effective slices of the current term. On each other
occupied mode project onto the image of its current $U_h^K$.
These projections preserve the effective partition products.
Coefficients of the unused ideal retain each of their actual unused
generators. The projected relation now gives $A_h$ modulo the
occupied kernels and true unused deletions, with effective error
rank at most $D(w+R/L_*)+\dim(\bar U\cap\bar V)$.

At this point include the term $(1-\Pi)\bar A_h$, where $\Pi$ is the
projection killing the shifted image, as the already counted
intersection slice error. The identity is now for the whole
$\bar A_h$ in the native quotient before that projection. In the
following kernel calculation use the occupied quotient maps on
$U_h^K$, without composing with $\Pi$.
Lift using a separate section into $U_h^K$ in each occupied mode
and one section on each unused raw slot. At no point do we apply
a general section on a fused group of unused slots to a small
partition product. The kernel of the product of the occupied maps
on $\bigotimes U_h^K$ is the sum of their one-mode kernels times
all the other supports, by tensoring splittings. Each such mode's
kernel lies in the sum of a fixed native ideal and the moving
strict-subblock ideal. An arbitrary linear splitting on that
one mode alone splits these alternatives. Fixed parts are now fixed ideal terms. When a section in unused
physical slots lifts the restriction of a genuine old generator,
replace the lift by that original generator. Their difference is
in the ideal of the already counted true unused deletions. All
multipliers of one such deleted unary may be grouped. A moving generator on a strict subblock retains all
other occupied supports, and replaces this one by the strict
subblock. A moving factor from the unused ideal gives a new disjoint
occupied block, retaining all existing supports. True unaries in
either type and terms from restoring true unused deletions can enter
the ordinary unary pool. The remaining new types have strictly
larger $\Phi$. The lifted effective errors have the same proper
partition cuts in the original raw variables, obtained by replacing
each label by its whole occupied block. Every new nonunary support
and every unary pool has dimension $O_{p,d,\beta}(R)$ uniformly in
$h$. The high-$w$ branch costs at most $w$ in mean accounting.

Treat all target types of the same least remaining $\Phi$ on the
same pre-training table and then unite their fixed lists. Merging
terms of equal new type takes sums of their native supports, at a
bounded cost since all support patterns are on $[d]$. If several
true unaries occur in one promoted term, choose one for its unary
pool. The resulting stage has
\[
 e_{\rm new}\le C_{p,d}\bigl(e+\beta R+R/L_*\bigr),
 \qquad R_{\rm new}\le C_{p,d,\beta}R .                 \tag{H}
\]
Here and below the first constant in (H) depends only on $p,d$
and the working thresholds already fixed. It is independent of
the training accuracy $\beta$, the balanced-cut accuracy
$\epsilon$, and the upper slopes. Indeed all support costs from
initialization are included in $R$, and training deletions are
applied \emph{after} the isolation estimate. Their sizes affect
the next support cap but never the constant in the present error
bound. Only boundedly many types occur, and a promoted nonunary
type has strictly larger $\Phi$.

\paragraph{The unary stages.}
At depth $k$ the remaining true unary components are grouped by
sets $S$ of size $k$, each supported on spaces of dimension at most
$R$ in every slot of $S$. A different set of the same size has
a supported slot outside $S$, so all its terms supply $O_d(R)$
outside-$S$ unaries. Process each $S$ on the same pre-training
product. The signed triangle of its component is itself supported
in all modes of $S$ with total dimensions per mode at most $3R$.
The restriction estimate for unary supports gives its expression as outside-$S$ true
slices of support dimension $O_{p,d}(R)$ plus effective error
$O_{p,d}(w+R/L_*)$ plus fixed terms with a fixed factor disjoint
from $S$. This is a physical identity. If $w>R$ one may again
charge the whole current component to $w$. In a slot $i\in S$
train on the physical unary supports by the preceding proof with
$u_t=0$ for every $t$. After the restriction estimate no subsequent
deletions in $S$ are required. This gives a fixed unary training
span and the
same mean intersection bound with the shifted support. Fix $a$
by the same averaging. For $k\ge2$, add the support of $A_a$ on
a different $i'\in S$ as fixed unaries and quotient there. For
$k=1$, $A_a$ has a complementary column space of dimension
$\le R$ on $[d]\setminus S$. Add a basis of that space as fixed
factors. In this case keep the anchor expression as a fixed ideal
term while projecting the singleton mode. No projection of the
complementary group of slots is made.

Kill the shifted support in $i$ retaining the current one up to
intersection as above, and project the other slots of $S$ to the
current support images. Fixed factors disjoint from $S$, including
the complementary anchor factors, are preserved in their terms.
Lift each of these $S$ modes separately. The only newly quotiented
physical directions in $S$ came from fixed training or anchor
unaries, so the restoration kernels belong to the enlarged fixed
ideal. Every outside-$S$ term now has all its $S$ supports as
well as one more outside unary support. Choose one such new slot and
group by the resulting $(k+1)$-set. At $k=d$ there are no such
terms. The error and uniform support recurrences are exactly (H).

\paragraph{Canonical tables and parameter choices.}
Between stages normalize the enlarged fixed ideal to the selected
upper slopes. The effective ideal on the original spaces only
increases. A new fixed unary restriction projects each remaining
support to its image and cannot increase any rank. Before any
label selection fix tie rules on the ambient finite spaces,
including rules for bases, representatives and normalization.
Every stage has prescribed available types and individual dimension
caps determined by $v,p,d$. At every ambient label choose a
presentation minimizing the ordinary error rank under those caps
modulo the current fixed ideal, using the tie rules. A presentation
using only the error always exists. On the subspace being tested
the preceding constructions give feasible presentations satisfying
(H), so the canonical choices have at most the same mean error.
The actual moving deletions and multipliers used to certify
feasibility need never be recorded. Two parameter values with
identical ambient image therefore use identical components, even
when sampling a sum of subspaces.

Let $N=N(d)\ge1$ bound the number of stages, allowing empty
stages. Choose $C\ge1$ bounding the first constant of (H) and
the bounded sums over simultaneous targets. By the independence
just proved, $C$ can be fixed before any accuracy choice. For
$v\ge1$, initialization gives $e_0\le C_d\epsilon v$. Choose
$\epsilon$ so that $C^N C_d\epsilon\le1/12$. Take a deterministic
upper bound on $R_0/v$ from the balanced-cut construction.
Recursively, after $R_j/v$ has been bounded independent of upper
slopes, choose $\beta_j>0$ such that
$C^{N-j}\beta_j R_j\le v/(12N)$, then use (H) to bound $R_{j+1}/v$.
Finally choose all upper slopes beyond their fixed thresholds with
$\sum_{j<N} C^{N-j} R_j/L_*\le v/12$. All choices depend only
on $p,d$. Iterating (H) leaves terminal mean relative partition rank
at most $v/4$. Subadditivity in the enlarged fixed quotient gives,
for every $h$,
$\operatorname{pr}_{\rm rel}T_h
\le\mathbb E_a(\operatorname{pr}_{\rm rel}T_a+
                 \operatorname{pr}_{\rm rel}T_{h-a})\le v/2$.
For $v<1$ the pencil is already zero in the quotient. All ordinary
fixed additions over these stages therefore cost $O_{p,d}(v)$,
before the cost of normalizing the fixed ideal, which we now bound.

\subsection{Iteration and random subspaces}\label{hex:scaleiteration}
\paragraph{Fixed costs.}
At every halving the input $v$ is a prescribed upper bound
independent of the hidden subspace. Choose the support caps by
rounding up the deterministic bounds from (H). When $v\ge1$
these roundings are absorbed in the constants multiplying $v$.
The accuracy parameters just chosen can be used at every scale.
The fixed additions from balanced cuts, training labels and
translation anchors have total cost $O_{p,d}(v)$ in one halving.
Moving triangle deletions and their partners do not enter this
count. For successive halvings at caps $v_1,v_2,\ldots$, set
$A=\sum_j v_j$ over the nontrivial steps. Normalize the fixed
dictionary to the upper slopes after every enlargement.
The cumulative count of Section~\ref{hex:start}, applied with
these upper slopes as its working thresholds and with all fixed
unaries retained, gives
\[
    \#\{\text{new fixed factors, including unaries}\}
       \le C_0(A+z),\qquad z=\sum_I z_I .
\]
Here $z_I$ counts the directions in the \emph{initial} list at
$I$ that vanish modulo the final strict lower ideal. In particular
a repeated change of basis costs nothing. The constant $C_0$ can
depend on the upper slopes, which have already been fixed. At this
point there is no assumption on the size or strength of an initial
list.

For an empty initial list $z=0$. For the relative assertion choose
the entering slopes $\widetilde L_I$ of the initial list greater
than the upper slopes. Every member of the initial kernel on $I$
has original relative rank at most $C_0(A+z)$, by grouping the
lifted expression by the new lower factors and unaries. Thus
\[
        z\le C_0(A+z)\sum_I\widetilde L_I^{-1}.
\]
Choose the entering thresholds so that the coefficient of $A+z$
is at most $1/2$. The total cost is then at most $2C_0A$,
independently of the length of the initial list. In particular,
for a deterministic maximum relative rank $r\ge1$ start at $r$
and halve until the cap is less than one. The sum of the caps
is at most $2r$, and integrality puts the entire pencil in the
final ideal. At $r<1$ no additions are needed.

\paragraph{Encoding a halving.}
Fix a current dictionary, the cap $v$, and the tie rules.
View the tested subspace as hidden inside the known
$b$-dimensional label space. The following information determines
the new fixed dictionary.
\begin{itemize}
\item For each balanced cut and each prescribed refinement round,
record a flag specifying whether to add supports. In an addition
round record the three base labels of the anchor, from which its
original supports are recovered in the canonical table. No
deletion lists or test triples are needed. At arity two record
just the three base labels from the matrix step.
\item For each target of a stage, record its ordered training
labels, a stop flag, and its translation label. Sampled native
supports and the complementary column space of a singleton anchor
are determined by the current canonical table. All targets of
equal priority use that same table.
\item Unite the fixed additions and normalize deterministically.
Compute the next canonical table on the entire ambient space
before decoding the next stage.
\end{itemize}
A bounded number of rounds, samples and stages suffices, with
bounds depending only on $p,d$. Unused positions can be padded
by flags. A halving is therefore specified by at most $C_{p,d}$
ambient labels and a bounded tuple of finite-alphabet choices.
There are at most $p^{C_{p,d}(1+b)}$ possible transcripts after
adjusting $C_{p,d}$. For any law of hidden subspaces obeying the
prescribed cap, choose one successful transcript per subspace.
One transcript then succeeds on probability at least
$p^{-C_{p,d}(1+b)}$.

\paragraph{Passing from a sum to one subspace.}

If $r<1$ the initial pencil already vanishes on the tested subspace. For initial cap $r\ge1$, at step $j$ use $r_j=r2^{-j}$ and
$m_j=\lceil2^{j/2}\rceil$. Take $m_j$ independent copies from the
retained posterior. In the \emph{original} ambient label space
form $K_1+\cdots+K_{m_j}$. Its relative cap is at most $m_jr_j$
by subadditivity in the common fixed quotient. Apply
$\lceil\log_2(2m_j)\rceil$ halvings at the prescribed successive
caps, padding by empty steps if a cap falls below one. The final
cap is at most $r_j/2$. By the transcript count there is one
sequence of dictionaries, ending at $D$, successful on a set of
tuples of probability at least
$p^{-C_{p,d}(1+b)(1+\log(2m_j))}$. Each summand is a subspace of
the sum, so success implies the same final cap on each copy.
Fix this dictionary $D$ before taking marginal probabilities.
If $E_D(K)$ denotes the event
$\max_{a\in K}\operatorname{pr}_{(D)}T_a\le r_j/2$, joint success
implies $E_D(K_i)$ for each copy $K_i$. Under the product of the
current posterior laws these events for the fixed $D$ are independent,
so $\Pr(E_D(K))^{m_j}$ is at least the probability of the transcript.
This gives the required $m_j$-th root before any further conditioning. Use that event to condition the single-copy law
for the next scale. Because $\sum_j(1+j)2^{-j/2}<\infty$, the
cumulative log loss is $O_{p,d}(1+b)$. Stop at $r_j<1$. Sums of costs
are $O_{p,d}(r)$ by the same series for $\sum_jm_jr_j$ and the
descending count of normalization costs. In particular, a label
from a sum of sampled subspaces is recorded as one element of the
original ambient label space. The probability bound has no factor
$m_j$ in its exponent before taking the root. At termination a
relative rank less than one implies membership in the fixed ideal.

For the deterministic mean version take the maximum initial rank
to be at most twice the mean, by the same averaging on $a,h-a$.
This completes Proposition~\ref{hex:cap} in arity $d$ from the strictly smaller
arity inputs and Proposition~\ref{hex:free} in arity $d$.

\section{Interpolation with separate blocks}\label{sec:chart}

\begin{proof}[Proof of Proposition~\ref{hex:chart}]
We adapt \cite[\S5, Proposition~5.1]{H} using the separate-block
construction of \cite[\S10.1]{A}. The identity suffices for $r=0$.
The one-slot case was proved in Section~\ref{hex:start}. Suppose
$d\ge2$ and $r\ge1$. Fix the equation index $e$ for the moment.
Write $X=\bigoplus_{i=1}^d X_i$ and let $\iota_i\colon X_i\to X$
be the inclusions. We use polynomials of degree at most one in each
block. Thus the homogeneous part of total degree $q$ has one
multilinear component for each $q$-element set of blocks.

\paragraph{Choosing the anchors.}
Let $\mathcal S_0$ be the span of the given equations, and take
their common zeros as the first set of anchors. Its density in $X$
is at least $p^{-r}$. Indeed, to impose one further equation,
fix all but one of its blocks. Each nonempty fiber of the preceding
equations is a linear subspace, since each original equation either
misses this block or is linear in it. The new equation keeps at
least a fraction $1/p$ of each such fiber.

For $i=0,\ldots,d-2$ perform the following descent, starting with
$\mathcal B_d=\mathcal S_i$. Within this descent $\mathcal B_q$
has degree at most $q$. At every stage its dimension is $O_{p,d}(r)$
and the current anchor density $\rho$ is at least $p^{-O_{p,d}(r)}$.
We verify these bounds as we proceed. All spaces and anchor sets
constructed during the descent are fixed before an anchor is sampled.

At degree $q=d,\ldots,2$, for $Q\in\mathcal B_q$ write
$\mu_Q=\Pr_{a\in X}[dQ_a=0]$ for the probability that its formal
differential vanishes. The probability is taken on the whole space.
Let $D^q Q$ denote the $q$th additive difference, independent of
base point. Then
\[
 \mu_Q^{2^{q-1}}\le
 \E_{v,h_2,\ldots,h_q\in X}e_p\big(D^qQ(v,h_2,\ldots,h_q)\big).
\]
Indeed $\mu_Q=\E_{v,a} e_p(dQ_a(v))$ by orthogonality. Apply
Jensen's inequality in $v$, then the $(q-1)$-fold difference bound
to the average in $a$. On a monomial of degree $q$ the derivative
chooses one block for $v$ and the successive differences assign the
remaining directions bijectively to the other blocks. Lower degrees
give zero. This proves
$D^{q-1}(dQ_\cdot(v))=D^qQ(v,\cdot)$ and the asserted bound.

Put $b=\dim\mathcal B_q$. Discard the anchors at which some $Q$
with $\mu_Q<\rho/(2p^b)$ has zero differential. A union bound
discards at most half the current density. On each remaining anchor
$a$ the subspace
\[
 K_a=\{Q\in\mathcal B_q:dQ_a=0\}
\]
has the property that every $D^q Q$ with $Q\in K_a$ has partition
rank at most $O_{p,d}(r)$, by \cite[Theorem~1.1]{CY} and the
lower bound on $\rho$. Apply the random assertion of
Proposition~\ref{hex:cap} to the linear map
$Q\mapsto D^qQ$ on $\mathcal B_q$ and the law of $K_a$ under
uniform sampling from these remaining anchors. At conditional
cost $p^{-O_{p,d}(r)}$ we may retain anchors for which all these
images belong to the ideal of one fixed list of $O_{p,d}(r)$
proper factors. This includes the case $q=d$, for which the
common-factor proposition has already been proved.

For $I=\{i_1<\cdots<i_q\}$ substitute $\iota_{i_j}x_{i_j}$ in
argument $j$ of $D^q Q$. The result is exactly the component of
$Q$ on $I$. Only the assignment matching directions to their
own blocks survives. Thus the construction works even if $p$
divides $q!$. Restrict the fixed factors along every such tuple,
using separate indices for different $I$. Denote the resulting
list by $(D_j)_{1\le j\le N_q}$, with $N_q=O_{p,d}(r)$, and
let $I_j$ be the $q$-set for index $j$.
Discard zero restrictions in forming this list. Each $D_j$
has nonempty proper support in $I_j$.

Let $K_*$ be the subspace of $\mathcal B_q$ for which the
component on every $I$ lies in the ideal of the $D_j$ with
$I_j=I$. It contains $K_a$ at every retained anchor. Choose
linear sections of the multiplication maps onto those ideal
components. For $Q\in K_*$ this gives
\[
 Q=Q_{<q}+\sum_j D_j M_{Qj},
\]
with $M_{Qj}$ linear in $Q$ and multilinear on the complement of
the support of $D_j$ in $I_j$. Keep the most frequent simultaneous
value $d_j=D_j(a)$, at reciprocal cost at most $p^{N_q}$.
Set
\[
 R_Q=Q_{<q}+\sum_j d_j M_{Qj},\qquad
 \mathcal B_{q-1}=\langle D_j\rangle+\{R_Q:Q\in K_*\}.
\]
The dimension is at most $N_q+\dim\mathcal B_q$ and the
degree at most $q-1$. For $Q\in K_a$ the polynomial
$A_Q=R_Q+\sum_j M_{Qj}(a)D_j$ belongs to $\mathcal B_{q-1}$ and
\[
 Q(y)-Q(a)= A_Q(y)-A_Q(a)
   +\sum_j (D_j(y)-d_j)(M_{Qj}(y)-M_{Qj}(a)).
\]
In particular $d(A_Q)_a=dQ_a=0$. Record this identity at the current
level. After the descent set
$\mathcal S_{i+1}=\sum_{q=1}^d\mathcal B_q$.
This contains $\mathcal S_i$. At each degree reduction the new
dimension and the negative logarithm to base $p$ of the new
density are bounded
by a fixed multiple of $1+b+\log_p(1/\rho)$. There are at most
$(d-1)^2$ such reductions, and the reset to $\mathcal S_{i+1}$
sums at most $d$ of the spaces already constructed. This proves
the claimed bounds throughout.

\paragraph{Simultaneous correction.}
Choose $a$ uniformly from the final anchor set. Work in the
polynomial ring over $\F$ on $t_1,\ldots,t_d$ modulo the
relations $t_i^2=0$. Put $t_J=\prod_{j\in J}t_j$. We seek a
vector $y$ satisfying the following coefficient condition for
every nonempty $J\subseteq[d]$.
\[
 y=a+\sum_{\varnothing\ne J\subseteq[d]}t_Jv_J,\qquad
 [t_J]Q(y)=0\quad(Q\in\mathcal S_{d-|J|}).
\]
For $k=1,\ldots,d$ put
\[
 L_k\colon X\longrightarrow\mathcal S_{d-k}^*,\qquad
 L_k(v)(Q)=dQ_a(v).
\]
For each $J$ of size $k$ choose a linear section $\sigma_J$ of
$L_k$ on its image, independently of the inputs. At $k=1$ set
$v_{\{j\}}=\iota_jx_j-\sigma_{\{j\}}L_1(\iota_jx_j)$.

For $k\ge2$, compute $\beta_J(Q)=[t_J]Q(y)$ for any polynomial
$Q$ before adjoining terms of order $k$. This functional is linear
in $Q$. Write $b_J$ for its restriction to $\mathcal S_{d-k}$. If
$Q\in\mathcal S_{d-k}$ and $dQ_a=0$, use the recorded identity at
$i=d-k$, starting at $q=d$. Since $D_j\in\mathcal S_{d-k+1}$,
all coefficients of $D_j(y)-d_j$ of orders less than $k$ vanish,
including the constant. The other factor has zero constant term.
Thus $\beta_J(Q)=\beta_J(A_Q)$. Descending with this critical polynomial
ends at a polynomial of degree at most one with zero differential,
hence at a constant. This proves that $b_J$ annihilates the kernel
of $Q\mapsto dQ_a$ on $\mathcal S_{d-k}$. By finite-dimensional
duality $b_J\in\operatorname{im} L_k$. Take $v_J=-\sigma_J b_J$.
Its contribution to the coefficient is exactly $dQ_a(v_J)$.
Terms for other $k$-sets do not affect this coefficient.

By induction $v_J$ is multilinear in the inputs with indices in
$J$, since only disjoint parameter sets can contribute to $t_J$.
Write $y^{(i)}$ for the block projections and define
\[
 \psi_e(\bigotimes_i x_i)=[t_{[d]}]\bigotimes_i y^{(i)}.
\]
This is multilinear in the raw inputs, so determines a linear map
on their tensor product. Each assignment of the $d$ parameters
to the $d$ output slots gives one pure tensor, hence the number
of summands is bounded by $d^d$. Every original equation $E$ on
$I$ satisfies $E(y^{(i)}:i\in I)=0$ in the entire ring, by the
anchor condition and $\mathcal S_0\subseteq\mathcal S_{d-k}$.
Multiplying this identity by the remaining output blocks and
extracting $t_{[d]}$ gives the required partial contraction.

\paragraph{Choice of sections and distribution.}
Choose $M=O_{p,d}(r)$ at least three larger than every
$\dim\operatorname{im} L_k$, with a common length for all anchors
and indices. For each nonempty $J$ independently sample $M$
uniform vectors in $X$, conditioning their images under $L_{|J|}$
to span its image. The failure probability is at most $p^{-3}$,
by a union bound over nonzero functionals on that image.
Let $B_J\colon\F^M\to X$ have these vectors as columns. Obtain
$\sigma_J$ by composing a section of $L_{|J|} B_J$ with $B_J$.
Make these section choices deterministically given the anchor and
the lists, before the raw inputs are drawn.

Consequently the coefficient of $t_J$ in
$y-a-\sum_jt_j\iota_jx_j$ takes values in $\operatorname{im}B_J$.
The fixed correction space in block $i$ can be taken to be the
projection of $\sum_J\operatorname{im}B_J$, of dimension $O_{p,d}(r)$.
This gives the particular chart used in Section~\ref{hex:pack}.
In the difference from the raw tensor, every surviving summand
uses at least one such correction. Choose one and expand its
$M$ coordinates. In each resulting term of the test against $T$
its nonempty set $J$ of raw inputs is one side of a partition
product. The other side contains the extra slot $Y$, even when
$J=[d]$. Thus the cost in partition rank is $O_{p,d}(r)$.

For the reference law draw the prescribed input tuple, an
unrestricted uniform anchor and unrestricted uniform lists.
For each query and $J$ use an independent uniform vector in
$\F^M$ for the coefficient of the correction in $B_J$. Use fixed
representations of the pure inputs in both constructions. The
reference law is independent of $e$. Restriction to the chosen
anchor set and the spanning events costs at most $p^{O_{p,d}(r)}$
in density ratio. Given the inputs and these data, all actual
correction vectors in the coefficient spaces are determined.
Matching them for $m$ queries has reference probability
$p^{-m(2^d-1)M}$. Integrating the event bound proves the asserted
domination, including for dependent input queries.
\end{proof}

\subsection{Permutation-stable regularization}

\begin{cor}[Equivariant regularization]\label{hex:reg}
Let $G\le S_d$ act on a product of spaces $V_i$ by permutations, with $V_i$ identical on each orbit. Given $m$ forms
on nonempty supports of size at most $k<d$, there are subspaces
$X_i\le V_i$, identical on $G$-orbits, of total codimension
$O_{p,d}(m)$ and a list of $O_{p,d}(m)$ generators on the restricted
spaces of sizes $2$ through $k$. Each support of a new generator is contained in a translate of an original support. Its ideal is $G$-stable and contains
the restricted input forms and all their translates. It has free
coordinates as in Proposition~\ref{hex:free}. The thresholds can be
raised by any fixed amount at the expense of the constants.
\end{cor}
\begin{proof}
The empty list needs no change. Otherwise start by taking
all translates, at cost at most $d!$ per input. Impose every
unary equation on its own slot. The unary spaces on an orbit
are identical and the sum of codimensions is at most the number
of unary equations. On each support keep representatives of a
basis of the generator classes modulo the lower ideal. This leaves
the ideal unchanged, hence stable, even if the representatives are
not carried into one another by $G$. Choose thresholds according to size, large enough for
freeness and for the strong initial list requirement of relative
common factors in every larger support. These choices can be made
from larger sizes down. Treat a failing $t$-space of smallest support
size first. Its lower list is strong, so Proposition~\ref{hex:cap}
captures the space by $O(t)$ strictly smaller generators. Adjoin all
their translates, impose new unaries and take bases again. At least
$t$ dimensions disappear at the selected size, with no additions at
that size or above. If $C t$ bounds the additions including all
translates, give a dimension in size $i$ weight $(2C+2)^i$.
For $W=2C+2$, losing $t$ directions at size $i\ge2$ releases
$tW^i$ units and all additions consume at most $CtW^{i-1}$
units, counting the unary codimensions among these costs. Thus the
process terminates and its entire cost is bounded by a fixed
multiple of the initial weight $O_{p,d}(m)$. Induction on the
replacements gives the asserted support condition. The final list
has free coordinates by Proposition~\ref{hex:free}.
\end{proof}

The invariant objects in general are the ideals
and the quotient spaces of generator classes. A choice of sections
need not commute with a stabilizer in modular characteristic.
One can transport sections along free support orbits, and on a
support fixed pointwise by its stabilizer every section works.
For a $p$-cycle with generators of size $<p$ these alternatives
cover all generator supports.

\section{Affine approximation of tensor tables}\label{sec:fit}
We now use the common distribution in
Proposition~\ref{hex:chart}. A single evaluation of the corrected
table suffices to find a large affine piece. Three coupled
evaluations allow us to recover linearity in each tensor slot.
For the latter passage we use Lemma~\ref{hex:matrix}, proved
independently in Appendix~\ref{hex:app:mean}.
\begin{prop}[Affine fitting]\label{hex:fit}
Let $j\ge2$, let $H$ be a subset of a finite $\F$-space $G$,
and let $T_h$ be a table of $j$-linear forms for $h\in H$.
Take $r\ge0$. Suppose at least $\theta |G|^3$ quadruples $a+b=c+d'$ in $H$
satisfy $\pr(T_a+T_b-T_c-T_{d'})\le r$, with $0<\theta\le1$.
Put $B=1+r+\log_p(1/\theta)$. There is an affine map $P$ on $G$
into the space of forms such that
\[
 \Pr_{h\in G}\bigl[h\in H,\ \pr(T_h-P(h))\le C_{p,j}B\bigr]
                  \ge p^{-C_{p,j}B}.
\]
\end{prop}
\begin{proof}
We adapt \cite[\S6.1, Proposition~6.1]{H}. Put $d=j-1$ and denote
the input spaces by $X_1,\ldots,X_d,Y$. Regard each table entry
as a linear map on \(U=\bigotimes_{i\le d}X_i\) with values in
$Y^*$. Write $\Omega$ for the given good quadruples and
$\theta_0=|\Omega|/|G|^3\ge\theta$. All masses on $\Omega$ use the
uniform law on that set.

For $e=(a,b,c,d')\in\Omega$ choose a partition presentation of its
defect of length at most $\lfloor r\rfloor$. From each product take
the factor missing $Y$. Apply Proposition~\ref{hex:chart} on these
equations to obtain a random map $\psi=\psi_e$ on $U$. For every
input $u$ we have
\[
  (T_a+T_b-T_c-T_{d'})(\psi(u),\cdot)=0.
\]
Take $D=O_{p,j}(B)$ bounding both the partition-rank cost of the
map and the logarithm to base $p$ of its distribution bound for
one or three queries. We sample $e$ uniformly and then the map
conditional on $e$.

\paragraph{A partition at each probe value.}
Fix $v\in U$ and write $f_v(h)=T_h(v,\cdot)$ for $h\in H$.
Among quadruples in $\Omega$ take those for which
$f_v(a)+f_v(b)=f_v(c)+f_v(d')$. Greedily choose an affine map
$G\to Y^*$ agreeing with $f_v$ on the first labels of as many
remaining quadruples as possible. These quadruples form one cell,
which we remove before the next choice. Use deterministic tie
rules. The procedure ends since a constant map can always remove
one quadruple.

Suppose the remaining set has size $\alpha |G|^3>0$. Let
$S\subseteq H$ consist of first labels occurring at least
$\alpha |G|^2/2$ times there. At least $\alpha |G|^3/2$ exact
quadruples have first label in $S$ and other labels in $H$.
For a character $\xi$ of $Y^*$ and $A\subseteq H$, put
$f_{\xi,A}(h)=\one_A(h)\xi(f_v(h))$, extended by zero. Write
$N(A_1,A_2,A_3,A_4)$ for the count of all exact quadruples with
labels in the indicated sets, divided by $|G|^3$, without imposing
membership in $\Omega$. Character orthogonality in $Y^*$, followed
by Fourier inversion on $G$, gives
\[
  N(S,H,H,H)
   \le \E_\xi\|f_{\xi,S}\|_{U^2}\|f_{\xi,H}\|_{U^2}^3
   \le \big(\E_\xi\|f_{\xi,S}\|_{U^2}^4\big)^{1/4}
   = N(S,S,S,S)^{1/4}.
\]
Indeed the inner Fourier sum is a product of four Fourier
coefficients, the last two conjugated, summed over a common
frequency. Apply H\"older there, use $\|f_{\xi,H}\|_{U^2}\le1$
and apply H\"older in $\xi$. Thus $N(S,S,S,S)\ge(\alpha/2)^4$.
Graph polynomial Freiman--Ruzsa \cite[Proposition~7.3]{GP} gives
an affine map agreeing on at least
$c_p\alpha^{C_p}|G|$ labels in $S$ for positive constants.
Every such label accounts for at least $\alpha|G|^2/2$ remaining
quadruples. The greedy choice does at least as well.

If $a_*$ is the number of remaining exact quadruples divided
by $|\Omega|$, then
$\alpha=\theta_0 a_*$. Enlarging $C=C(p)\ge1$ if necessary, the
next cell has mass at least $p^{-CB}a_*^C$. Hence for any $t\ge0$
the total mass of cells smaller than $p^{-t}$ is at most
$p^{B-t/C}$. At the first such cell even the entire remaining mass
is bounded by this quantity.

\paragraph{Intersections of cells.}
For fixed $(e,\psi)$ and a raw tuple $u=(x_1,\ldots,x_d)$ we use
$\psi(u)$ as shorthand for $\psi(\bigotimes_i x_i)$. At this
value there is a unique cell containing $e$. Write
$C(u)\colon G\oplus\F\to Y^*$ for the linearization of its affine
map, so the affine value at $h$ is $C(u)\hat h$ with $\hat h=(h,1)$.
Put $F_h(u)=T_h(\psi(u),\cdot)$.

Use a single uniform raw tuple and, for each slot $i$, the coupled
three-point query with that coordinate taking the values
$x_i,x'_i,x_i+x'_i$ and all other coordinates shared. All basic
draws are independent uniform, also independent of $(e,\psi)$.
For a query of length $l\in\{1,3\}$, let $b_*$ be the mass of the
intersection of the $l$ chosen cells. It is positive since $e$
belongs to all of them.

At any fixed tuple of $l$ reference values in $U$, let admission
mean that $e$ belongs to a cell at each value. For uniform $e$
the probability of admission with $b_*<p^{-z}$ is at most
\[
                 l p^{B-t/C}+p^{lt-z}.
\]
The first term bounds the probability of using a small cell.
At each value there are at most $p^t$ other cells, hence at most
$p^{lt}$ intersections of these, each counted only if its mass is
smaller than $p^{-z}$. Integrate over the reference law, independent
of $e$, and use the distribution bound conditional on each $e$.
Admission is certain for the actual queries. Taking $t=z/(2l)$
gives, for $z\ge0$,
\[
 \Pr[-\log_p b_*>z]\le
 \min\{1,\ p^D(l p^{B-z/(2lC)}+p^{-z/2})\}.
\]
Splitting the integral at $2lC(B+D+2)$ and integrating the
exponential tail gives $\E[-\log_p b_*]\ll_p B+D$.

\paragraph{Recovering multilinearity.}
At most $|G|^2$ quadruples have a specified first label. Thus the
intersection represents first labels of ambient density at least
$\theta_0 b_*$. Every such $h$ satisfies $F_h(u)=C(u)\hat h$ at
all the queried inputs. For a single query let $g(u)$ be the
ambient density of all $h\in H$ satisfying this equality. In an
$i$th three-point query the matrix
$\delta_i C=C(\ldots,x_i,\ldots)+C(\ldots,x'_i,\ldots)
-C(\ldots,x_i+x'_i,\ldots)$ kills the represented $\hat h$,
since $F_h$ is multilinear. Counting points in its kernel gives
\[
 (\theta_0 b_*)|G|\le p^{1+\dim G-\rk\delta_i C},
 \qquad \rk\delta_i C\le1-\log_p(\theta_0 b_*).
\]
By averaging the sum of the resulting bounds, choose a single
$(e,\psi)$ for which
\[
  \E_u[-\log_p g(u)]
       +\sum_{i=1}^d \E_{\mathrm{test}\ i}\rk\delta_i C
        \ll_{p,j} B .
\]
Here the ordinary inputs in each expectation are uniform.

Apply Lemma~\ref{hex:matrix} in the order $i=1,\ldots,d$.
Fix the later inputs and use the earlier, already linearized
inputs as the $i-1$ side blocks. The correction has mean rank
bounded by a constant times the current $i$th mean defect,
also after averaging over the later inputs. If its mean rank
is $m_i$, the mean defect at any later slot increases by at most
$3m_i$ by subadditivity, since each vertex of that test is
uniform. The other linearities already obtained are preserved.
There are $d$ steps, giving a multilinear matrix-valued function
$A$ with
\[
             \E_u\rk(C(u)-A(u))\ll_{p,j}B .
\]

\paragraph{Selecting the affine table.}
At each $u$ partition the agreeing labels by the value of
$(C(u)-A(u))\hat h$. There are at most $p^{\rk(C(u)-A(u))}$
values. By Cauchy--Schwarz, two independent uniform labels of $G$
land in the same agreeing class with probability at least
\[
           g(u)^2p^{-\rk(C(u)-A(u))}.
\]
Averaging in $u$ and applying Jensen to $x\mapsto p^{-x}$ gives
a lower bound $p^{-O_{p,j}(B)}$. Fix a second label $h_0\in H$
by averaging and set
\[
   P(h)(u)=F_{h_0}(u)+A(u)(h-h_0,0).
\]
This is affine in $h$ and multilinear in $u$, with values in $Y^*$.
Whenever $h$ and the fixed $h_0$ lie in the same agreeing class
at $u$, we have
\[
 F_h(u)-F_{h_0}(u)=C(u)(h-h_0,0)=A(u)(h-h_0,0),
\]
so $F_h(u)=P(h)(u)$.
Consequently, regarding these functions as forms with final slot
$Y$ and averaging in that slot,
\[
 \frac1{|G|}\sum_{h\in H} b(F_h-P(h))
    =\frac1{|G|}\sum_{h\in H}\Pr_u[F_h(u)=P(h)(u)]
    \ge p^{-O_{p,j}(B)}.
\]
Keeping the terms at least half this lower bound retains ambient
density $p^{-O_{p,j}(B)}$. The rank comparison
\cite[Theorem~1.1]{CY} bounds the partition rank of $F_h-P(h)$
there by $O_{p,j}(B)$. Finally $\pr(T_h-F_h)\le D$ for every $h$
by the chart property, proving the proposition.
\end{proof}

\section{Simultaneous symmetry and uniform bounds}\label{sec:sym}
In Sections~\ref{sec:sym}--\ref{sec:close-sym} the structural input is
Corollary~\ref{hex:reg}, including the freedom to choose lifts in
Proposition~\ref{hex:free}. We first give the finite statement.
The limiting construction below will only be used to obtain
constants independent of the dimensions.

\subsection{The family problem}
A finite nonempty set $S$ has colored slots bearing identical spaces
within a color. The group $G$ is the product of the symmetric groups
of the colors. Choose a sign twist independently on each color.
Use the resulting twisted action throughout. A label is a
multilinear form on a nonempty set of slots. A family has an extra
linear parameter $\lambda$ on which the group acts trivially. The
ideal of a list consists of sums of products of labels with arbitrary
multilinear forms on the complementary slots and the parameter.
Proper means that no label uses all of $S$. Linear cost means that
a common list has length $O_{p,|S|}(r)$ for input length $r$.
We need uniformity in all dimensions including that of the parameter.

More explicitly, let $\Lambda$ be the parameter space, so
$T\colon\Lambda\to W_S$ is linear. For a list $\mathcal B$ we
write $T\in(\mathcal B)_S$ when
\[
 T(\lambda)=\sum_{b\in\mathcal B} b\, U_b(\lambda),
 \qquad U_b\colon\Lambda\longrightarrow W_{S\setminus J_b}
 \text{ linear}.
\]
Here $J_b$ denotes the support of $b$. A strict ideal on a given
block uses only nonempty strict subsets of that block. A color
profile specifies the multiplicity of each color. To include a
slot that must be fixed, give it its own singleton color. A twisted
action means the ordinary permutation of slots multiplied by the
product of the prescribed sign characters.
\begin{thm}[Simultaneous symmetry]\label{sym}
Suppose all $gT-T$, $g\in G$, belong to one proper ideal of $r$
labels. Choose an active color $A$ of size at least two and
$i_0\in A$. There is a linear family $T^*$ fixed by the stabilizer
of $i_0$, with $T-T^*$ in a common proper ideal of linear cost.
For $i\in A$ set $T_i=gT^*$ for any $g$ with $gi_0=i$. We can
choose $T^*$ so that
\[
 T_j(\lambda)-T_i(\lambda)
   =\sum_{a=1}^{m}\ell_a(\lambda)Q(x_a)_{ij},
 \qquad m\ll_{p,|S|}r,\qquad \ell_a\in\Lambda^* .
\]
The sum is empty except in the following cases.
\begin{itemize}
\item At $p=2$ take $Q(x)=\gamma_2(dx)$ on two copies of one
color profile.
\item At $p=3$ take $Q(x)=x\gamma_2(dx)$ on three copies of one
profile, only when the number of signed slots on a copy is odd.
\end{itemize}
The copies fill $S$, are of size at least two and have equal counts
of every color. Each $x_a$ is an invariant degree-zero cochain
for the induced twisted action on one copy. In the absence of
sources $T^*$ is $G$-fixed. If all colors are singletons take
$T^*=T$. If full labels are allowed both for defects and for the
correction, one can always take $T^*$ to be $G$-fixed.
\end{thm}

Here $d$ is deletion on arrays and $\gamma_m$ sums over unordered
placements on $m$ disjoint copies. The two-index array $T_j-T_i$ is
$dT_\bullet$. When all differences vanish, the one-index array is
constant and its value is fixed. The induction also gives the
exceptional-source test below, including removal of sources
in a common strict ideal on one copy.

\paragraph{Induction.}
Induct on physical arity, proving the cohomology calculation for
each choice of active and passive colors, then symmetry for the
whole arity by induction on the order of the group. The graded
calculation needs symmetry, including the exceptional-source test,
only on strictly smaller sets. With one physical slot there is no
group action to correct. Cases of zero defect are immediate.

\subsection{The category of coefficient spaces}\label{ind}
The cost parameter may tend to infinity. Products of two
lists of linear size need not span a space of linear dimension.
We keep their marks on separate supports throughout the proof.

Fix a nonprincipal ultrafilter on the positive integers and a
sequence $r_\nu\ge1$. Work first in the additive category
$\mathcal V$ of sequences of finite-dimensional $F$-spaces,
with morphisms sequences of linear maps modulo equality on an
ultrafilter-large set. Call these spaces and maps internal. Work with a
skeleton to avoid size issues. Finite direct sums, tensor products, kernels,
images and cokernels are computed componentwise. Every morphism
admits a generalized inverse by choosing one componentwise, and
every short exact sequence splits. An internal space is small if
its dimension is at most $C r_\nu$ on an ultrafilter-large set,
for some ordinary constant $C$. Tensor products of two small spaces
are not presumed small.

We work in the category
of additive functors $\mathcal V^{\rm op}\to F\text{-}\mathrm{Vect}$,
identifying $U$ with $\operatorname{Hom}(-,U)$. The
category of internal spaces mapping to a functor is filtered by
direct sums and coequalizers. Every additive functor takes split
sequences to split sequences. The colimit of the representables in this diagram recovers the
functor by evaluation on internal spaces. Exactness is objectwise.

Internal tests are compact projectives by evaluation. Thus two maps from an
internal test to a filtered colimit, represented at given stages,
are equal precisely when they become equal at a common later
stage. This holds for tests of any internal dimension. Extend tensor products
by filtered colimits in each factor. Tensoring by an internal space
has both adjoints given by tensoring by its internal dual, by the
internal evaluation and coevaluation formulas. Thus it is exact,
and the same holds for general objects by exactness of filtered
colimits. Finite permutation invariants, kernels, homology and any
fixed finite page of a bounded filtered complex commute with these
colimits.

For an object $M$ let $\mathcal L M$ be the sum of the images of
all small internal spaces mapping to $M$. Every compact test mapping to $\mathcal L M$ factors
through a small internal space, by compactness, finite sums and
projectivity. This functor is idempotent and exact. It preserves
epimorphisms by projectivity. For a subobject $N$ of $M$, a
compact test into $N\cap\mathcal L M$ factors in $M$ through a
small internal space $Q$. Restrict $Q$ to the internal image of
the map from the test. This image is a summand and maps into
$N$, giving $N\cap\mathcal L M=\mathcal L N$. In particular
cohomology commutes with taking the small part.

For every physical slot choose an internal vector space of inputs.
Let $W_D$ be the colimit of spaces of multilinear forms on $D$
after restriction to internal subspaces of codimension $O(r_\nu)$,
identical within each color. These restrictions are directed by
intersections. They commute with forming tensor products on disjoint
slots since common restrictions are cofinal. After splitting a
color, independent further restrictions can always be made common
again. Cochains on the raw spaces below are computed after these
restrictions. Their finite systems of linear identities can be
realized on an actual common restriction.

The ideal of all small labels on a specified set of supports is
the sum of the images of
$\mathcal L W_B\otimes W_{D\setminus B}\to W_D$
for those $B$. An internal family in this ideal is exactly one
which uses $O(r_\nu)$ common labels on these supports after a
common restriction. Indeed lift the family into the displayed
finite sum before taking its image, and realize all its marked
factors through small spaces at one stage. Conversely, a list
of the stated size gives such a factorization. This principle
applies also to products with several marked factors. A family
of forms with parameter $\Lambda$ is tested by the entire
internal space $\Lambda$, so no pointwise choice across its
members is sufficient.

We use a bounded number of simultaneous refinements, independent
of $\nu$. The union of their lists costs $O(r_\nu)$ independently
of the dimension of the test.

We call a general object $M$ small if $\mathcal L M=M$.
This property passes to subobjects, quotients and extensions by
exactness. For an internal space it agrees with the dimension
condition by applying the factorization property to its identity.

One cannot test identities of limiting maps on individual vectors.
For instance let $U_\nu$ have dimension $\nu r_\nu$. Every internal
map from the unit into $U$ dies in $U/\mathcal L U$. The quotient
map on $U$ itself is nonzero, since otherwise the identity of $U$
would factor through a small internal space. The following argument
keeps the full parameter throughout.

All final statements using proper ideals in arity at least two
return to the original spaces by applying the same projections
within each color. Telescoping in the slots costs only the defining
unaries of the restricted domains, with arbitrary parameter
multipliers. To see why the constants are uniform, a failure of
a linear estimate would give examples on which even cost
$\nu r_\nu$ failed, after fixing one profile and prime. Applied
to the sequence, the colimit proof returns a common finite
multiple on an ultrafilter-large set, a contradiction. The
asymptotic comparison itself does not require effective constants.

\subsection{Filtered complexes}
Spaces of cochains carry a decreasing finite filtration. The
zeroth page is the associated graded with the induced differential.
On the $i$th page a class of weight $w$ can be represented by
a cochain in filtration $w$ whose differential belongs to
filtration $w+i$. Its differential there induces the page map.
Taking homology gives the next page. At stabilization one obtains
the successive quotients of the filtration of cohomology by the
images of the filtered subcomplexes. These statements follow by
the usual filtered complex construction or by taking cycles and
boundaries on compact tests, which are exact functors. We will
keep track of the representatives which realize the jumps.

For use below, let $D^\bullet$ be such a complex, with
differential $d$ and filtration $F^w$. Suppressing the cochain
degree, put
\[
 Z_s^w(D)=F^wD\cap d^{-1}F^{w+s}D,\qquad
 E_s^w(D)=\frac{Z_s^w(D)}
 {Z_{s-1}^{w+1}(D)+d Z_{s-1}^{w-s+1}(D)}
 \quad(s\ge1).
\]
Here $Z_0^w=F^wD$. The formula follows by taking the cycles
and boundaries of the preceding page, starting with $F^w/F^{w+1}$.
In particular a witness for equality on a page consists of maps
into the two spaces in its denominator.

\begin{lem}[Lifts of families and finite diagrams]\label{lem:family-lifts}
The following rules hold in the category above.
\begin{enumerate}
\item A bounded complex of small objects is a filtered colimit
of bounded complexes on small internal spaces. The same assertion
holds for flags $I_b\subseteq Z'_b\subseteq Z_b$ equipped
with short exact sequences
\[
 0\longrightarrow Z'_b\longrightarrow Z_b
 \xrightarrow{\pi_b} T_b\longrightarrow0 ,
\]
where all vertices are small and the $T_b$ are prescribed finite
sums of components of the $I_c$ of strictly smaller physical size,
with degree shifts.
All indices and degrees range over fixed finite sets. In a separate
residual factor no smallness condition is needed.
\item Identities of natural linear maps on these internal diagrams
pass to the limiting diagram for constructions using finite sums,
tensor products, permutation invariants, kernels, images, quotients
and homology. This applies to a word operation given on representatives
when its class is linear and natural on every internal diagram.
\item Consider a short exact sequence of complexes
$0\to D\to C\to Q\to0$, with $D$ filtered. A compact family of
cycles of $Q$ whose connecting classes belong to $F^wH(D)$
lifts to a family in $C$ with differential in $F^wD$. A family
of equalities in $E_s^w(D)$ on an internal test admits witnesses
on that same test. If the given cycle map, or respectively the
difference of the chosen representatives in the page denominator,
factors through a small internal space into the indicated subobject,
its lift or witness can be chosen through that space. Smallness
of the common page class alone gives no such conclusion.
\end{enumerate}
\end{lem}
\begin{proof}
For the first assertion use a finite directed graph of the
indicated spaces and maps, with the linear relations $d^2=0$
or $\pi_b|_{Z'_b}=0$. In the flag case use separate arrows to
the components of $T_b$. Paths have bounded length, since the
quotient arrows decrease size and the remaining arrows go along
inclusions. For complexes the degrees are bounded.

Fix the limiting diagram $M$. The category of internal diagrams
$D$ with the indicated linear relations and a map to $M$ is
filtered. Direct sums give upper bounds, and cokernels of
differences coequalize parallel arrows over $M$. Its colimit
recovers $M$ vertex by vertex. Indeed a map from an internal
space $P$ at a vertex extends to a diagram map by placing a copy
of $P$ along every path from that vertex, including the empty
path, and imposing the relations. If two maps out of $P$ have
equal images, the same construction supplies parallel maps
which can be coequalized after a common upper bound.

For each small target vertex choose a factorization of
$D_v\to M_v$ through $a_v:D_v\to A_v$ with $A_v$ small internal.
In the marked diagram put
\[
 N_v=\bigcap_{\pi:v\leadsto w}\ker(a_wD_\pi).
\]
The empty path ensures that $N_v$ dies in $M_v$. Concatenation
of paths makes the $N_v$ a subdiagram. The quotient $D_v/N_v$
embeds into the sum of the $A_w$ indexed by these paths, hence
is small internal. The relations descend. This construction is
made before tensoring with the independent residual diagram.

For flags it remains to impose exactness. In the quotient
diagram replace $I_b,Z'_b$ by their images in $Z_b$, composing
incoming arrows with the projections to the new $I_b$. The maps
to $M$ factor since the target inclusions are monic. Enlarge
$Z'_b$ to the kernel of the resulting $\pi_b$. Its map to $M$
lands in the target kernel. Adjoin to $Z_b$ a copy of a complement
of $\operatorname{im}\pi_b$ in $T_b$, mapped identically to that
complement, lifting its map into the limiting target through the
limiting epimorphism by projectivity. This changes neither the
kernel nor any $I_b$. All these operations preserve small internal
size, and may be performed degree by degree. Every initial diagram
thus maps over $M$ to one of the required kind. Applying this
construction to upper bounds and coequalizers proves filteredness
and cofinality of the latter diagrams.

For the second assertion, each listed construction commutes with
filtered colimits. For a repeated tensor power use the cofinal
diagonal in the finite product of the indexing categories. In
particular, on a test space $P$ at an internal vertex one may
choose a basis componentwise and extend a nonlinear representative
on that basis linearly. If the class operation on each component
has been proved linear and natural for all maps of the finite
diagrams, the resulting maps to the subquotient are independent
of these bases and commute with transition maps. This is an
identity of internal maps before taking the colimit. The same
reasoning applies when representatives require linear choices
of preimages, provided independence of those choices in the
subquotient has been proved. A new single marked letter chosen
in this way on a small vertex uses only $O(r_\nu)$ representatives.
On a tensor product of vertices one instead takes tensor products
of the chosen maps. One never needs one new marked letter per
basis vector of the tensor product.

For the third assertion let $P$ be the test object, let $z$ be
the given cycle family in $Q^j$, and lift it to $c:P\to C^j$.
Then $dc$ is a cycle family in $D$. By projectivity lift its
class to a cycle $a:P\to F^wD^{j+1}$ using the definition of
$F^wH(D)$. The difference $dc-a$ lifts through $d:D^j\to
\operatorname{im}d$, say to $u$, and $c-u$ suffices. Equivalently
the map
\[
 \{c\in C^j\mid dc\in F^wD^{j+1}\}\longrightarrow
 \{z\in Z^j(Q)\mid\delta[z]\in F^wH^{j+1}(D)\}
\]
is an epimorphism, where $\delta$ is the connecting map. For equality on
a page lift the difference of two representatives through the
sum map
\[
 Z_{s-1}^{w+1}(D)\oplus Z_{s-1}^{w-s+1}(D)
       \longrightarrow Z_s^w(D),\qquad (a,h)\longmapsto a+dh
\]
onto its image. In either argument, if the input lands in a
small subobject, factor through a small internal space mapping
to that subobject first. For arbitrary $P$, witnesses in ideals
still have common lists by the characterization in
Section~\ref{ind}.
\end{proof}

A consequence used when inserting a differential into a longer
word is worth recording. Suppose two maps into $Z_s^w$ differ by
$a+dh$ as above, and a second map has values in $Z_s^v$.
Multiply on disjoint sets and transfer over placements, using
a product which preserves the sum of the weights and satisfies
the cochain product rule. The transferred maps agree on $E_s$
at weight $w+v$. Indeed the product with $a$ has weight at
least $w+v+1$, and the term obtained by differentiating the
second map in the product with $h$ has weight at least
$(w-s+1)+(v+s)=w+v+1$. The product with $h$ has weight at least
$w+v-s+1$ and differential of weight at least $w+v$.
The remainder has differential of weight at least $w+v+s$
since the original maps are page cycles. These are precisely
the two denominator conditions. The argument takes place on
the tensor product of the two test spaces, so it also applies
after precomposition by a map into that product.

\section{The associated graded of actual cochains}
\label{sec:grdec}
Apply Corollary~\ref{hex:reg} in the current arity. In strictly
smaller arities assume Theorem~\ref{sym} and the test for exceptional
sources proved at the end of Section~\ref{sec:close-sym}.
A central issue is that fixed vectors in a quotient need not lift
to fixed vectors. We therefore keep the images of actual cochains
in two different quotients.

\subsection{The two coefficient complexes}
Let $S$ have one active color $A$ and any number of passive colors,
including possible individually fixed singleton spectators.
Let $G$ be the product of the permutation groups on all colors,
and twist the slot action by the sign character independently
on each prescribed color. Write $\epsilon_c=1$ on twisted colors
and $\epsilon_c=0$ otherwise. For $D\subseteq S$ use the induced
colors on $D$. Let $C_D^j(M)$ denote equivariant alternating
arrays on $j$ distinct selected positions of $A\cap D$, with
the signed action on $M$. For an array $u$ write
\[
 (du)_{i_0,\ldots,i_j}=
      \sum_{\nu=0}^j(-1)^\nu
          u_{i_0,\ldots,\widehat{i_\nu},\ldots,i_j}.
\]
In particular $(dx)_i=x$ for a degree-zero cochain and
$(du)_{i,j}=u_j-u_i$ for a one-index array. Each pair of
deletions appears with both signs in $d^2$, so $d^2=0$. Evaluation at one ordered
subset identifies the array space with the fixed space for the
product of the passive permutation groups and the groups on
selected and unselected active positions, with the twist on
the selected group toggled. We call these the entry colors, with
their indicated twists. With no active slots the complex consists
of passive twisted invariants in degree zero.
We work after taking the directed limit of common restrictions of
codimension $O(r)$ on the slot spaces, identical within each color.
At every finite stage impose all
listed unaries, taking a further common restriction when needed.
All proper ideals in the original physical arity at least two
permit these unary errors. In this limit
$\mathcal L(W_{\{i\}})=0$ since a compact family of $O(r)$ linear
forms vanishes on the intersection of their kernels. No restriction
is put on the separate parameter space.

Write $J_D^{<}$ for the ideal on $D$ of small labels on nonempty
proper subsets, and for $D\ne\varnothing$ put
\[
 J_D=J_D^{<}+\mathcal L(W_D),\qquad
 E_D=J_D/J_D^{<},\qquad R_D=W_D/J_D.
\]
Set $J_\varnothing=0$, $R_\varnothing=F$. Use the complexes
\[
 \begin{split}
 g_D&=\mathcal L\big(\operatorname{im}
       (C_D^\bullet(W_D)\longrightarrow C_D^\bullet(W_D/J_D^{<}))\big),
       \quad D\ne\varnothing,\\
 h_D&=\operatorname{im}
       (C_D^\bullet(W_D)\longrightarrow C_D^\bullet(R_D)).
 \end{split}
\]
Thus $g_D$ embeds in $C_D^\bullet(E_D)$. Indeed any small compact
family of classes that lifts can be lifted linearly, giving $O(r)$
actual forms in each of boundedly many entries. Conversely if a
liftable family has entries in $E_D$, its image is small, since
$E_D$ is small and so is its finite direct sum over the indices.
This also shows $g_D=\operatorname{im}
(C_D^\bullet(J_D)\to C_D^\bullet(E_D))$.
The small functor here is taken degree by degree.

\subsection{The filtration by disjoint supports}
We filter $J_S^{<}$ by products with specified supports.
A pattern has $b\ge1$ disjoint nonempty proper marks of total
size $e$, with residual set $R$ their complement. Its space is
the image of the product of the $\mathcal L(W_B)$ on marks $B$
and $W_R$. All patterns are retained, including those containing
a pure spectator mark. Order the levels by increasing $b$, then
decreasing $e$, and take the space at a level to be the sum of
that level and all later levels. Filter cochains by intersection,
so the entries must lie in that space and the arrays must be
actually equivariant. The optional trivial parameter factor
may be adjoined throughout.

\begin{prop}[Graded pieces of the equivariant complex]\label{prop:grdec}
At level $(b,e)$ the associated graded complex of
$C_S^\bullet(J_S^{<})$ is naturally
\[
 \bigoplus_{\mathcal P/G}
 \left[
 \left(\bigotimes_{B\in\mathcal P} g_B\right)\otimes h_R
 \right]^{\Pi_{\mathcal P}},
\]
where the sum is over orbits of patterns at this level and
$\Pi_{\mathcal P}$ permutes marks of identical color profile.
With the selected indices ordered by blocks, the tensor products
have total cochain degree and the usual cochain differential with
Koszul signs. Interchanging adjacent equal-profile marks of
degrees $j,k$ has sign $(-1)^{jk+t}$, where
$t=\sum_c\epsilon_c |B\cap c|\pmod 2$ is the parity of the
twisted slots in one mark. Indeed the selected orientation gives
$(-1)^{jk}$ and the physical permutations give $(-1)^t$.
Equivalently suspend the parity of this type by $t$. For
an ordered list of blocks with parities $t_i$, the basis change
with sign $(-1)^{\sum_{i<l}t_i j_l}$ changes the interchange
sign to $(-1)^{(j+t)(k+t)}$ and the preceding-factor signs
in the differential to the corresponding total parities.
Thus repeated types use graded permutation invariants.
The residual factor is distinguished. If filtering
$J_S$ instead, the additional initial level with a single whole
mark is $g_S$. For the filtration on $W_S$ including this
additional level, the initial quotient by $J_S$ gives $h_S$.
\end{prop}
\begin{proof}
All verifications can be made on a compact family at a time.
Images into a filtered union factor through one stage and any
finite collection of identities in the limit holds at a common
later stage. Simultaneous choices of lifts of compact families
use linear sections on the finite vector spaces. Only a bounded
number of slot configurations, groups and array entries is involved.
In particular an auxiliary parameter can be arbitrarily large,
even when every label space is restricted to dimension $O(r)$.
No dimension bound on a tensor product of two small spaces is used.

\paragraph{Finite coordinates and refinements.}
A stage $\sigma$ consists of an internal common restriction and
a list on proper supports as in Corollary~\ref{hex:reg}, on that
restriction, of length $O(r_\nu)$. Write $W_D^\sigma$ for the
restricted spaces of forms, $A_D^\sigma$ for the ideal component
of this list, and $A_D^{\sigma,<}$ for the part generated by
supports strictly contained in $D$. Put
\[
 E_D^\sigma=A_D^\sigma/A_D^{\sigma,<},\qquad
 R_D^\sigma=W_D^\sigma/A_D^\sigma .
\]
These are finite-stage generator and residual spaces. In
particular $E_D^\sigma$ is small internal. The stability of
$A^\sigma$ implies that of its strict parts by summing over
proper subsets. Thus slot transports act on these quotients
even when there is no equivariant section. A refinement $\tau$
has smaller input spaces and contains the restrictions of the
old ideal in its new ideal on every support. To obtain a common
refinement, intersect the input restrictions, include the old
lists and all additional small lists desired, and apply
Corollary~\ref{hex:reg} again. We may also require common
restrictions across colors that were previously split.
All of this uses only finitely many lists, each of linear cost.
Restriction induces maps $E_D^\sigma\to E_D^\tau$ and
$R_D^\sigma\to R_D^\tau$. Neither is required to be injective.

Every finite collection of compact presentations in the ideal
and of identities among such presentations can be put at one
stage. Indeed realize the presentations and the identities on
a common restriction, as in Section~\ref{ind}, then regularize.
For nonempty $D\subsetneq S$, the colimits of $E_D^\sigma$ and
$R_D^\sigma$ are $E_D$ and $R_D$, respectively. To see this,
the colimit of $A_D^\sigma$ inside $W_D$ contains the images
of all small lists on subsets of $D$, including $D$ itself,
and is contained in their sum. The same argument using only
strict subsets identifies the colimit of $A_D^{\sigma,<}$.
Now use exactness. We take $R_\varnothing^\sigma=F$.

At a stage define each filtered level by the original pattern
rule, with $A_B^\sigma$ on a mark $B$ and $W_R^\sigma$ on the
residual. Its colimit gives the required level. Indeed every
prescribed small label list is admitted at some stage. In the
other direction $A_B^\sigma$ may have large dimension, but it
is generated by a small list on subsets of $B$. Expand a member
of $A_B^\sigma$ using one such label, absorbing its multiplier
into the residual. Doing this on each mark gives disjoint marks,
with the same number and no greater total marked size. Hence the
result lies in the stated level. This is a containment for the
sum over a level and all later levels. No smallness of
$A_B^\sigma$ as a space is needed.

\paragraph{Unrestricted coordinates.}
Before taking equivariant cochains the associated graded at
$(b,e)$ is the direct sum, over patterns at this level, of
\[
 \left(\bigotimes_{B\in\mathcal P}E_B\right)\otimes R_R.
\]
Here and below $R$ in the subscript denotes the residual set.
It suffices to prove the formula at a stage and then take the
filtered colimit. Replace a marked factor by its class modulo
$A_B^{\sigma,<}$. The error decreases the marked size or
increases the number of marks. Replacing the residual factor
by its class modulo $A_R^\sigma$ introduces an additional mark
in the error. Thus multiplication of lifts defines the map
on the indicated tensor product at that stage, independently of
the lifts. It is onto the graded piece after summing over patterns.

Choose arbitrary sections of the two sorts of quotient spaces.
In the coordinates of Proposition~\ref{hex:free}, expansion of a
marked input in $A_B^\sigma$ retains at least one generator
on a subset of $B$. Distinct marks retain distinct generators.
In particular a product in a later level has zero coefficient
on every target pattern at this level. For a product at this
level to have such a coefficient, every original mark must
remain on exactly its original support, and the residual can
supply no generator. Uniqueness of the coordinates therefore
gives injectivity. The multiplication description proves
compatibility with all refinements and slot transports.

The associated graded of the actual equivariant cochains injects
into equivariant cochains on the unrestricted graded object by
left exactness. At one orbit and one
distribution of selected indices the latter are the tensor product
of the internal fixed spaces, followed by invariants for the
permutations of identically decorated blocks. This follows by
evaluation at a representative pattern and at the specified selected
subset. Varying the distribution gives precisely the tensor product
complex with the block permutations, since deletion occurs in one
block at a time. It remains to determine the image of actual cochains.
In particular no exactness of fixed spaces on quotients is presumed.

\paragraph{Necessity of liftable factors.}
Realize an actual compact family of filtered cochains and its
pattern presentations at a stage $\sigma$. At one entry and
one target pattern the graded coefficient is fixed under the
internal entry groups on the separate blocks. Each such group
acts on its own factor, with its entry twist. Its fixed subspace
tensored with all other factors gives precisely its invariants,
by exactness of tensor product.

For the residual factor take a linear section on the entire
internally fixed subspace of $R_R^\sigma$. Its defects lie in
$A_R^\sigma$, so Theorem~\ref{sym} in smaller arity, with full
labels permitted, gives fixed replacements on this entire
space modulo a common list. The images in the limit therefore
belong to $h_R$. The empty residual is immediate. For a mark
$B$ take the internally fixed subspace of $E_B^\sigma$, with
its entry colors. A linear section into $A_B^\sigma$ has
defects in $A_B^{\sigma,<}$. In the absence of an exception
apply the smaller-arity theorem with proper errors. The fixed
lifts on this small internal domain give membership in $g_B$.
These uses of Theorem~\ref{sym} are componentwise, with the
dimension-independent constants already obtained in the
smaller physical arity.

\paragraph{The cyclic projection test.}\phantomsection\label{sec:cyclic-test}
We prove the support assertion needed when $B$ admits an
exception. It is also used in Section~\ref{sec:close-sym} to
verify the inductive test itself. Write the target pattern
as $\mathcal P=\{B,D_1,\ldots,D_{b-1}\}$ with residual $R$.
Partition $B=C_1\sqcup\cdots\sqcup C_p$ into copies with
identical entry colors, and identify corresponding positions.
Let $s$ cycle the copies, fixing everything outside $B$.
It preserves the selected set. Its entry character is $+1$
in $F$ since it is a product of $p$-cycles. Write $\mathcal P'$
for the split target, replacing $B$ by the $C_j$.

At a refinement $\tau$ choose the sections used in free
coordinates as follows. Transport both generator sections and
residual sections on all moved supports by the ordinary action
of $s$. This is consistent since $p$ is prime and each such
orbit has length $p$. On a stable support choose arbitrary sections.
On each $C_j$ identify the generator space with
$H=E_{C_1}^\tau$ by these transports. Use the same basis
on all copies. Put
\[
 \Delta:H^{\otimes p}\longrightarrow H,\qquad
 (z_{a_1,\ldots,a_p})\longmapsto (z_{a,\ldots,a})_a.
\]
This linear map is unchanged under cyclic permutation of the
factors. It satisfies $\Delta(w^{\otimes p})=w$ over the prime
field. We use it in this fixed basis. Denote by $\Pi^\tau_{\mathcal P'}$
the free-coordinate projection onto the indicated monomial
space, including the residual quotient. Consider
\[
 \mathcal D_{\mathcal P}(y)=
   (\Delta\otimes 1)\Pi^\tau_{\mathcal P'}\big((s-1)y\big)
\]
on restricted forms. On $B$ alone write $\mathcal D_B$ for
the analogous map projecting just to the $p$ copies, with
the same sections. The latter map requires no generator on $B$.

We claim $\mathcal D_{\mathcal P}$ kills every contribution at
the current or a later level from a pattern other than
$\mathcal P$. Expand one generator on a submark of each
original mark simultaneously, leaving arbitrary multipliers.
This is possible in the refined ideal by its free coordinates.
For a term or its translate to reach the split target, each
chosen support must contain a distinct split target mark.
Indeed a chosen factor is still in the corresponding ideal
after transport, and on expansion retains a submark. The set
of split target marks is permuted by $s$.

If one chosen support contains $B$, only $b-1$ other target
marks are available. Thus the number of original marks is
exactly $b$, and their total size is at least
$|B|+\sum_j|D_j|=e$. At an allowed level this forces equality
and the original pattern $\mathcal P$. Otherwise at least one
chosen support must contain a whole $C_j$, since there are at
least $b$ chosen supports. If it strictly contains $C_j$, it is
moved, as a stable support containing $C_j$ contains $B$. Its
entire orbit consists of nontarget supports. The chosen generator
and its translate are both section values on nontarget supports.
A product with such a generator, expanded by expanding the
complementary multiplier, cannot contribute to the target.
This includes supports containing two copies when $p=3$.

It remains to consider a chosen support exactly $C_j$. Its
complement contains no complete nontrivial cycle of $s$. Hence
every stable subsupport in that complement is fixed pointwise,
and even the arbitrary sections there respect the transport.
Expansion on the complement consequently commutes with transport
to the next complement. On the split target, $s$ just cycles the
$p$ copy factors and leaves all other factors fixed. Taking their
diagonal kills the difference. This argument allows arbitrary
multipliers, including pure spectator factors. Applied on $B$
alone to a generator on a strict subset times an arbitrary
multiplier, it gives
\[
                  \mathcal D_B(A_B^{\tau,<})=0 .
\]
Indeed some chosen support must contain a copy to reach the
copy monomial, and it cannot contain $B$. This last assertion
uses no induction hypothesis.

\paragraph{Evaluation and the refined kernel.}
Here $p=2$ or $3$, every entry color count on $B$ is divisible
by $p$, and in the ternary case one copy has an odd number of
twisted positions. The twists in this condition are the entry
twists. Choose a local active color of the entry group and a
distinguished point $i_0\in C_1$ of that color. Let $U$ be
the fixed subspace of $E_B^\sigma$ for this group. Take a
linear section $t:U\to A_B^\sigma$. Apply the smaller-arity
theorem to $t$ with this active color. Write $x_a,\ell_a$ for
its source tensors and coefficients on $U$. Choose $\tau$
as above to include the old lists, the common strict correction
list on $B$, all source labels on their prescribed copies and
all their translates. For a unary copy the source list is empty.
Use restriction to $\tau$ implicitly on the following forms.

The strict correction from $t$ to its stabilized and corrected
family is killed by $\mathcal D_B$. By Theorem~\ref{sym} its
remaining difference under $s$ is the exceptional array evaluated
at $i_0,si_0$. In characteristic two just one term uses the
prescribed pair of copies, with one selected position on each.
In characteristic three the two selected letters occupy $C_1,C_2$
and the degree-zero letter occupies $C_3$. The two selected
letters in the divided square are unordered, so this placement
also occurs once, with coefficient $\pm1$. All other partitions
give zero in the copy projection. Each factor is in its marked
ideal, and to reach the target with the same number of marks
and total size all its supports must be the prescribed copies.
Internal invariance with the entry twists identifies the copy
coefficients up to the fixed transport signs. Thus, for a sign
$\eta$ independent of $a$ and $u$,
\[
 \mathcal D_B(t(u))=\eta\,\Theta(u),\qquad
 \Theta:U\to H,\qquad
 \Theta(u)=\sum_a [x_a]_{C_1}^\tau\,\ell_a(u).
\]
The computation is an equality of linear maps on $U$.
The vanishing on $A_B^{\tau,<}$ also shows that this formula
is independent of the section $t$ for the fixed choices used
in $\mathcal D_B$, and kills the kernel of the transition
$U\to E_B^\tau$.

Let $P$ be the compact parameter of the original cochain,
$M$ the tensor product of the other old coefficient spaces
(including the residual), and $a:M\to N$ the tensor product
of their transition maps. The coefficient at the chosen entry
and pattern is a map $u:P\to U\otimes M$. Realize this coefficient
first by $t$ and any sections on the other factors. The difference
from its original presentation has strictly later level for
this pattern. The cyclic projection kills this discrepancy and
all other patterns by the preceding support argument. For the
chosen product apply the corrected identity on $B$ \emph{before}
expanding any residual sections. With $E$ the strict correction
and $Q$ the exceptional word of Theorem~\ref{sym}, this is
\[
  (s-1)t(v)=(s-1)E(v)+
          \sum_j\ell_j(v)\,Q(x_j)_{i_0,si_0}.
\]
The permutation $s$ fixes every slot off $B$. Multiplying $E$
by the other factors replaces the mark $B$ by a strict submark,
which gives a later pattern. Its difference is therefore killed
by the same cyclic projection. In every summand of the remaining
word there are already $p$ disjoint marks covering $B$ and the
other $b-1$ disjoint marks. This is exactly the count and covered
size of the split target. By uniqueness of free coordinates, to
reach the target each mark must retain its full support and no
additional generator can occur. Thus all chosen supports must be
the prescribed ones. The residual multiplier contributes only
its class modulo the full ideal on the unused slots. The
coefficient off $B$ is consequently its transition under $a$.
This argument requires no multiplicativity of the residual
sections.
The actual entry $y$ is fixed by $s$, whence
\[
               0=\mathcal D_{\mathcal P}(y)
                 =\eta\,(\Theta\otimes a)u .
\]
Factor $a$ through its image, writing $\bar a:M\to\operatorname{im}a$.
Tensoring an inclusion over a field preserves injectivity. Therefore
$(1\otimes\bar a)u$ takes values in
$\ker\Theta\otimes\operatorname{im}a$, by exactness for
$\ker\Theta\hookrightarrow U\to H$. In particular this map
factors linearly through the indicated tensor product on the
whole of $P$. We require no assertion of kernel membership for
$u$ before applying $\bar a$.

For $v\in\ker\Theta$ the combined source
$\sum_j x_j\ell_j(v)$ lies in $A_{C_1}^{\tau,<}$, since it
belongs to $A_{C_1}^\tau$ and its generator class is zero.
Consequently the entire source family on this kernel has a
common strict presentation, obtained by a linear section of
the presentation map for $A_{C_1}^{\tau,<}$. The smaller-arity
exceptional test of Section~\ref{sec:close-sym} now supplies
fixed lifts of $t$ on that entire kernel modulo a common strict
ideal, allowing further refinement. Thus the limiting
image in the $B$ position belongs to $g_B$. This use of the
test only needs the implication from a common strict presentation
of the combined source to a common fixed lift. The calculation
of $\mathcal D_B$ above supplied the projection identity at the
chosen stage.

Perform the test separately for each mark and each entry
distribution. Different tests may use different sections. Their
conclusions concern the same section-independent limiting
coefficient. Intersecting the factor conditions gives the tensor
product of the indicated subobjects. For example, for inclusions
$U'\subset U$ and $V'\subset V$, restrict the quotient
$U\otimes V\to U\otimes(V/V')$ to $U'\otimes V$. It factors
through $U'\otimes(V/V')$ followed by an injection, so its
kernel there is $U'\otimes V'$. Iteration treats all factors. The coefficient
already has the required symmetries under the permutations of
equally decorated blocks.

\paragraph{Sufficiency.}
Take a compact family in the asserted tensor product of liftable
factors with its block symmetries. By Lemma~\ref{lem:family-lifts}
it comes from a family in the corresponding invariant space on
internal coefficient spaces, small on each marked factor. Indeed
use the same internal diagram on identical decorated copies and
take the permutation invariants before passing to the colimit.
On each marked coefficient space lift its map into $g_B$ through
$C_B^\bullet(J_B)\to g_B$, degree by degree. On the residual
lift through $C_R^\bullet(W_R)\to h_R$. Projectivity gives
these maps simultaneously on their domains. Realize them on a
common restriction. They are linear choices of actual fixed
vectors at a selected subset, transported within the block.
There is no need for a splitting as modules for a permutation
group.

Use identical lifts for equally decorated copies. Their tensor
product respects all block permutations with the indicated signs.
Transport the resulting array over the pattern orbit, counting
each pattern once. Invariance under the stabilizer makes the
result independent of the choices of transport. Multiplication
gives an actual equivariant cochain in the correct filtration
with the required graded coefficient. Only $O(r_\nu)$ labels
were used in each of boundedly many marked positions. This proves
the identification. The whole-mark and unmarked assertions follow
from the image descriptions of $g_S$ and $h_S$.
\end{proof}

\subsection{The obstruction to lifting}\label{sec:kernel}
It is useful to state in advance which part of the cohomology will
enter the proof. Put
\[
 \mathcal J_S^\bullet=C_S^\bullet(J_S^{<}),\qquad
 \mathcal C_S^\bullet=C_S^\bullet(W_S),\qquad
 K_S^i=\ker\big(H^i(\mathcal J_S^\bullet)
                 \longrightarrow H^i(\mathcal C_S^\bullet)\big).
\]
For example, if $v_i$ is an equivariant array of raw forms and
$v_j-v_i$ belongs to the proper ideal, the array of these differences
represents a class in $K_S^2$. Its vanishing means precisely that
there is an equivariant array $u_i$ in the proper ideal with
$v_i-u_i$ independent of $i$. That common value is fixed by $G$.
If the array is a family, the primitive is to be taken on the
whole parameter space, as in Section~\ref{ind}.

Give a pattern with $b$ marks covering $e$ slots the integer
weight $Lb-e$, using the same integer $L>|S|$ for every subprofile.
This $L$ only separates filtration levels. Let $F^w$ be the sum
of terms of weight at least $w$ and use its image on cohomology.
All proper patterns have weight strictly greater than $L-|S|$.
Consequently a differential arriving at weight $w$ has length
strictly less than $w-(L-|S|)$. This strict inequality will
distinguish a power filling $S$ from a power with room for one
more factor.

\begin{prop}[Kernel in degree two]\label{prop:K2}
Use the simultaneous induction of Section~\ref{sec:sym},
including the lower-arity cohomology calculations and
exceptional-source tests. For a nonempty profile $B$ let
$I_B^1=d(g_B^0)$. The associated graded of $K_S^2$ is zero
except for the following possible pieces, where $pB=S$ denotes
equality of color profiles and $|B|\ge2$.
\begin{itemize}
\item If $p=2$, the piece of weight $2L-|S|$ is a copy of $I_B^1$.
The class corresponding to $dx$ has representative $\gamma_2(dx)$
on actual lifts.
\item If $p=3$ and $\sum_c\epsilon_c |B\cap c|$ is odd, the
piece of weight $3L-|S|$ is a copy of $I_B^1$.
The representative is $x\gamma_2(dx)$ on actual lifts.
\end{itemize}
In either case the identification is linear on the space of
classes.
\end{prop}

The proof requires other cohomological degrees even though the
application uses only degree two. Section~\ref{sec:binary-pages}
does the induction for $p=2$. Sections~\ref{sec:odd-raw}
and~\ref{sec:odd-pages-dec} treat odd $p$. The extraction of the
degree-two pieces and the simultaneous lift are given in
Section~\ref{sec:close-sym}.

\paragraph{Why repeated factors matter.}
In characteristic two, consider one pair $x\mapsto y$ with
$dy=0$ in a marked complex. In the invariant words on two copies,
\[
          \gamma_2(x)\longmapsto xy\longmapsto
                          2\gamma_2(y)=0.
\]
Thus $\gamma_2(y)$ survives the first differential even though
$y$ is a boundary. Grouping the two copies into a mark of twice
the size allows a new differential to reach this class, if the
grouped mark is proper. If it fills $S$, the grouped mark is
excluded. A further check in the raw complex is needed to show
that the surviving class belongs to $K_S$. The calculation below
makes both parts of this argument for every allowed multiplicity.

\section{Successive differentials in characteristic two}
\label{sec:binary-pages}

A change of a cycle representative by a boundary may change
the class of its divided square. We therefore keep the cycles
and their boundaries in the same space until taking the
quotient appropriate to each page.

\subsection{Word notation and the finite filtration}
Fix a physical set $S$ with active set $A$. We write $C_S^\bullet(J_S^{<})$
for the complex of actual equivariant arrays in the proper ideal.
Use the filtration of the associated graded argument, with $b$
the number of marks and $e$ their total size. For definiteness use
decreasing filtration by weight
\[
                        w=L b-e,\qquad L>|S|,
\]
with the same $L$ in the smaller arities during this calculation.
An unmarked residual factor has weight zero. The page convention
is that $E_0$ is the graded complex and $d_i$ raises weight by $i$.
Write $\partial$ for the array differential.
Equivalently one can compute the pages by successively lifting
leading cycles to representatives whose differential starts at
least $i$ steps later. In particular a leading term of weight
$w$ of an actual cycle
survives unless it is hit by a differential. Two actual cycles
in $F^w$ have the same image in the weight-$w$ quotient of
cohomology precisely when their difference belongs to
\[
  \bigl(F^{w+1}\cap\ker\partial\bigr)
       +\bigl(F^w\cap\operatorname{im}\partial\bigr).
\]
We use the induced filtration on the kernel $K_S^i$ of
Section~\ref{sec:kernel}.

Put
\[
        Z_B=\ker(\partial:g_B\to g_B),\qquad
        I_B=\operatorname{im}(\partial:g_B\to g_B).
\]
Here and below these are graded objects, so $I_B^j$ is the image
from degree $j-1$. We call a marked type
distinguished if it contains a position whose color occurs only
once in $S$. We call all other types ordinary, even if only one
copy fits in $S$. Repeated copies are
identified by their color profile $m$, the vector of their
counts in each color. Write $|m|$ for total size and $a(m)$
for the count of active slots. Use divisibility componentwise.
The residual is always distinguished. In the application with
only singleton spectators the ordinary marks are pure active.
All sums and products below are taken
only in the required physical multidegree and arity. Thus no
completion is involved.

We also index coefficient spaces by a profile in place of a
particular set of slots. Write $s$ for the profile of $S$. For
$S\ne\varnothing$ set
\[
  Q_S^\bullet=\operatorname{im}\big(
   C_S^\bullet(W_S)\longrightarrow C_S^\bullet(W_S/J_S^{<})\big).
\]

\begin{prop}[Binary kernel in all degrees]\label{prop:binary-kernel}
Suppose $p=2$, $S\ne\varnothing$, and
Proposition~\ref{prop:grdec} holds for every nonempty subprofile
of $S$, including $S$ itself. The only possible nonzero graded
pieces of the kernel are
\[
   \operatorname{gr}^{Lq-|S|} K_S^{qj}\simeq I_\beta^j,
   \qquad s=q\beta,\quad q=2,4,8,\ldots,\quad |\beta|\ge2,\quad
   1\le j\le a(\beta).
\]
The map from right to left uses the divided word $\gamma_q(Y)$
for an actual differential $Y$ lifting a boundary letter.
On a small internal family, take actual differentials on a
basis of the family, form the words and extend the values
linearly. The induced map on the associated graded is independent
of these choices and natural on the internal families. For $0\le i<|A|$ the maps
\[
  H^i(g_S)\longrightarrow H^i(Q_S^\bullet)
       \longrightarrow K_S^{i+1}
\]
are isomorphisms, the second induced by the connecting map.
Also $H^i(h_S)=0$ for $i<|A|$.
\end{prop}

We prove these assertions together in the induction on arity
of Section~\ref{sec:sym}. Every use of the graded description
below is at an arity for which it has already been established.
If there are
no active slots, the raw complex is concentrated in degree zero
and inclusion of the proper ideal is injective on cohomology.
For one physical slot there are no proper marks, $g_S=0$, and
the raw differential in the active case is the identity from
degree zero to degree one. These cases start the induction.
For an empty residual we use $h_\varnothing=F$ in degree zero.

\paragraph{Divided words.}
For a repeated type with coefficient space $U$, write
$\Gamma^t U=(U^{\otimes t})^{S_t}$ and $\gamma_t(u)=u^{\otimes t}$.
Put $\Gamma^0 U=F$, $\gamma_0(u)=1$ and
$\Gamma U=\bigoplus_{t\ge0}\Gamma^t U$, taking the indicated
multidegree at every use.
Multiplication is shuffle multiplication. In a basis a word is
the sum of the distinct placements of its letters. In particular
\[
 \begin{aligned}
  \gamma_i(x)\gamma_j(x)&=\binom{i+j}{i}\gamma_{i+j}(x),&
  \gamma_t(x+x')&=\sum_{i+j=t}\gamma_i(x)\gamma_j(x'),\\
  \partial\gamma_t(x)&=\gamma_{t-1}(x)\partial x &&(t\ge1).
 \end{aligned}
\]
For actual arrays, a product uses a sum over ordered placements
of its factors on disjoint blocks of the prescribed profiles.
If the selected active set is $J$, evaluate each factor on the
intersection of $J$ with its block, with value zero when the
number of selected positions is wrong. Equivariance makes the
choice of transport onto a fixed block immaterial. All signs are
trivial in the binary field. For a divided power use unordered
placements of the copies in that power. Thus $\gamma_2(x)$
counts each placement once, whereas $x x=0$.

The last displayed identity holds for these actual arrays.
In a term of the differential the deleted index lies in
a unique block. In the resulting array that block is distinguished
and all other copies of the letter remain unordered. This counts
each such placement once. For coefficients varying on a space
$U$ the operation of distinguishing one copy is the inclusion
\[
     \Gamma^t U\longrightarrow\Gamma^{t-1}U\otimes U,
\]
obtained by forgetting the permutations involving the last factor.
On a basis word it sums over the possible letters in that factor,
each with the remaining invariant word as coefficient. Apply the
raw lift to the first $t-1$ factors and its differential to the
last, then sum over placements. This is the differentiated word
as a \emph{linear map} on $\Gamma^t U$. If the last factor is
replaced by a product on smaller blocks, a placement together
with that subdivision amounts to a placement of the final blocks
with the inserted ones designated. Forgetting the designation
is shuffle multiplication, including its multiplicities when
inserted and old letters coincide. No averaging is involved.

First take $I\subseteq U$ in a finite diagram.
For $q=2^j$, $j\ge1$, let
\[
        \mathcal W_q(U,I)
        =\Gamma U\big/\big(\gamma_a(y): y\in I,\
                                a=1,2,4,\ldots,q/2\big).
\]
In this notation the ideal is the one spanned by all products
with the displayed generators. In a basis adapted to $I$ the
surviving words have each $I$-letter with multiplicity divisible
by $q$. Indeed multiplication by a word of size $2^i$ on a
single basis letter removes exactly the words having bit $i$
set in its multiplicity, by the binomial identity modulo two.
Conversely a word containing such a bit is obtained with
coefficient one by multiplying the corresponding power by the
word with that power deleted. One sees the parity of each
binomial coefficient by writing $(1+u)^n$ as the product of
$1+u^{2^i}$ over the nonzero bits of $n$. Expanding a power of
a sum of $I$-letters introduces no other relations. Equivalently
the ideal is generated by the images of $\Gamma^c I$ for
$0<c<q$, since each word in those images contains a forbidden bit.
This last description uses only linear maps. We use it to
define the quotient on general coefficient objects.

In multiplicity $q$ there is a natural linear map from $I$ to this
quotient, denoted $y\mapsto\gamma_q(y)$. On a finite diagram
choose a basis of $I$, send each basis vector to its divided
$q$th power and extend linearly. Every mixed term of the
expansion of a divided $q$th power has a positive part smaller
than $q$, so it vanishes in the quotient. Since the scalars
are binary, the resulting map is independent of the basis
and commutes with maps of pairs $(U,I)$. This is an identity of
finite linear maps before passage to a colimit. It also applies
if $q$ copies occupy all of $S$ and the relations are imposed
only on proper subcollections, since the mixed terms still
have a proper positive part of size less than $q$.

By Proposition~\ref{prop:grdec} the graded calculation starts
with the tensor product of $\Gamma g_B$ over ordinary types,
$g_B$ on each distinguished mark and $h_R$ on the residual.
We sum over the orbit types of patterns, retaining the indicated
multiplicity in each divided-power factor. Throughout we exclude
terms with zero marks and terms consisting of a single mark on
the entire physical set.

\paragraph{First page.}
Apply Lemma~\ref{lem:family-lifts} to the bounded complexes
of this graded description. We may work with internal complexes,
small at the marked positions, with no dimension bound on the
residual. All word spaces used here have bounded tensor degree.
Their formation commutes with filtered colimits, as do kernels,
images and the quotients by the word relations above.

The cohomology of a repeated type is canonically
$\mathcal W_2(Z_B,I_B)$ via words in cycles. To verify this,
choose bases in an internal complex consisting of isolated cycles
and contractible pairs $x\to y$. For a pair occurring $m$ times,
the word with $a$ copies of $y$ maps to the next with coefficient
$a+1$. Cohomology survives just for even $m$, with representative
$\gamma_m(y)$. Factoring over the basis pairs and isolated
vectors proves the assertion, since an acyclic pair splits
and its tensor product with any complex is contractible.
The identification is induced by inclusion of words of cycles,
so is natural for all chain maps, regardless of the splittings.
The filtered colimit thus gives the same formula in the
coefficient category. For example,
changing $z$ by $y\in I_B$ changes the class of $\gamma_2(z)$
by $\gamma_2(y)$, which has not yet been killed. On distinguished
marks and the residual the first page uses $H(g_B)$ and $H(h_R)$.

\subsection{The induction data on a single letter}
We state precisely the smaller-arity input to this computation.
For a distinguished mark the profile has a singleton color,
so no whole-support piece in the smaller kernel is possible.
Consequently the cohomology of such a mark and that of the
residual are concentrated at their respective top degrees.
Their classes admit closed raw lifts. In ordinary marked type
$B$ of profile $m$, the top part $Z_B^{a(m)}$ is already represented by
closed raw cochains. In degrees $i<a(m)$ use the connecting map
from the liftable quotient to cohomology of the proper ideal.
Its value on $x\in Z_B^i$ is the class of $\partial\widetilde x$
for a raw lift $\widetilde x$. Its image is the kernel of the
map to raw cohomology, with the small-space convention for marked
factors. Its kernel is $I_B^i$ by the smaller-arity isomorphism
$H^i(g_B)\simeq K_B^{i+1}$.

By induction, for $i<a(m)$ this image has a descending filtration
with pieces at $q=2,4,8,\ldots$ such that $q\mid m$, $q\mid(i+1)$.
The piece at $q$ has weight $Lq-|m|$ and is isomorphic to
\[
                  I_{m/q}^{(i+1)/q}
\]
on the type of profile $m/q$. Here an absent type gives zero.
The leading word corresponding to $y$ in this piece is
$\gamma_q(y)$. We only need this filtration, with no preferred
direct-sum decomposition. Write $Z_B[q]$ for the preimage of
weights at least $Lq-|m|$, together with the entire top part.
There are no other weights in that filtered kernel. In particular
$Z_B[2]=Z_B$ and the quotient between the two successive
thresholds is given by
\[
 Z_B[q]/Z_B[2q]\ \xrightarrow[\ \pi_q\ ]{\ \simeq\ }\
              I_{m/q}
\]
with degree $i$ on the left corresponding to $(i+1)/q$ on
the right. In this formula use only indices with integral positive
quotients. The entire right side occurs since $qj-1<a(m)$ for each
$1\le j\le a(m)/q$. In particular the top boundary space on
the smaller block is included.

All of these assertions concern maps of coefficient objects.
For example, given a map from an internal space into $I_B^j$,
lift through $g_B^{j-1}\to I_B^j$. Lift the resulting map to
raw arrays, then take its differential. This
gives actual raw differentials representing the entire family.
The lifts exist on every internal test by projectivity. For a
small test all arrays obtained in this way are small, since their
entries lie in the image of that test under linear maps.

\subsection{Page rule}
For $q=2,4,8,\ldots$ set $\rho_q=L(q-1)$. We claim that at
the start of the $d_{\rho_q}$ computation the ordinary types
contribute
\[
                  \mathcal W_q(Z_B[q], I_B).
\]
Distinguished blocks contribute $H(g_B)$, and the residual
contributes $H(h_R)$. Keep the exclusions above. In applying the
formula for $\mathcal W_q$ impose the relation $\gamma_a(I_B)=0$
only if $a$ copies of $B$ occupy a \emph{proper} support.
To be precise, take the quotient by the products containing
a word in $\Gamma^c I_B$ with $0<c<q$ on a proper support.
This gives the same prescription by the binary digit argument.
If $a$ copies of $B$ fill $S$ and $2\le a<q$ is a power of
two, the words $\gamma_a(y)$ still give a subspace isomorphic
to $I_B$ in weight $La-|S|$, with degree $j$ changed to $aj$.
Indeed each smaller power is discarded on a proper support.
An adapted basis then shows that these pure powers are the
only additional words, and that the assignment on $I_B$ is
linear by the mixed-term calculation. Call these the
whole-support subspaces.
They need not be preferred summands. For example, replacing $z$
by $z+y$ with $y\in I_B$ can still change $\gamma_a(z)$ by
$\gamma_a(y)$ at whole support.
These subspaces have no further differentials. For $q=2$
the asserted word space is the one on $E_1$.

For an ordinary letter $x$ of profile $m$ in $Z_B[q]$ the only
rule needed is
\[
 d_{\rho_q}\gamma_t(x)=
           \gamma_{t-1}(x)\,\gamma_q(\pi_q x)
            \qquad(t\ge1).
\]
Use zero if the indicated quotient is zero. On products use the
product rule. On letters in $I_B$ the rule is zero.
The replacement uses $q$ marks of total size $|m|$ instead of one,
so the weight increase is exactly $\rho_q$.

\paragraph{Simultaneous representatives at a jump.}
We prove the claim by induction through the powers of two,
starting on $E_1$ and thereafter on the page just after the
preceding jump. For fixed $q$ the diagram of marked spaces is
\[
 I_m\subseteq Z_m[2q]\subseteq Z_m[q]
        \xrightarrow{\pi_q} I_{m/q},
 \qquad \ker\pi_q=Z_m[2q],
\]
with the degree conventions above and with zero target whenever
the profile or degree is unavailable. The arrows $\pi_q$ go to
strictly smaller profiles. Lemma~\ref{lem:family-lifts} gives a
filtered system of exact internal diagrams representing these
data, with small internal spaces at every marked vertex.
The residual and distinguished cohomology factors can be
included independently. In particular a compact family in the
word quotient can be lifted to a word space over such a diagram.
The test for that family, and the word space itself, can have
dimension much greater than the cost parameter.

We describe the choices on one diagram. We retain the notation
for its vertices and understand all raw lifts to be taken along
the diagram maps to the limiting objects. These maps need not be
injective.
For every $I_m$ choose actual differentials as above. On a
complement of $I_m$ in $Z_m[2q]$ choose raw lifts so that their
differentials lie in $F^{2Lq-|m|}$ in the proper ideal on $m$.
Indeed, below the top the connecting class belongs to the image
of the cohomology of that subcomplex. Lift the entire map to
cycles in that filtration and subtract a proper primitive of
the discrepancy from the original raw lifts. At the top the
raw lifts are already closed. All choices are made on the
internal spaces by projectivity, as in
Lemma~\ref{lem:family-lifts}. Take closed raw lifts on distinguished
factors and on the residual.

Consider a homogeneous complement $U$ of $Z_m[2q]$ in $Z_m[q]$
in degree $i$, with $B$ the block of profile $m$. We may assume
$U\ne0$, so $m/q$ and $(i+1)/q$ are defined. Put $w=Lq-|m|$.
Let $X_0$ be a linear raw lift on $U$, and let $Y$ be the actual differentials already
chosen on $I_{m/q}^{(i+1)/q}$. Choose a basis of that target
and form a linear map $C$ on $U$ by composing $\pi_q$ with the
linear assignment
\[
     y\longmapsto \gamma_q(Y(y))
       \qquad\text{on the chosen basis.}
\]
This gives actual cycles of weight at least $w$ in the proper
ideal on $m$. The word is formed using the same lifts on all
copies. By the smaller-arity assertion about the graded kernel
and the definition of $\pi_q$, the map
\[
              [\partial X_0]-[C]
\]
on $U$ has image in $F^{w+1}H^{i+1}(\mathcal J_B^\bullet)$.
Here the statement is about two linear maps on $U$. On the
right of the smaller-arity identification the assignment giving
$C$ induces the natural divided-power map proved above, composed
with $\pi_q$. Its identification with the corresponding graded
class on internal spaces is part of the induction and will be
proved below for the current arity.

Lift this difference to a linear family $D$ of actual cycles in
$F^{w+1}$. The map $\partial X_0-C-D$ has image in the boundaries
of the proper ideal on $B$, so lift it to a single linear
family $H$ of primitives in that ideal. Put $X=X_0-H$. Then
\[
          \partial X=C+D,\qquad D\in F^{w+1}.
\]
The change is strict on the marked block and therefore preserves
its generator class. In particular the change leaves the leading
term of every product using the block unchanged. This argument
uses cohomology of the entire proper ideal on the smaller block.
No representative for a class has to be chosen separately for
each parameter. The domains of $X_0,H,D$ are small. If an equality
of maps requires a further restriction, impose it on all slots
of the same color, simultaneously for the finitely many maps of
the diagram.

\paragraph{Computation on actual words.}
With these choices every lifted word at weight $v$ has differential
in $F^{v+\rho_q}$. Replacing a marked letter by any term of its
differential increases its weight from $L-|m|$ to at least
$Lq-|m|$. Weights add on disjoint marked products, and transport
over placements preserves the filtration. The terms on the
distinguished and residual factors have zero differential.
For each $1\le d\le\rho_q$ we thus have a map to
$Z_d^v(\mathcal J_S^\bullet)$ in the notation of
Section~\ref{sec:sym}. Its image in $E_1$ is the prescribed
word of cycles. At each further step the map to the next page
takes the class of that very word in homology. In fact two
representatives in $Z_d^v$ with the same graded term differ by
a member of $Z_{d-1}^{v+1}$, which is in the page denominator.
This proves the assertion successively, without choosing a
section of one page in an earlier page. Since these words span
on compact tests, all intervening differentials before
$d_{\rho_q}$ vanish.

At weight $v+\rho_q$ the differentiated factor is replaced by
$C$. The error $D$ has strictly higher weight, and a letter in
$Z_m[2q]$ makes no contribution. Apply the inclusion
$\Gamma^t Z_m[q]\to\Gamma^{t-1} Z_m[q]\otimes Z_m[q]$
and the placement count above. For a basis vector $y$ in the
target of $\pi_q$, the inserted word has leading term
$\gamma_q(y)$, which is a cycle on every earlier page.
The rule on the entire target space is its linear extension
in the word quotient, independent of the chosen basis.
Multiplication by the remaining factors preserves all previous
relations. A discarded power on a proper subset still occurs
as a factor in the shuffle algebra.
Thus on each type the map is the composite of the inclusion
just displayed, the arrow $\pi_q$ on its last factor, the
natural divided-power map on the image and shuffle multiplication.
The sum over types vanishes on the earlier relations by the
product rule, since every $I$-letter maps to zero under $\pi_q$.
All these operations are natural after passage to the indicated
quotients. This proves the displayed rule for $d_{\rho_q}$ as
a map on the full coefficient diagram.

For a whole-support word $\gamma_a(y)$ with $y\in I_\beta$ take
the actual lift $\gamma_a(Y(y))$ on a basis of the internal
boundary space, extended linearly. It is closed. A differential
of length at least $L(a-1)$ entering weight $La-|S|$ would
have to start at weight at most $L-|S|$, which the proper
ideal excludes. Thus once this subspace occurs at its jump it
survives on every later page.

\paragraph{Computing the next page.}
Choose a homogeneous basis in each $I_B$, complete it to a basis
of $Z_B[2q]$, and complete again in $Z_B[q]$ by choosing lifts
of the required $I_{m/q}$ basis under $\pi_q$. Such bases are
chosen in each exact internal diagram.
Outside the previously exempt subspaces, each $I$-letter $y$
of profile $\beta$ occurs with multiplicity divisible by $q$.
Its partner $x$ of profile $q\beta$ has $\pi_qx=y$ whenever
that profile is a proper type in the calculation. The part of the
differential on this pair is
\[
 \gamma_t(x)\gamma_{qv}(y)\longmapsto
   (v+1)\gamma_{t-1}(x)\gamma_{q(v+1)}(y)\qquad(t>0).
\]
The shuffle multiplicity is $\binom{qv+q}{q}=v+1\bmod 2$,
as seen by extracting $u^q$ from $(1+u^q)^{v+1}$.
At fixed $t+v$ the only possible cohomology is at $t=0$
and $v$ even. Thus all such $x$ disappear and the multiplicity
of $y$ must be divisible by $2q$. For a previously exempt
word $\gamma_a(y)$ with $a<q$ the copies already fill the
support, so it does not occur in any such pair.
Distinct pairs here are independent even if their physical
profiles coincide. For each
type the target letters belong to $I_B$, while partner letters
are lifts of a basis modulo $Z_B[2q]\supseteq I_B$.
Fix the multiplicity of every unpaired letter and the total
$t+v$ for every pair. Varying the latter pair's two counts
preserves its profile $(t+v)q\beta$. Thus the corresponding summand
in this multidegree is the tensor product of the indicated pair
complexes and the unpaired factors, except for the exclusion
of a single whole mark. Taking cohomology gives the word
formula with $2q$ in place of $q$ wherever there is no exclusion.

There is exactly one loss of a partner to check. A word having
$q$ copies of $y$ but no available partner due to its size
must fill the whole physical set with just these copies. It
cannot carry a nonempty residual or another mark, since then
the union of these $q$ copies would have been a proper support.
This is precisely the new whole-support subspace at $a=q$. It is
linear in $y$ by the earlier quotient formula. Removing the
empty word has no effect since every replacement preserves
total physical size.

\paragraph{Independence of internal choices.}
Take the words in the $Z_m[2q]$, with the relations already
imposed at the start of this jump, and map them to the new
homology by inclusion as cycles. The pair calculation proves
surjectivity and identifies the kernel exactly with the further
divided-power relations on the boundary letters, with the
indicated whole-support exemption. On the exempt subspace
the inclusion is $y\mapsto\gamma_q(y)$. Thus the identifications
commute with every map of the graded flags respecting $\pi_q$.
Changing a lift of an incoming partner by a deeper cycle
changes its divided powers by the full binomial expansion.
The map to homology here is defined on the deeper cycle words
themselves and consequently does not involve any choice of
those partners.

In particular the inclusion of the deeper cycle words gives
the next page by a natural quotient on the exact internal
diagrams. Lemma~\ref{lem:family-lifts} applies because
the sizes, degrees and possible multiplicities are bounded
in terms of $S$. Taking filtered colimits proves the page
identifications on arbitrary compact tests. This also proves
the assertion about how the leading word represents the class
at the next induction step.

\subsection{Recovering the induction data}
Once $q$ is larger than $|S|$, all remaining letters in
$Z_B[q]$ have closed raw lifts. For a boundary letter take an
actual differential, and for a top class use its raw lift. The
same holds for distinguished and residual factors by induction.
Thus the limiting page has been reached. Its terms outside the
whole-support subspaces, more precisely its quotient by them,
use only ordinary top cohomology classes in each block, with
arbitrary divided words in the repeated letters. Indeed every
$I$-letter occurring away from the exempt
words would now require more copies than fit in $S$, and the
surviving quotient of $Z_B[q]$ by $I_B$ is the top cohomology
of $g_B$. In particular the quotient has total degree $|A|$.
In that degree every word on the initial graded page is a
cycle on each page to which it maps, as no higher cochain degree
exists. Its image in the final quotient is obtained simply by
applying the top cohomology maps to the individual letters.
This follows from the successive inclusions of words of cycles
and the quotients just computed. The qualification about the
quotient is essential for repeated boundary letters.

We claim that the associated graded of the kernel
\[
 K_S=\ker\big(H(C_S^\bullet(J_S^{<}))
                 \longrightarrow H(C_S^\bullet(W_S))\big)
\]
is precisely the sum of the whole-support subspaces.

\paragraph{Raw cohomology and a projection.}
A raw binary equivariant array has zero cohomology below its
top degree. Take the invariant space of the passive
colors as a coefficient factor, which commutes with every
operation on active slots. On a tuple of active basis indices, the
complex splits by the multiset of those indices. For each
basis index occurring $m$ times the number of its selected
occurrences determines the corresponding local entry. Indeed,
permutations identify all choices with the same number of
selected occurrences. Thus this multiset contributes the tensor
product over the indices of complexes with a one-dimensional
term in each degree $0$ through $m$. The local differential from
degree $j<m$ has coefficient $j+1$ by deletion. Its only possible
cohomology occurs when $m$ is even, then in degree $m$.
At each finite stage a top array is therefore a boundary
exactly when it vanishes on multisets all of whose multiplicities
are even. Exactness below the top passes to the filtered colimit.
At such a stage, for $a=|A|>0$ even, let $D$ evaluate at
$a/2$ pairs of equal active vectors. This is multilinear in the
paired variables, since the two mixed terms cancel in each pair
and the field is binary. Hence the vanishing criterion just proved
is equivalent to $D=0$ on the given array. Choose a common basis
of the active space, and denote coordinatewise multiplication
in this basis by $c$. On symmetric tensors of the collapsed
variables define
\[
     L_{a/2}(U)(x)=\sum_{\mathcal M}
                 U\big((c(x_i,x_j))_{\{i,j\}\in\mathcal M}\big),
\]
where $\mathcal M$ runs over perfect matchings of the active
positions and the passive arguments are unchanged. This is the
fully paired case of the lift in
Proposition~\ref{prop:lift-all-compression}. In $D L_{a/2}$ the
group generated by the independent pair swaps acts on matchings.
All nonsingleton orbits have even size and give zero. A matching
fixed by the swap of two paired positions must pair those
positions with one another, since the edges are disjoint.
Only the prescribed matching remains and $c(x,x)=x$. Thus
$D L_{a/2}=1$. The operator $P=L_{a/2}D$ kills boundaries,
and $1-P$ takes values in boundaries. With $a$ odd put $P=0$
and with $a=0$ put $P=1$.

On a top-degree orbit product made of internally invariant
factors, $P$ acts by applying the corresponding operator to
each block. Indeed, on repetition, the elementary abelian group
exchanging the members of the pairs acts on placements. A
nontrivial orbit gives zero. A fixed placement must keep each
pair inside one block since interchanging the two positions cannot
permute whole blocks except for two interchangeable singleton
blocks, excluded by the unary convention. The surviving terms
are precisely placements on the collapsed positions. Expanding
the matching lift then amounts to choosing a matching inside each
block, with each placement counted once. This argument includes
equal repeated letters, whose invariant word uses unlabeled copies.
If the total active size is even and a local block has odd
active size, no placement survives. If the total is odd,
at least one local block has odd active size. Both sides of
the block identity are then zero.

\paragraph{Identifying the filtered kernel.}
For $s=q\beta$ take a small internal family in $I_\beta^j$ and lift it
linearly to actual differentials $Y$ as above. On an internal
basis form $\gamma_q(Y)$ and extend these values linearly.
The resulting map takes values in the cycles of the proper ideal
of weight at least $Lq-|S|$. In top degree its $P$ image is
zero by the block computation, since $Y$ is a raw boundary on
each copy. In lower degree every raw cycle is a raw boundary.
At the finite stage this is an assertion about the whole map,
since a linear section of the raw differential onto its image
gives simultaneous raw primitives.
Thus the map to cohomology takes values in the indicated
filtration of $K_S^{qj}$.

Its leading word is the image of the basis assignment in
$\Gamma^q(I_\beta^j)$. On the page of the jump it gives exactly the
natural linear map from $I_\beta^j$ to the whole-support subspace.
By the absence of incoming differentials of length at least
$\rho_q$, this identification persists to the last page.
Changes in raw lifts preserve the leading words for the same
boundary letters. Changes of basis and maps between diagrams
preserve their classes there by the mixed-term calculation.
The natural inclusion
$\operatorname{gr}K_S\hookrightarrow
\operatorname{gr}H(\mathcal J_S^\bullet)$
is monic by the definition of the induced filtration. Hence
the maps to $\operatorname{gr}K_S$ also agree under these
changes. This proves that every whole-support subspace occurs
in the graded kernel and verifies the natural representative
assertion used at smaller arities.

For the converse only the top degree remains. Take any internal
family in $F^vK_S^{|A|}$. Lift the whole family to top arrays
of the proper ideal in $F^v$ and choose a simultaneous raw
primitive using projectivity. By Proposition~\ref{prop:grdec},
express the arrays as sums of actual top-degree orbit products
of weight at least $v$. Indeed, lift the graded coefficient
family at the current weight using the actual sections in that
proposition, subtract these products and repeat at the next
weight. There are only finitely many weights. Each marked
position uses a small internal space of letters, even though
the domain of the family of products may be large.
Pass to one common stage where the product expansion and the
raw boundary identity hold on the entire family. Only now
choose the basis defining $P$.

The projection of the full sum is zero. On its product
expansion $P$ preserves or raises the filtration. The
block computation gives an expansion with the same placement
types, and the projected marked letters are still small because
the block operators are linear at this stage. For every factor
the change from the original letter is a raw boundary.
Choose primitives by linear sections on the whole family of
letters in that factor. On a mark these primitives have a small
domain, so their images belong to the preceding term of $g_B$.
On a residual factor they give elements of the preceding term
of $h_R$ with no size constraint. Consequently the two
expansions at weight $v$ have the same image in the limiting
page modulo the whole-support subspaces, by the top cohomology
description above. The projected expansion has zero image.
Thus the original leading class belongs to the whole-support
subspace. The argument required no compatibility between
projections chosen at different restrictions.

\paragraph{Return to the individual factors.}
For $S\ne\varnothing$ use the exact sequence
\[
 0\longrightarrow\mathcal J_S^\bullet\longrightarrow
 \mathcal C_S^\bullet\longrightarrow Q_S^\bullet
 \longrightarrow0 .
\]
Below the top degree raw cohomology vanishes, so the connecting
homomorphism identifies $H^i(Q_S^\bullet)$ with $K_S^{i+1}$ for
$i<|A|$. The latter is small. Its filtration has finitely many
small successive quotients, and small objects are closed under
extensions by exactness of $\mathcal L$ and its natural
inclusion in the identity functor. Hence
$H^i(g_S)=\mathcal L H^i(Q_S^\bullet)=H^i(Q_S^\bullet)$ in
this range. This is zero for a distinguished mark. In top degree
all raw representatives are closed.

For completeness, the residual complex is the quotient
$Q_S^\bullet/g_S$. Indeed the kernel of
$Q_S^\bullet\to h_S$ takes values in the small space $E_S$,
so is small, and every small family in $Q_S^\bullet$ has
a small raw lift and dies modulo full labels. The exact sequence
on cohomology of this quotient reduces to
\[
          H(h_S)= H(Q_S^\bullet)/\mathcal L H(Q_S^\bullet),
\]
because $\mathcal L$ is exact and its map to the identity is
monic. This has only top cohomology, represented by raw closed
arrays. For an empty active set the same statement just uses
degree zero. This proves Proposition~\ref{prop:binary-kernel}.\hfill$\square$

In particular, in degree one all whole-support kernels vanish.
In degree two the only possible kernel is $\gamma_2(I^1_{m/2})$
when $m=s$ has all entries even and $|m/2|\ge2$.
The boundary letter is represented by the differential of an
invariant tensor on a half-profile, namely the constant one-index
array with this value. Its divided square at $i,j$ sums over
unordered bipartitions of the prescribed profiles with one
selected position on each half. Every such partition occurs
once. In the single-color case this is exactly the right-hand
side of the binary exchange identity \eqref{eq:shuffle}.

\section{Raw cochains and shuffle products at odd primes}\label{sec:odd-raw}
Let $p$ be odd. We specify the signs in
Proposition~\ref{prop:grdec} for products of different profiles.
All the raw calculations are first made on actual vector spaces
at a common restriction. The empty profile supplies the unit in
degree zero. We use divided powers only on elements of positive
physical size and we set $\gamma_0=1$.

Order the colors with the active color first. Given profiles $b,c$
and selected degrees $j,k$, define $x\star y$ by summing over
ordered placements of the two blocks. In each placement evaluate
the two arrays on the selected positions of their blocks in the
induced orders, with value zero for inconsistent counts. Use the
sign of the shuffle of the selected positions, times the sign of
the physical shuffle within each twisted color. This defines an
equivariant alternating array by transport. For
$t(b)=\sum_i\epsilon_i b_i$ put
\[
 x*y=(-1)^{t(b)k+\sum_{i>l}\epsilon_i b_i\epsilon_l c_l}x\star y,
 \qquad |x|_{\rm par}= j+t(b)\pmod 2 .
\]
We suppress the product sign when there is no ambiguity.
The exponent in the change of signs is bilinear, so associativity
follows by expanding over ordered placements of three blocks.
The swap exponent for $\star$ is $jk+\sum_i\epsilon_i b_i c_i$.
Adding the two changes of signs gives $(j+t(b))(k+t(c))$.
For $\star$, deleting a position in the second block carries
the additional sign $(-1)^j$. Increasing $k$ by one changes the
sign correction by $(-1)^{t(b)}$, whereas increasing $j$ does
not change it. Thus
\[
 d(x*y)=(dx)*y+(-1)^{|x|_{\rm par}}x*(dy).
\]
For an even letter $z$, define $\gamma_m(z)$ by the same rule
summed over unordered placements of $m$ copies, with all
pairwise sign corrections. An interchange of two copies has
sign $+1$, so each placement is counted once. The identities
for these powers follow by distinguishing copies inside a
placement and do not require $m!$ to be invertible.
The additional color sign restores the order of the signed
colors in the graded tensor product. For a single signed active
color the correction to $\star$ is $(-1)^{bk}$.
\subsection{The signed raw complex}
Let $p$ be odd and equip all active slots of a raw tensor power
with the sign twist. Fix a basis indexed by $i$ in the covector
space. In an alternating array on selected indices the selected
tensor positions are now symmetric and the unselected positions
are alternating. With unselected degree as parity, the sum over
all arities of these complexes, with the signed shuffle product,
is the differential algebra
\[
                \Gamma(u_i:i)\otimes\bigwedge(e_i:i),
        \qquad d e_i=u_i,\qquad d u_i=0 .
\]
Here $u_i$ and $e_i$ each occupy one physical slot. In particular
$u_i$ has selected degree one, and $e_i$ has selected degree zero.
In the rescaled coordinates below, $\gamma_a(u_i)$ is the tensor
of $a$ identical selected entries. In the original array coordinates
it is $(-1)^{a(a-1)/2}$ times that tensor, by the sign correction
for each pair of copies. The product of two such powers
has the binomial coefficient of the shuffle. To see the signs
directly, identify the orientation of the selected slots tensored
with the orientation of all slots with the dual orientation of
the complementary slots, using the selected slots first. Rescale
this identification in selected degree $j$ by
$(-1)^{j(j-1)/2}$ so that the deletion differential is
exterior contraction on the complement followed by symmetric
multiplication on the selected entries. Equivalently choose the
complementary orientation convention by requiring the singleton
identity $d e_i=u_i$ and the ordinary exterior derivation rule.
Explicitly, if $I$ is the ordered set of selected positions with
positions numbered from zero, this rescaled orientation sign is
$(-1)^{\sum_{i\in I}i}$. Deleting the selected position $i$ that
has $k$ selected predecessors therefore contributes the sign
$(-1)^{i-k}$, the sign of its position in the enlarged complement.
On concatenating blocks with $b$ slots in the first and $k$
selected slots in the second, the extra sign is $(-1)^{bk}$,
in agreement with the parity suspension.
The coefficient for selecting another entry of type $i$ is then
one plus the previous number of selected entries of type $i$.

For one basis index the differential on the summand of total
size $t>0$ is
\[
          e_i\gamma_{t-1}(u_i)\longmapsto t\gamma_t(u_i).
\]
Thus normal representatives of cohomology are precisely the
linear span of the products over the basis indices of
\[
     1,\qquad \gamma_{pa}(u_i),\qquad
                 e_i\gamma_{pa-1}(u_i)\qquad (a\ge1).
\]
Indeed each other multidegree has a contractible factor, and the
differential is identically zero on the displayed multidegrees.
These normal representatives are closed under products and under
divided powers on even elements of positive size. Every resulting
multidegree is still coordinatewise divisible by $p$.
Here divided powers are sums over unordered copies, so that
$\gamma_m(z+z')=\sum_{a+b=m}\gamma_a(z)\gamma_b(z')$
for even elements, and $d\gamma_m(z)=(dz)\gamma_{m-1}(z)$.
These identities follow by marking the copy differentiated or
the copies of either type in a shuffle.

\subsection{Divided powers of boundaries}
Let $x$ have odd unselected degree, be homogeneous in the two
degrees, and occupy $b\ge2$ slots. Put $y=dx$. Then
\[
       [\gamma_m(y)]=0\quad(m\ge1),\qquad
                   [x\gamma_{p-1}(y)]=0 .
\]
In particular the first assertion applies to $m=p^a$.
Both expressions are closed by the divided-power rules.
It suffices to prove the first assertion for a monomial $x$,
since expanding a sum by the divided-power identity produces
products with at least one boundary and all other factors closed.
For the second assertion the cohomology class is additive in
$x$. Indeed, writing $y'=dx'$, all mixed terms of the expression
for $x+x'$ sum to
\[
 d\left(\sum_{a+c=p-2}
       \frac{x\gamma_a(y)x'\gamma_c(y')}{a+1}\right),
\]
since $-(c+1)=a+1$ in the field. Scalar multiples require only
homogeneity.

If the monomial has at least three exterior entries, the
summands of $dx$ have mutually overlapping exterior supports.
Any product of two of them vanishes, as does the second or
higher divided power of an individual summand. For the latter
fact one can use the same integral shuffle algebra before
reduction, since it is torsion free in the indicated basis and the
ordinary square is zero. This proves the assertion for such
monomials. In the other case write
\[
 x=e_i\gamma_{t_i-1}(u_i)\prod_{j\ne i}\gamma_{t_j}(u_j),
 \qquad t_i\ge1,\qquad
 y=t_i\Gamma_t,\qquad \Gamma_t=\prod_j\gamma_{t_j}(u_j).
\]
We may assume $p\nmid t_i$. Put $D=\sum_j s_p(t_j)$ with
$s_p$ the base-$p$ digit sum. Then $D\ge2$, because $D=1$
would force $t_i$ to be the only nonzero entry and to equal
one. The coefficient of $\Gamma_{mt}$ in $\gamma_m(\Gamma_t)$
is the integer
\[
                  \frac{\prod_j (m t_j)!}{m!\prod_j(t_j!)^m}.
\]
For $p\mid m$ and $m>0$ its $p$-adic valuation is positive.
Indeed $v_p(n!)=(n-s_p(n))/(p-1)$, so the valuation is
\[
 \frac{m(D-1)+s_p(m)-\sum_j s_p(m t_j)}{p-1}
       \ \ge\ \frac{(m-s_p(m))(D-1)}{p-1}>0 ,
\]
Here $s_p(m t_j)\le s_p(m)s_p(t_j)$ follows by multiplying
the digit expansions before carrying, and $s_p(m)<m$ since
$m\ge p$. For $p\nmid m$ one instead has
$\gamma_m(y)=d(x\gamma_{m-1}(y))/m$.
Finally, the coefficient of
$e_i\gamma_{pt_i-1}(u_i)\prod_{j\ne i}\gamma_{pt_j}(u_j)$
in $x\gamma_{p-1}(\Gamma_t)$ equals
\[
        \frac{(pt_i-1)!}{(p-1)!(t_i-1)!(t_i!)^{p-1}}
                   \prod_{j\ne i}\frac{(pt_j)!}{(t_j!)^p}
            =\frac{\prod_j (p t_j)!}{p!\prod_j(t_j!)^p}.
\]
The omitted scalar $t_i^{p-1}$ from using $y$ instead of
$\Gamma_t$ is one in $F$. The displayed coefficient has valuation
$D-1>0$, completing the proof. The exclusion of the singleton is
essential, since $x=e_i$ gives two of the displayed normal
representatives.

\subsection{Passive colors and the ordinary active action}
The same claims hold with any number of passive ordinary or
signed colors, and for either active twist. Here the raw spaces
are taken over all profiles of the color sizes. A profile consists
of a number of disjoint slots in each color, each bearing an
independent copy of the covector space for its color. For a
passive ordinary color tensor the algebra with its divided-power
algebra, and for a passive signed color tensor it with its exterior
algebra. Use the graded tensor product with parity the total
exterior degree. All passive generators have zero differential.
In the ordinary active case the selected variables are exterior
and the unselected are divided variables. For each basis index
the differential is then
\[
 \gamma_t(u_i)\ \longmapsto\
                   e_i\gamma_{t-1}(u_i),\qquad d e_i=0 ,
\]
since each selected variable is obtained by marking one of
the previously unselected slots. Thus the entire positive
active-size part is contractible in each multidegree, and
the normal algebra consists just of the passive factors in
active size zero. For the signed active case take the previously
listed normal representatives times arbitrary passive monomials.
Products and divided powers of sums of normal representatives
remain in the normal space in both cases. In particular all
mixed divided powers of such sums use only normal profiles,
with zero allowed.

For the repeated-boundary assertion $b$ now counts all physical
slots together and odd parity refers to all exterior factors.
In the ordinary active case either $dx=0$ or the claimed
classes vanish by positive active size. For signed active size,
the previous monomial proof needs only two observations.
When a monomial contains a passive exterior generator, every
summand of its differential retains that generator, so all
required higher powers vanish by exterior overlap.
Otherwise include the passive ordinary variables in the vector
$t$ of divided multiplicities, with $i$ still an active index.
The integral shuffle coefficient is the same, since one divides
by the single $m!$ permuting whole copies and independently
shuffles positions within each color. Thus even a single active
slot together with a positive passive size satisfies the
digit-sum argument. If the active size is zero then $y=0$
directly. This proves all assertions for arbitrary color profiles.

\paragraph{Iterating the two words.}
Let $q=p^j$ with $j\ge0$ and choose any odd element $U$
satisfying $dU=\gamma_q(y)$ where $y=dx$ as above. Existence
follows from the boundary calculation on the raw complex.
The higher mixed word $U\gamma_{q(p-1)}(y)$ is also a raw
boundary. Indeed for $1\le t\le p$ one has the integral
shuffle identity
\[
      \gamma_t(\gamma_q(y))
         =\frac{(tq)!}{t!(q!)^t}\gamma_{tq}(y).
\]
Its coefficient counts partitions of $tq$ copies into $t$
unordered groups of size $q$. Regrouping preserves the signs
by associativity and even parity. The coefficient is prime to
$p$ by the digit-sum formula, since $s_p(tq)=s_p(t)$.
Apply the preceding calculation to $U$ in place of $x$, noting
that its physical size is $qb\ge2$. Use $t=p-1$ for the mixed
word and $t=p$ for the next pure word. Thus the two raw
primitives can be chosen successively at every power, with
the differential equality in the raw complex at each step.

\paragraph{Projection of closed words.}
In a fixed basis let $P$ be projection onto the displayed normal
subspace along the direct sum of the contractible multidegrees.
If $z$ is an even closed homogeneous raw factor of size at least
two, then $z-Pz$ is the differential of an odd raw element of
that size. Every positive divided power of this difference is
a boundary by the preceding calculation. The binomial expansion
thus gives
\[
                 P\gamma_m(z)=\gamma_m(Pz).
\]
For products of closed factors the same identity follows by
multiplicativity on cohomology and closure of the normal subspace
under products. Therefore this projection can be applied factorwise
to any product of closed words, with no assertion about nonclosed
factors. The choice of basis is made after all needed common
restrictions and is not assumed compatible with further ones.

\section{Successive differentials in odd characteristic}
\label{sec:odd-pages-dec}

Let $p$ be odd. We use the physical profiles, the associated graded
description by the complexes $g_B,h_R$, and the signed shuffle convention
of the raw calculation. Write $d$ for the differential of cochains.
A homogeneous element has parity its cochain degree plus the number
of physical slots of signed colors, reduced modulo two. This is the
total exterior parity in the raw model, and $d$ is odd. All products
use the corresponding signs. Profiles $B$ record the number of slots
of each color and $|B|$ denotes their total number. A fixed spectator
may be given its own singleton color. Multiplication and repetition
always take place in the allowed multidegrees. In particular $qB$
for $q>1$ cannot occur if $B$ uses a fixed spectator.

Write $\mathcal J_S^\bullet=C_S^\bullet(J_S^{<})$ and
$\mathcal C_S^\bullet=C_S^\bullet(W_S)$ as in
Section~\ref{sec:kernel}. Use the filtration on
$\mathcal J_S^\bullet$ with weight $w=Lb-e$, where $L>|S|$ is
fixed also in smaller arities, $b$ counts marked blocks and $e$
is their total physical size. The associated graded is $E_0$.
The differential $d_s$ has degree one and increases weight by $s$.
The residual block has weight zero. Exclude the unmarked word and
a single mark on all of $S$. These exclusions concern the whole
word. In particular, a single proper mark with a nonempty residual
is allowed. The empty profile contributes the field as a residual
and is never a mark.

We induct on $|S|$. In each arity we first compute the associated
graded of $H(\mathcal J_S^\bullet)$, then identify the filtration
of the kernel of its map to raw cohomology, and finally recover
the input on $g_S$ and $h_S$ needed at the next arity. This uses
Proposition~\ref{prop:grdec} in the current arity. The induction
does not require a splitting of the filtration of cohomology.
The starting cases with no proper marks have
$\mathcal J_S^\bullet=0$. If there are no active slots, the
differential is zero, so the inclusion into the raw complex is
injective on cohomology as well.
\paragraph{Letters and quotients.}
For a profile $B$ put
\[
 Z_B=\ker(d:g_B\to g_B),\qquad I_B=\operatorname{im}(d:g_B\to g_B),
 \qquad I_B^+=\{\text{even part of }I_B\}.
\]
Use $I_B^-$ for the odd part. By $\Gamma U$ on a superspace we mean
the divided-power algebra on the even part tensored with the exterior
algebra on the odd part. This is the algebra of invariant words
with signed transport, with shuffle multiplication. For $I\subset U$
graded and $q=p^j$, $j\ge1$, put
\[
 \mathcal D_q(U,I)=
 \Gamma U\Big/
   \big(I^-,\ \gamma_a(y): y\in I^+,\ a=1,p,\ldots,p^{j-1}\big).
\]
Use homogeneous generators, equivalently taking their spans with
all their homogeneous sums. In an adapted basis, boundary letters
of odd parity are excluded, and the multiplicity of each even
boundary letter is divisible by $q$. This follows from
$\gamma_a(y)\gamma_b(y)=\binom{a+b}a\gamma_{a+b}(y)$ and Lucas'
formula. Expanding a divided power of a sum gives no additional
relations. Thus $y\mapsto\gamma_q(y)$ on $I^+$ is linear in this
quotient over $\mathbb F_p$. Moreover the words
$\gamma_{qm}(y)$ have exactly the multiplication coefficients
of divided powers on one new even letter of multiplicity $m$,
again by Lucas' formula. This description uses no choice of
representative for a cycle modulo the boundary space.

\begin{lem}[Cohomology of a repeated type]\label{lem:odd-pairs}
Let $G$ be a bounded complex of a fixed nonempty profile $B$
with the indicated parity, $Z=\ker d$ and $I=\operatorname{im}d$. In $\Gamma G$ use the signed product
rule and $d\gamma_m(x)=(dx)\gamma_{m-1}(x)$ on even letters.
Then $H(\Gamma G)$ is naturally the tensor product of
$\mathcal D_p(Z,I)$ and the exterior algebra on a copy of $I^+$.
The first factor maps by words in cycles. The new odd letter is
\[
 \zeta_0(y)=[x\gamma_{p-1}(y)],\qquad dx=y\in I^+ .
\]
For $y$ of degree $i$ and profile $B$ this letter has degree $pi-1$,
profile $pB$ and $p$ marks. The statement holds degree by degree
in each prescribed physical size.
\end{lem}

\begin{proof}
First work on an internal bounded complex and choose a homogeneous
basis of pairs and isolated cycles. For a pair $x\mapsto y$
with $x$ even and $y$ odd the two words in positive multiplicity
$m$ have differential $\gamma_m(x)\mapsto y\gamma_{m-1}(x)$,
an isomorphism. For $x$ odd and $y$ even the differential is
\[
 x\gamma_{m-1}(y)\longmapsto m\gamma_m(y).
\]
Both words survive exactly for $p\mid m$. They form divided
powers on the even letter $\gamma_p(y)$ times an exterior algebra
on the odd letter $x\gamma_{p-1}(y)$. Indeed the product
coefficients for the even powers follow from Lucas' formula,
and $\binom{pm+p-1}{p-1}=1$ in $F$. Tensoring these calculations
over the basis pairs and isolated cycles gives the claimed basis.
The tensor product calculation follows by splitting each finite
complex into its cohomology and contractible summands. Only the
finitely many multiplicities in the prescribed size are needed.

We verify that the maps realizing this calculation commute with
cochain maps preserving all gradings, including maps that
identify letters. An odd boundary letter is exact and so is an
even one. Products of these with words in cycles are exact.
Thus the map from words in cycles factors through
$\mathcal D_p(Z,I)$. The new odd class is independent of the
preimage, since replacing $x$ by $x+z$ with $dz=0$ adds
\[
 z\gamma_{p-1}(y)=
 d\bigl(-(p-1)^{-1}zx\gamma_{p-2}(y)\bigr).
\]
For two pairs $x,y$ and $x',y'$ in the same degree, the mixed
terms for $x+x'$ sum to the differential of
\[
 \sum_{a+c=p-2}(a+1)^{-1}x\gamma_a(y)x'\gamma_c(y').
\]
Here $-(c+1)=a+1$ in $F$. Since $\lambda^p=\lambda$ in $F$,
the class is linear in $y$ and commutes with maps of pairs.
Its square is zero by odd parity. These maps therefore give
the natural isomorphism whose bijectivity the basis computation
proves. It passes to the bounded complexes in use here by
Lemma~\ref{lem:family-lifts}, since in each fixed physical size
only finite tensor powers, invariants, quotients and homology occur.
\end{proof}

Applying the lemma on each marked type $B$ gives the first page.
The residual factor contributes $H(h_R)$ and stays distinguished.
The differential on the associated graded preserves the list of
profiles and the residual, so imposing the two exclusions just
removes whole summands from this calculation. When only one copy
of a mark fits, its contribution is $H(g_B)$.

\paragraph{Smaller-arity input and the two kinds of target.}
The following describes precisely the inductive input used for the
page calculation. On smaller arities the residual cohomology classes
have closed raw lifts. For $z\in Z_B$ take its connecting class,
the class of $d\widetilde z$ in cohomology of the proper ideal on
$B$, for any marked lift $\widetilde z$. Its kernel consists of
cycles admitting closed raw lifts and contains $I_B$. As usual
the image is taken with the small-family convention.
The required smaller-arity assertion is that this image has the
filtered pieces listed next, with the indicated leading classes.
No other pieces are used. At $B$ use all ways to write its profile
as the one specified on the right. Let $y\in I_D^+$ have degree
$i$, let $q=p^j$, and let $s$ denote the weight of the target
minus $L-|B|$, the weight of the single letter on $B$.
\begin{equation}\label{target-display}
\begin{array}{ccccc}
 \text{target}&B&\text{degree}&\text{marks}&s\\ \hline
 Y_j(y),\ j\ge1&qD&qi&q&(q-1)L\\
 \zeta_j(y),\ j\ge0&pqD&pqi-1&1+q(p-1)&q(p-1)L
\end{array}
\end{equation}
Each target space is a copy of the indicated $I_D^+$, and the
transgressing letter has degree one less than the target. There
are no repeated-boundary inputs from a singleton since its small
marked space vanishes after common restriction. Display~\eqref{target-display} is
initialized without such pieces on the smallest supports.

For clarity the representatives used in this assertion can be
described in the raw complex. Lift a preimage of $y$ and take its
raw differential $\widetilde y$. Use
$\gamma_q(\widetilde y)$ for $Y_j(y)$, setting $Y_0=\widetilde y$.
Choose an odd primitive $\widetilde U_j$ of this raw representative,
using the original preimage at $j=0$. For $\zeta_j(y)$ take
\[
                 \widetilde U_j\,\gamma_{p-1}
                                      (\gamma_q(\widetilde y)).
\]
This is closed because its differential is $p$ times a divided
power. These representatives are ambient boundaries by the
repeated-boundary calculation for raw cochains, applied first to
the original preimage, then to $\widetilde U_j$.
They have the marked presentations indicated in display~\eqref{target-display}.
In fact $\gamma_{p-1}(\gamma_q(\widetilde y))=
\gamma_{(p-1)q}(\widetilde y)$. To see this, for $a<p$ use the ordinary
$a$th power divided by $a!$ and successively
$\binom{lq}{q}=l$ in $F$. The first jumps for $Y_1$ and
$\zeta_0$ coincide. For $q=p^j>1$ one has
\[
 q-1<q(p-1)<pq-1 .
\]
This orders all subsequent jumps. For instance the representative
of $\zeta_1$ has $1+p(p-1)$ original marks, one of profile $pD$
and $p(p-1)$ of profile $D$. We count a grouped primitive as a
single mark, irrespective of the number of marks in its
differential.

Write $Z_B[s]$ for the inverse image in $Z_B$ of connecting
classes of filtration at least $L-|B|+s$, and $Z_B[>s]$
for the strict version. Write $Z_B[\infty]$ for the kernel
of the connecting map. A marked lift of $z\in Z_B[s]$ can be
chosen with differential in filtration $L-|B|+s$. Indeed choose
a representative of the connecting class at this filtration and
subtract from the initial lift a primitive in $\mathcal J_B^\bullet$
of the difference. These choices can be made on the entire
internal test by Lemma~\ref{lem:family-lifts}. At a jump write
\[
  \pi_B\colon Z_B[s]\longrightarrow T_B,\qquad
  \ker\pi_B=Z_B[>s],
\]
where $T_B$ is the sum of the target spaces in
\eqref{target-display} having this value of $s$ and profile $B$,
with the source degree one less than the displayed degree.
By the smaller-arity input this is a surjection whenever $B$ is
proper. We call lifts of bases of the first row $U_j$ and of
the second row $V_j$. The first are odd and the second are even.
We also use $U_0$ for a preimage of $y$ under the initial
differential. These choices are local to a calculation.

\subsection{The page differential}
We prove the following description by induction on the positive
page index $s$. At page $s$, set aside the images of those targets
of \eqref{target-display} which filled the entire support $S$
at a jump of length less than $s$. We call these the standalone
classes. The description is of the quotient by this subspace,
without a choice of complement. The classes set aside will have
closed representatives and will receive no further differential.

Let $q$ be the smallest power $p^j$, $j\ge1$, with
$(q-1)L\ge s$. In the quotient use the following factors.
\begin{itemize}
\item For each proper type $B$ use $\mathcal D_q(Z_B[s],I_B)$.
\item For $j\ge0$ with
$(p^j-1)L<s\le p^j(p-1)L$, include an exterior algebra on the
letters $\zeta_j(y)$, linear in $y\in I_D^+$, with the profile,
degree and mark count in \eqref{target-display}.
\item For the distinguished residual use $H(h_R)$.
\end{itemize}
Take the component of the desired profile with the two original
exclusions. Marks in a divided power of multiplicity $m$ count
$m$ times. An exterior letter $\zeta_j$ counts as the whole
pattern of its displayed representative. At $s=1$ this is
Lemma~\ref{lem:odd-pairs} and the smaller-arity input, since
every $Z_B[1]$ is $Z_B$.

Apply the differential by the signed product rule. For a single letter
$z\in Z_B[s]$ replace it by its target under the indicated quotient map,
with $Y_j(y)=\gamma_q(y)$ when $s=(q-1)L$. For an even letter use
\[
              d_s\gamma_t(z)=(d_s z)\gamma_{t-1}(z).
\]
The differential vanishes on the existing letters $\zeta_j$, on
boundary powers, on residual cohomology and on standalone
classes. On the source subquotient the new targets are linear by
the divided-power quotient for $Y_j$ and by the preceding odd-pair
calculation for $\zeta_j$.

Here is the verification on actual representatives. Choose marked
lifts as above, the closed representatives of exterior and boundary
words, and closed lifts on the residual. Use the order of the factors
and the signs in Section~\ref{sec:odd-raw}. An ordered product of
patterns on disjoint profiles has additive weight, since the marks
are the union of the lists and their covered sets are disjoint.
When two residual factors occur their product is placed on the
union of their supports. An ideal contribution from this product
only increases the weight. Thus the sum of weights is a lower
bound after summing over placements. For a word in marks with
one residual the component at that weight is precisely shuffle
multiplication on the associated graded, by the orbit description
in Proposition~\ref{prop:grdec}. In particular, if several
placements give the same pattern their coefficients add, possibly
to zero. For a divided power, deletion specifies the unique copy
on which it acts. Decomposing that copy into further marks and
then summing over placements counts each choice of the new marks
among all identical ones once. This proves the displayed derivative
formula with its shuffle multiplicities, also when new marks agree
with old ones.

The differential raises the weight of each resulting word by
at least $s$. To justify the claimed value at the first possible weight,
let $\ell_B=L-|B|$ and let $z$ be a marked source of profile $B$.
In the proper ideal on $B$, an incoming differential at weight
$\ell_B+s$ has length strictly less than $s$ since
every source has weight strictly greater than $\ell_B$.
More explicitly, for the closed word $c$ representing the target
of $z$, equality in the graded cohomology of this ideal gives
\[
 d\widetilde z-c=du+v,\quad
 u\in\mathcal J_B^\bullet,\qquad
 v\in F^{\ell_B+s+1}\mathcal J_B^\bullet,\quad dv=0 .
\]
Here $c$ may be a linear combination, or zero at a missing jump.
For a remaining word $w$ of weight $a$ with
$dw\in F^{a+s}$, both $vw$ and $u\,dw$ have weight strictly
greater than $\ell_B+s+a$. Also $uw$ has weight at least
$\ell_B+1+a$ and its differential has weight at least
$\ell_B+s+a$. Thus $d(uw)$ is already a boundary at the
$s$th page of the product. The same estimates apply after shuffle
transport and with any of the allowed residual factors. This
proves the rule, including the vanishing of intermediate
differentials, for all the representatives specified by the
induction. In particular the proof does not use exactness of
permutation invariants on quotients.

\subsection{Cohomology at a jump}
First compute on internal diagrams
\[
 I_B\subseteq Z_B[>s]\subseteq Z_B[s]
   \xrightarrow{\pi_B} T_B\to0,\qquad \ker\pi_B=Z_B[>s].
\]
Choose a homogeneous basis of $I_B$, extend it in $Z_B[>s]$,
then lift a basis of $T_B$ to complete it in $Z_B[s]$.
Use the basis of the smaller $I_D^+$ for that component of
$T_B$. In view of Lemma~\ref{lem:family-lifts} we must verify
that the resulting isomorphisms are natural, even for maps
with kernel. We do so below. Work in a fixed profile with any
allowed residual factor.

At a jump for $Y_j$, a boundary letter $y$ is available with
multiplicities divisible by $q$. Its partner $U_j$ is an exterior
letter and the two words of positive total multiplicity $m$
in units of $q$ copies are
\[
       U_j\gamma_{q(m-1)}(y)\longmapsto
                        m\gamma_{qm}(y).
\]
Indeed Lucas' formula gives $\binom{qm}{q}=m$ in $F$.
Hence the even powers now require multiplicity divisible by $pq$.
The new exterior generator is
\[
 \zeta_j(y)=[U_j\gamma_{q(p-1)}(y)].
\]
The product rule here is the odd-pair calculation in the compressed
algebra with even basis $\gamma_{qm}(y)$ indexed by $m$. In the
actual closed lift in \eqref{target-display}, the primitive
$\widetilde U_j$ is treated as one grouped mark on $qD$.
Its image in $g_{qD}$ is a cycle, since its differential is in
the proper ideal there, and its leading transgression is $Y_j(y)$.
The product with $\gamma_{q(p-1)}(\widetilde y)$ is therefore a
representative of the displayed class. This argument is used
only when $pqD$ fits, so $qD$ is proper. One can take these
primitives on the basis of an internal space of size $O(r)$ and
extend linearly. The resulting linear maps into cochains
have the required leading values by the linearity proved below.

At a jump for $\zeta_j$, the partner $V_j$ is even. The differential
is the isomorphism in every positive multiplicity
\[
       \gamma_m(V_j)\longmapsto
                            \zeta_j(y)\gamma_{m-1}(V_j).
\]
All powers of this partner and all words with this exterior
generator disappear from cohomology. At the common first jump
the two calculations are independent. The exterior letters
$\zeta_0$ are independent of the divided powers of the boundary
letters by the first-page computation. More generally every
partner is lifted from a basis modulo $Z_B[>s]$, whereas every
boundary letter lies inside $I_B\subseteq Z_B[>s]$. Thus even
coinciding physical profiles cause no conflict among these pairs.
Tensoring the computations over a field gives the claimed next
page subject to the exclusions.

\paragraph{The two exclusions.}
An unmarked word is absent before and after the calculation.
A missing source for a pure or mixed target can therefore occur
only when its grouped mark occupies the entire physical set
by itself. In the two pair computations this removes the source
in multiplicity one in the paired units, with no other letters
or nonempty residual. All targets on proper profiles have their
partners by the smaller-arity input. No replacement of a factor
produces an empty word. Thus the unpaired targets on $S$ are
precisely the standalone classes of \eqref{target-display}.
The basis calculation proves injectivity of each new target
space at this step. In particular earlier jumps have already
been accounted for. For instance a smaller pure jump aimed at
a pure multiplicity divisible by $p$ in its units has zero
coefficient.

Each standalone target at jump $s$ has a closed actual
representative of weight $L-|S|+s$. No incoming differential
of length at least $s$ can reach that weight, since every proper
source has weight strictly greater than $L-|S|$. Consequently
a preceding standalone subspace is a subspace of cycles disjoint
from the image of the current differential. Taking the quotient
by that subspace before computing homology therefore has the same
effect as taking its quotient in homology. The target subspace
is then enlarged by the new standalone classes. These can be
recorded as successive subquotients. When two jumps coincide
at $(p-1)L$, their degrees differ modulo $p$. The calculation
requires no compatible choice of complements to these subspaces.

\begin{lem}[Naturality at a jump]\label{lem:odd-natural}
On the internal diagrams above, the map from the claimed next
word space to the cohomology of the present page modulo the
standalone classes is natural for all maps of diagrams preserving
the gradings. It induces an isomorphism on the filtered colimit.
For each compact coefficient family the calculation is realized
by actual shuffle representatives at a common restriction.
\end{lem}

\begin{proof}
For the letters remaining in $Z_B[>s]$ use the inclusion and
then take the classes of their words. The old relations on
$I_B$ are respected. At a pure jump the extra relation on an
even boundary $y$ kills $\gamma_q(y)$. In every word with
another factor this relation holds by differentiating the
corresponding partner times the remaining cycle. When the
partner would be a whole mark the relation holds in the
quotient by the newly recorded standalone classes. These are
all the new relations on words in the surviving cycles, by
the pair calculation. At a mixed jump the corresponding
exterior factor and its even partner have disappeared except
for the standalone target. The identities on previously
retained exterior factors commute with every map of diagrams.

For the newly created $\zeta_j$, let $Y=\gamma_q(y)$ at a pure
jump and write $\gamma_m^{\rm c}(Y)=\gamma_{qm}(y)$ in the
compressed algebra. For $m<p$ this is $Y^m/m!$.
Here $y\mapsto Y$ is linear in the present quotient.
Choose $U$ lifting the pure target $Y$, with zero component
at any simultaneous mixed target. For another choice $U+z$,
the difference of the two proposed representatives is
\[
 z\gamma^{\rm c}_{p-1}(Y)
   =d_s\bigl(-(p-1)^{-1}zU\gamma^{\rm c}_{p-2}(Y)\bigr).
\]
For $Y'$ with lift $U'$, the mixed terms in the expression on
$U+U'$ are the differential of
\[
  \sum_{a+c=p-2}(a+1)^{-1}
       U\gamma^{\rm c}_a(Y)U'\gamma^{\rm c}_c(Y').
\]
These two identities use only the signed product rule and
$\binom{q(a+1)}q=a+1$ in $F$. Every partner in these witnesses
is proper since its profile is $qD$ and $pqD$ fits. Both witnesses
contain at least two marks. Their products with further cycles
are still admissible. The class is therefore additive,
independent of the lift and homogeneous over $F$ by
$\lambda^p=\lambda$. This proves naturality also for maps
killing or identifying basis vectors. For the pure standalone
map use linearity of $y\mapsto\gamma_q(y)$ in the old quotient.
For a mixed standalone map use the naturality of the exterior
letter at the step where it was created.

These formulas give a basis-independent isomorphism by the
pair computations. In particular we never replace $Z_B[s]$
prematurely by its quotient by $I_B$. If $qD=S$, changing a
cycle $z$ by an even boundary $y$ may change $\gamma_q(z)$
by the nonzero standalone class $\gamma_q(y)$.

To pass to the coefficient category use
Lemma~\ref{lem:family-lifts}. Each $T_B$ consists of shifted
components of $I_D^+$ with $|D|<|B|$, so the flags form the
finite diagrams covered there. All calculations are in bounded
physical size. The functors of words at a fixed size use finite
tensor products, signed invariants and the indicated quotients.
For the relations on divided powers one may work on internal
diagrams in an adapted basis. The digit description of the
ideal gives the same subspace for every adapted basis, since
expansion of a divided power of a sum introduces only words
with a forbidden digit. Thus the relations themselves pass to
the filtered colimit. Since the maps just constructed are
natural, their internal isomorphisms induce inverse maps on
the colimit.

For clarity, an internal test of the word space factors through
one such diagram. Lift the marked coefficient spaces, including
the grouped primitives, on spaces of dimension $O(r)$, and the
residual on its full internal space. In a chosen basis take
the stated cochain representative for each generator, extending
its values linearly on that basis. A power need not be linear
on raw representatives. The two mixed identities and the
divided-power quotient prove equality of the induced maps on
the entire coefficient spaces at each internal stage. Equality
of page maps and the attendant primitive corrections can thus
be realized at one further stage by the same lemma. For a word
with arbitrary coefficient tensor take the linear combination
of its basis shuffle representatives. The marks used lie in
the lists chosen separately in the finitely many letter
positions. Cross terms reuse those lists. No bound on the
dimension of their tensor product is required. The estimates
for the product with $du$ in the page calculation show that
these representatives induce exactly the claimed differential
on these whole tests.
\end{proof}

After all jumps, the associated graded of $H(\mathcal J_S^\bullet)$
has the recorded standalone subspace with pieces
\eqref{target-display} on $S$. Its quotient consists of the
allowed words on
\[
 \Gamma\bigl(Z_B[\infty]/I_B\bigr)
 \quad\text{with distinguished residual factor } H(h_R).
\]
Indeed the next available power eventually exceeds every
allowable multiplicity, and no exterior generator $\zeta_j$
is then present. All factors in this last quotient admit
closed raw lifts. It remains to check the image in ambient
cohomology.

\subsection{Which classes are boundaries in the raw space?}
We claim that the induced filtration of
\[
 K_S=\ker\bigl(H(\mathcal J_S^\bullet)
                    \longrightarrow H(\mathcal C_S^\bullet)\bigr)
\]
has precisely the standalone pieces of \eqref{target-display}
on $S$, indexed by $I_D^+$ at the indicated degrees and
profiles. The proof compares the subspace
$\operatorname{gr}K_S$ of $\operatorname{gr}H(\mathcal J_S^\bullet)$
with the recorded subspace. We make no strictness assumption
on the map to raw cohomology.

Each standalone piece occurs in this kernel. Indeed the indicated
products of actual lifts are closed in $\mathcal J_S^\bullet$ and are raw
boundaries by the repeated-boundary calculation. To see the cost,
take a map from a small internal space to $I_D^+$ and work
degree by degree. Lift the entire map through $g_D^{i-1}\to I_D^i$
and then through the projection from raw cochains by projectivity.
Take the differential and realize all these linear identities on a
common restriction. Only then form the power or mixed word on each
vector of an internal basis and extend the family linearly. There are $O(r_\nu)$ sources.
Each uses boundedly many products in the prescribed positions.
The quotient formulas on the relevant page give the desired map
on the whole family. We do not assume linearity of a divided power
before passage to the page.

For the reverse inclusion let a compact test take values in
$F^w K_S$. Decompose its leading class at weight $w$ in the
quotient by standalone pieces. Represent its words by closed
lifts of the surviving letters, including the residual, and
form their shuffle products. For the marked letters one uses
a small space of cycles with closed lifts. The residual test
may have arbitrarily large dimension. The image of this sum
agrees with the chosen leading class modulo the standalone
subspace by Lemma~\ref{lem:odd-natural}. Correct the remaining
standalone component by the representatives already given.
Subtracting all these lifts leaves a class in
$F^{w+1}H(\mathcal J_S^\bullet)$. This remainder need not lie
in $K_S$, but the same procedure applies to any class in the
filtered cohomology. Iterating through the finite filtration
gives equality in cohomology with a sum of words in closed
factors and standalone terms, all of weights at least $w$.
All the choices can be made at once on the compact test by
Lemma~\ref{lem:family-lifts}.

Drop the standalone terms for the ambient calculation, since
they are already raw boundaries. Pass to a common restriction
witnessing that the remaining sum is a raw boundary. Only now
choose bases for the raw normal form. Replace each closed factor
by the normal representative of its cohomology class, choosing
the maps linearly and identically on interchangeable blocks.
This does not change the ambient class of any word. For ordinary
products this follows by the product rule. For divided powers
expand the sum of the normal representative and a boundary.
Every positive divided power of that boundary is a raw boundary
by the raw calculation, since a repeated marked block has size
at least two. All other factors in these products are closed.
Consequently the new sum is both a boundary and a normal
representative, so it is literally zero.

The replacements preserve or increase filtration. Indeed the
images of each list of marked factors under a linear projection
still comprise a list of at most the same size on those supports.
For a marked lift $\widetilde z$ choose a raw primitive of
$\widetilde z-P\widetilde z$ linearly on the small coefficient
space. Its image is a cochain in $g_B$, so the two resulting
cycles agree modulo $I_B$. The corresponding difference on
the residual is a boundary in $h_R$. It follows from the
limiting word formula that all leading classes agree modulo
standalone pieces, including powers of repeated factors.
Since the projected sum is zero, the weight-$w$ class of the
original family lies in the standalone subspace. This proves
the reverse inclusion. The argument neither passes the normal
projection through a later restriction nor splits the filtration
of $K_S$.

\subsection{Closing the induction on the two types of coefficients}
The empty profile has no marked complex. Its residual is the
field, with the identity as raw lift. In what follows $S$ is
nonempty, a condition needed for $g_S=\mathcal L Q$ below.
Put $C=\mathcal C_S^\bullet$ and
$Q=\operatorname{im}(C\to C_S^\bullet(W_S/J_S^{<}))$.
The short exact sequence
$0\to\mathcal J_S^\bullet\to C\to Q\to0$ gives
\[
 H^i(C)\longrightarrow H^i(Q)
       \stackrel{\delta}{\longrightarrow} K_S^{i+1}\longrightarrow0 .
\]
The kernel object $K_S$ is small because it has a finite
filtration with small pieces. Exactness and idempotence of
$\mathcal L$ imply that small objects are closed under extensions.

Since $g_S=\mathcal L Q$, exactness gives $H(g_S)=\mathcal L H(Q)$.
The connecting map on its cycles therefore has all of $K_S$ in
the next degree as image. Its kernel consists of the cycles with
closed raw lifts. In fact equality of classes only requires one
to lift a cochain whose differential corrects a given representative.
All choices on a small coefficient space can be made there by
projectivity. This recovers the prescribed filtration of $Z_S$.

Finally $h_S=Q/g_S$. The kernel of $Q\to h_S$ is small since it
takes values in $E_S$, and every small family in $Q$ admits a
small lift, hence has zero image in $h_S$. Since $H(g_S)=\mathcal L H(Q)$ as a subobject
of $H(Q)$ in every degree, the cohomology sequence gives
\[
 H(h_S)=H(Q)/\mathcal L H(Q).
\]
Indeed $H(Q)$ is the sum of the image of $H(C)$ and
$\mathcal L H(Q)$. Applying $\mathcal L$ to the connecting
sequence gives a surjection onto $K_S$ in the next degree.
Consequently every class in $H(h_S)$ has a closed raw lift.
To lift a prescribed representative, lift the cochain accounting
for the difference by a boundary along $C\to h_S$ and add its
differential. Projectivity gives simultaneous choices on every
compact family. This completes the induction on the two
coefficient complexes, including the case of a nonempty profile
with no active slots.

\section{From the kernel calculation to symmetry}
\label{sec:close-sym}
\subsection{The point stabilizer and the degree-two kernel}
We prove the induction step for Theorem~\ref{sym}, including
the exceptional test used on smaller sets in
Section~\ref{sec:grdec}. The cohomology calculation in the
current arity is available before this step. A trivial group
requires no correction. With a nontrivial
group fix a point $i_0$ in a color $A$ of size at least two.
Use induction on group order to make the family invariant under
the stabilizer, creating an individually fixed color at $i_0$.
Its singleton count excludes both exceptions. The cost is linear
on proper supports and all new defects still cost this much,
by including all translates. Now write $v_i=gT$ for $g i_0=i$,
using the corrected $T$. This is well defined. Then
\[
                 z_{ij}=v_j-v_i
\]
is an actual equivariant two-index cycle in the proper ideal, a
boundary in the raw space. Thus its class belongs to $K_S^2$.

\paragraph{Proof of Proposition~\ref{prop:K2}.}
If the active set is empty there are no two-index cochains and
$I_B^1=0$. Assume now that the active set is nonempty.
In characteristic two the only possible whole-support degree
is $qi=2$, with $q=2$ and $i=1$. In odd characteristic $qi=2$
is impossible for a positive power $q>1$ of $p$. For the mixed
target $pqi-1=2$ forces $p=3,q=1,i=1$. The even parity of the
boundary letter in this latter case requires an odd number of
twisted slots in the copy. In each case the source profile $B$
satisfies $pB=S$, and $|B|\ge2$. There is just one weight
$pL-|S|$ in the kernel in this degree. Its letter space is
$I_B^1$ in characteristic two or the even part thereof in
characteristic three. A preimage is a degree-zero element of
$g_B$, represented by an actual invariant $x$ in the indicated
twisted action. Here $A$ meets $B$, so the degree-zero
differential is injective, including in $g_B$, since evaluation
of $dx$ at one selected position recovers the underlying $x$.
This proves the asserted description of the graded pieces.

\paragraph{The filtered conclusion.}
Give $K_S^2$ the intersection filtration from
$H^2(\mathcal J_S^\bullet)$. When the exceptional profile exists,
put $w_0=pL-|S|$. The filtration is finite and separated. Hence
the preceding calculation gives
\begin{equation}\label{eq:kernel-cutoff}
 K_S^2=F^{w_0}K_S^2,\qquad F^{w_0+1}K_S^2=0 .
\end{equation}
Indeed successive terms agree wherever their quotient vanishes,
starting at the two ends of the filtration. Thus passage to the
one remaining graded quotient is a canonical isomorphism. If
there is no exceptional piece, the same argument gives $K_S^2=0$.
In particular a family of proper cycles which is a raw boundary
and has a presentation strictly above $w_0$ is a proper boundary
as a family. For this last assertion apply the compact test to
the epimorphism from proper one-cochains onto proper boundaries.
The filtration condition concerns the map on the whole test.

\paragraph{A common correction.}
In the two exceptional cases respectively write
\[
       Q(x)=\gamma_2(dx),\qquad Q(x)=x\gamma_2(dx).
\]
Products here use the shuffle signs of Section~\ref{sec:odd-raw}
at odd primes. The class of $z$ on a parameter space $\Lambda$
defines a map $\Lambda\to K_S^2$. By the one-weight
identification it is a map to $I_B^1$. This object is small,
being an image of $g_B^0$. Factor through a small internal
space $P$, and lift $P\to I_B^1$ first to $g_B^0$ and then
to actual invariant zero-cochains. These are lifts of maps by
projectivity. They can be taken at one stage, by the finite
family construction of Section~\ref{ind}. Choose an internal
basis for $P$ and write $x_j$ for the lifted sources and $\ell_j$
for the coordinates of $\Lambda\to P$. There are $O(r_\nu)$
of them. By the page identification on this internal space,
the linear map with values $Q(x_j)$ on its basis represents
the given class. Each such word is a raw boundary by the
raw calculation, with primitives chosen linearly on the same
basis. Therefore there is an equivariant proper one-cochain $u$
with a common list of linear cost such that
\begin{equation}\label{eq:common-correction}
                 z=du+\sum_j\ell_j Q(x_j).
\end{equation}
Indeed the difference maps into proper boundaries and the
whole map lifts as in \eqref{eq:kernel-cutoff}. With no exceptional
piece the sum is empty. Subtract $u_{i_0}$ from the stabilized
family. Its translates now differ by exactly the displayed sum.
When the sum is zero their common value is fixed.

To return to the original slot spaces choose one projection
onto the final restriction for each color. Pull back all the
identities along these projections. They commute with every
permutation of that color. The difference between the old
tensor and its projected tensor is a sum, by telescoping one
slot at a time, of terms with a unary from the annihilator of
the restricted space. These unaries form a common proper list
of linear cost. This proves the proper assertion by the
contradiction argument of Section~\ref{ind}.

If full labels are allowed, restrict $\Lambda$ to the common
kernel of all functionals multiplying full labels in the input
defects. Its codimension is at most $|G|r$. Choose a complement
and replace the tensor by zero there, using its values on a
basis of that complement as full labels. On the kernel use the
proper assertion. Restrict once more to the common kernel of
the functionals $\ell_j$ in \eqref{eq:common-correction}, at
additional codimension $O(r)$. On a complement the same
full-label argument removes the family. Extend the proper
correction by zero along the chosen complements. This gives the
full-label assertion with the claimed cost.

\paragraph{The exceptional test used by the next arity.}
Apply the construction to arbitrary linear lifts of the whole
internally fixed space of the finite generator quotient on a mark,
using its entry colors. Its defects lie in one strict ideal. For
this application call the mark $S$ and the profile of one of
its $p$ copies $B$. Rotate the copies by $s$ taking $i_0$ to
the corresponding point on the next copy. Include the correction
lists, the source lists and all translates in a single further
regularization. Project $(s-1)T$ to the prescribed $p$ copy
labels and take the common diagonal in identical bases. By the
support computation in Section~\ref{sec:grdec}, strict corrections
do not contribute. The prescribed placement occurs once with a
fixed nonzero sign. Diagonal extraction sends a coefficient $a$
to $a^p=a$. Thus, up to that sign, the test is the projection of
the linear family
\[
                       X=\sum_j \ell_j x_j
\]
to the surviving generator space on one copy. The same
calculation for a strict change of representative proves
independence after refinement.

\paragraph{A primitive on the kernel of the test.}
Let $\Lambda_0$ be the kernel of this projected map at the
indicated finite stage. Carry $\Lambda_0$ as an internal
subspace through subsequent restrictions. For any decomposition
supplied by Theorem~\ref{sym} we may take its corrected $T^*$
as our stabilized family, with $z=dT^*_\bullet$ and $u=0$ in
\eqref{eq:common-correction}. Thus the argument applies to the
source choices already made in the lower-arity call.
On $\Lambda_0$, the family $X$ has one
common strict presentation on $B$, since zero projection means
membership in the ideal of the strictly smaller supports of the
refined list. We show that the rightmost term of
\eqref{eq:common-correction} becomes a proper boundary on this
whole subspace. In particular, we do not substitute a
parameter-dependent expression into a nonlinear representative
as if it were linear.

For two actual sources $x,x'$ set $y=dx$, $y'=dx'$. The identities
\begin{equation}\label{eq:polar-primitive}
 Q(x+x')-Q(x)-Q(x')=
 \begin{cases}
 d(xy') & p=2,\\
 d\big(xx'y'+\tfrac12xyx'\big) & p=3
 \end{cases}
\end{equation}
hold before passage to any quotient. In the binary case the
cross term is $yy'$. In the ternary case $x,x'$ are odd and
$y,y'$ even in the suspended convention. Differentiating the
second primitive gives
\[
 yx'y'-x(y')^2+\tfrac12(y^2x'-xyy')
 =x\gamma_2(y')+x'\gamma_2(y)+(x+x')yy'.
\]
Here $y^2=2\gamma_2(y)$ and $-2=1$ in $\mathbb F_3$. This is the
cross term in the expansion of $Q$. Also $Q(ax)=aQ(x)$ for
$a\in F$, since the degree is $p$.

Factor $\Lambda_0$ through its image under the coefficient
map $\lambda\mapsto(\ell_j(\lambda))_j$. Choose an internal
linear section from this image back to $\Lambda_0$ so that the
same strict presentation is available on the image. On each vector $c$
of an internal basis of this image, telescope
\eqref{eq:polar-primitive} in a fixed order to obtain
\[
 Q\Big(\sum_j c_j x_j\Big)-\sum_j c_j Q(x_j)=dP_c .
\]
Every monomial of $P_c$ uses an $x_j$ or a selected copy
of $dx_j$ on a proper block. Repeated appearances of a label
can be grouped with arbitrary complementary multipliers. Hence
the same $O(r_\nu)$ labels, in boundedly many placements,
work for \emph{all} these primitives. Extend both $P_c$ and the
first term on the left linearly from this basis and pull back
to $\Lambda_0$. The resulting equality is now one identity
of linear maps at the finite stage. The first term is a raw
boundary since the other two terms are raw boundaries.

On the same basis use the common strict presentation of $X$ in
each of the $p$ copies in the first term. Choose one strict
submark in each copy. These $p$ marks are disjoint and cover
at most $|S|-p$ slots. The entire linearly extended first term
therefore lies in $F^{w_0+p}\mathcal J_S^2$. Its class vanishes
by \eqref{eq:kernel-cutoff}. Write $dR$ for the linear extension of the
first term and $P$ for the corresponding extension of $P_c$.
Then \eqref{eq:common-correction} gives $z=d(u+R-P)$ on
$\Lambda_0$. Subtracting $(u+R-P)_{i_0}$ from the stabilized
family gives simultaneous fixed lifts modulo one common strict
ideal. This proof uses the higher filtration on the whole test
space, even when the number of basis elements increases with
$\nu$. Repeating it with the kernel at any further refinement
proves the assertion needed in Section~\ref{sec:grdec}.
This closes the group and arity inductions.
\hfill$\square$

\subsection{Ordinary symmetry and the exchange identity}\label{sec:shuffle}
We translate Theorem~\ref{sym} into the language of partition rank.
Only the untwisted action of the full symmetric group is needed
from this point on.

In characteristic two, for a symmetric $k$-linear form $A$ with
$k\ge2$, call a $2k$-linear form $T_A$ an exchange representative
if it is symmetric in the last $2k-1$ slots and, for
$z=(z_1,\ldots,z_{2k-2})$, satisfies
\begin{equation}\label{eq:shuffle}
 T_A(x,y,z)+T_A(y,x,z)=
 \sum_{\substack{I\subset[2k-2]\\ |I|=k-1}}
 A(x,z_I)A(y,z_{I^c}).
\end{equation}
Here and below the arguments indexed by a set are taken in
increasing order. We first record why the representative exists
and how its dependence on $A$ interacts with the rank estimate.

\begin{lem}[Exchange representatives]\label{exchange}
Every symmetric $A$ as above admits an exchange representative.
Any two such representatives differ by a symmetric form. For
symmetric forms $A_1,\ldots,A_m$ of the same order,
$\sum_t T_{A_t}$ differs from a representative for $\sum_t A_t$
by a form of partition rank at most $\binom{2k-1}{k-1}(m-1)$
when $m\ge1$.
\end{lem}
\begin{proof}
Fix a multiset of $2k$ basis entries. For positions $i$ and $j$
let $b_{ij}$ be the sum of $A(x_I)A(x_{I^c})$ over unordered
bipartitions into $k$-sets that separate $i,j$. Each bipartition
separates zero or two of the three pairs in a triple, so
$b_{ij}+b_{jl}+b_{li}=0$. When the entries at $i,j$ coincide,
interchanging them pairs off the summands. A fixed summand would
require the two blocks to be exchanged, impossible since $k\ge2$.
Thus $b_{ij}=0$ in that case. We can assign a value to one
distinguished occurrence and extend the values by these prescribed
differences. They depend only on the distinguished basis entry
and the multiset. Multilinear extension gives \eqref{eq:shuffle}.
The transpositions with the first position generate the full group,
giving uniqueness modulo symmetric forms.

For symmetric $A,B$ put
\[
 D(A,B)(x)=\sum_{\substack{1\in I\subset[2k]\\|I|=k}}
                     A(x_I)B(x_{I^c}).
\]
This is symmetric away from the first slot. Its difference under
$(1\,2)$ comprises exactly the two cross terms in the expansion
of \eqref{eq:shuffle} for $A+B$. Thus $T_A+T_B+D(A,B)$ represents
$A+B$. Adding $D(A_t,\sum_{u<t}A_u)$ at step $t$ proves the
stated bound, with only one product per support at each step.
\end{proof}

\begin{cor}[Symmetry for a single tensor]\label{scalar-sym}
Let $M$ be a $d$-linear form on $V$, $d\ge2$. Suppose that
$\pr(\sigma M-M)\le r$ for every $\sigma\in S_d$. There is a
symmetric $S$ such that
\[
                 \pr(M-S)\ll_{p,d}r
\]
unless $p=2$ and $d=2k\ge4$. In that case there are a symmetric
$k$-linear form $A$ and a representative $T_A$ with
$\pr(M-S-T_A)\ll_d r$. In addition every representative of a
symmetric $A$ satisfies
\begin{equation}\label{small-source}
        \min_{S'\ \mathrm{symmetric}}\pr(T_A-S')\ll_d\pr(A).
\end{equation}
\end{cor}
\begin{proof}
Take one factor in each partition product of each defect. This
gives a common proper list of length at most $d!r$. A scalar form
in an ideal of $m$ such factors has partition rank at most $m$,
by grouping all terms with the same factor. Apply
Theorem~\ref{sym} with one color. The signed ternary case is
excluded. In the binary case each entry of $\gamma_2(dx)$
contains exactly one product $x_I x_{I^c}$ for each unordered
bipartition separating the two selected positions. These are the
differences of an exchange representative for $x$. Subtracting
the representatives removes all defects. Since the coefficient
field is binary, each nonzero scalar coefficient equals one.
Lemma~\ref{exchange} combines the $O_d(r)$ sources at total
rank cost $O_d(r)$. An empty list gives $A=0$.

For \eqref{small-source} take $R=\pr(A)>0$ and use $R$ as the
cost parameter in Section~\ref{ind}. In each separating
bipartition mark one proper factor from each of the two copies
of $A$, using the same decomposition on each half support.
The resulting list has length $O_d(R)$. Every term has two
disjoint marks of total size at most $2k-2$. The two-index
array therefore has filtration weight at least $2L-2k+2$,
where $L>2k$ is the filtration spacing. It is a differential
in the raw complex because $T_A$ is invariant under the point
stabilizer. In degree two, $K_S^2$ has only the possible weight
$2L-2k$ by Proposition~\ref{prop:K2}. By \eqref{eq:kernel-cutoff} the class of
this array is zero. Subtracting the distinguished entry of a
proper primitive gives a symmetric tensor. To spell out the
quantifier, if no constant sufficed we could take a sequence of
representatives with distance greater than $\nu R_\nu$, with
$R_\nu=\pr(A_\nu)>0$. The preceding argument on that sequence
gives one list of length $O_d(R_\nu)$ on an ultrafilter-large set.
Extending back from the common restriction adds only that many
unary labels. Grouping by the list then contradicts the stipulated
distance. Thus the cost is $O_d(R)$.
The case $R=0$ follows at once from \eqref{eq:shuffle}.
\end{proof}

\section{Repeated directions and integration}\label{sec:compression}

For a symmetric $d$-linear form the only extra identity needed
for integration concerns a direction repeated $p$ times. Denote
the resulting $(d-p+1)$-linear form by $\Phi S$. We first lift
a correction of $\Phi S$ back to $S$. We then recover a cube
test for the necessary correction from a test of $S$.
\subsection{Compression and a lift in arbitrary degree}
\label{sec:all-compression}

The compression bound below uses only the partition-rank estimate of
\cite{CY}. It applies to a single block of repeated directions at
a time, with at least one ordinary slot remaining.

\begin{lem}[Rank after repeating a direction]\label{lem:compress-lipschitz}
Let $A$ consist of $p$ slots of an $s$-linear form $F$ on $V$,
with $s>p$. Suppose that a $p$-cycle supported on $A$ fixes $F$.
Let $\Phi_A F$ denote the form obtained by setting all arguments
in $A$ equal to a single variable $x$. Then $\Phi_A F$ is
multilinear and
\[
                \pr(\Phi_A F)\ll_{p,s}\pr(F).
\]
\end{lem}
\begin{proof}
In the expansion at $x+x'$ all mixed choices form orbits of size $p$
with equal values, so the contraction is additive, hence linear over
$\F$. Choose an ordinary slot $u$ outside $A$ and write each of the
$r=\pr(F)$ partition products with its first side avoiding $u$.
After repetition these first sides are polynomials $Q_1,\ldots,Q_r$
of total degree at most $s$, all zero at the origin. The polynomial
\[
                 \prod_{i=1}^r (1-Q_i^{p-1})
\]
is the indicator of their common zero set, has degree at most
$sr(p-1)$ and is nonzero at the origin. Its support has density at
least $p^{-sr(p-1)}$. Indeed reduce the exponents of each variable
using $t^p=t$ without increasing total degree. A nonzero reduced
polynomial of degree $D$ has support density at least $p^{-D}$ by
induction on the variables. In a variable of positive degree $j<p$
its leading coefficient has degree at most $D-j$, and whenever that
coefficient is nonzero the conditional support density is at least
$1/p$. Constants start the induction.

On the common zero set the contraction onto $u$ is zero. Averaging
over $u$ shows that the bias of $\Phi_A F$ is at least the displayed
density. Now apply \cite{CY} in arity $s-p+1\ge2$.
\end{proof}

\begin{prop}[Lifting a compressed form]\label{prop:lift-all-compression}
Let $d>p$ and $S$ be a symmetric $d$-linear form. Suppose
$\pr(\Phi S-C)\le r$, where $\Phi$ repeats the first direction $p$
times and $C$ is nonclassical symmetric of order $d-p+1$. Then there
is a nonclassical symmetric $S'$ of order $d$ with $\Phi S'=C$ and
$\pr(S-S')\ll_{p,d}r$.
\end{prop}
\begin{proof}
First lift $C$ without a rank bound. On any multiset of $d$ basis
vectors with a label occurring $p$ or more times, replace $p$ such
copies by one and assign the resulting entry of $C$. If two
different labels $u,v$ are eligible, the two entries to compare
are $C(u,v^{[p]},\vec z)$ and $C(u^{[p]},v,\vec z)$, which are
equal by nonclassical symmetry. Assign zero on the remaining
multisets and extend by multilinearity to a symmetric tensor $S_0$.
Then $\Phi S_0=C$ by Lemma~\ref{lem:compress-lipschitz} and
agreement on basis vectors. In particular $S_0$ is itself
nonclassical symmetric, since the extra identity for $S_0$ is
symmetry of its compression in the compressed and an ordinary
slot. It suffices to correct $F=S-S_0$ to a symmetric tensor
of zero compression.

Put $a=\lfloor d/p\rfloor$ and let $D_k(F)$, for $1\le k\le a$,
denote evaluation on $k$ separate blocks of $p$ repeated directions
and $d-pk$ ordinary slots. It is symmetric separately in each group.
All $D_k(F)$ have partition rank $O_{p,d}(r)$ by successive use of
Lemma~\ref{lem:compress-lipschitz}, starting from $D_1(F)=\Phi F$.
Every such contraction has at least two slots.

Choose a basis of $V$ and let $c\colon V^p\to V$ multiply coordinates
in that basis. It is symmetric multilinear and $c(x,\ldots,x)=x$.
For a tensor $D$ with the symmetries of $D_k(F)$ define
\[
 L_k(D)(h)=
 \sum_{\mathcal P}
 D\big((c(h_I))_{I\in\mathcal P}\,;\,
                  (h_i)_{i\notin\bigcup\mathcal P}\big),
\]
where the sum is over unordered collections of $k$ disjoint
$p$-subsets of $[d]$. This is symmetric of order $d$, with partition
rank at most $O_{p,d}(\pr(D))$. In each summand, substituting the
multilinear maps into the slots of a partition product expands its two
supports to disjoint nonempty complementary sets.

If $D$ vanishes whenever $p$ ordinary slots coincide, then
\[
                         D_k(L_k(D))=D .
\]
Indeed rotate the $k$ repeated blocks independently. They generate
a $p$-group, so a nontrivial orbit has size divisible by $p$. The
summands have constant value on each orbit. In a fixed collection,
any chosen $p$-set meeting a repeated block must coincide with
it. Otherwise this set has a nonempty proper intersection with
the block. Its $p$ distinct translates under that rotation would
all belong to the collection and share a slot outside the block,
contradicting disjointness. An unused repeated block gives zero
by the hypothesis on $D$. The sole possible contribution comes
from the collection of the repeated blocks themselves. Its
coefficient is one because the collection is unordered, and
$c(x,\ldots,x)=x$ gives the claimed value.

Now work down from $k=a$ to $1$, replacing $F$ at each stage by
$F-L_k(D_k(F))$. The vanishing condition is vacuous initially and
subsequently follows from $D_{k+1}(F)=0$. The step kills $D_k(F)$
and therefore every higher contraction as well. The rank bounds on
the lower contractions persist by Lemma~\ref{lem:compress-lipschitz}
applied successively to the correction, whose rank is $O_{p,d}(r)$.
After these boundedly many steps, add $S_0$ back. The resulting $S'$
has compression $C$, hence satisfies the required additional symmetry
and integrates by \cite[Proposition~3.5]{T}.
\end{proof}

\subsection{Recovering the compressed tensor from a cube test}
\label{sec:analytic-compression}

The descent works with one group of $p$ directions at a
time. It keeps an ordinary first derivative in the common shift of
those directions. This derivative records exactly the lower-order
slices for which the original correlation gives useful information.

\begin{prop}[Analytic compression]\label{prop:analytic-compression}
Fix $d>p$ and put $q=d-p$. Assume the polynomial inverse theorems
for $U^k$ over $\F$ for $2\le k\le d$. Assume also that a symmetric
$(q+1)$-linear form passing the cube test with correlation $\rho>0$
is within partition rank $O_{p,d}(1+\log_p(1/\rho))$ of a
nonclassical symmetric form. Let $S$ be symmetric of order $d$ and
$\test_d(f,S)\ge\eta>0$, where $|f|\le1$. Then $\Phi S$ is within
partition rank $O_{p,d}(L)$ of a nonclassical symmetric form, where
$L=1+\log_p(1/\eta)$.
\end{prop}
\begin{proof}
For $h=(h_1,\ldots,h_p)$ set
\[
 G(h)=\test_q(\Delta_{h_1}\cdots\Delta_{h_p} f,S(h,\cdot)).
\]
Since $q\ge1$, averaging the base and the last increment gives a
squared Fourier coefficient, so $G\ge0$. Its mean is at least $\eta$.
For each $i$, averaging $G$ over $h_i$ gives
\[
 \test_{q+1}\left(\Delta_{h_{\ne i}} f,S(h_{\ne i},\cdot)\right),
\]
where $\Delta_{h_{\ne i}}$ denotes successive differences in the
other $p-1$ directions. Retain only tuples
where all $p$ of these tests are at least $\eta/(2p)$. Each discarded
event costs at most $\eta/(2p)$ in the mean of $G$, so at least
$\eta/2$ remains.

Write $h_i=x+a_i$ with $a_1=0$. This is an invertible change of
variables. Expand the test in the remaining $q$ directions. By
the triangle inequality we can fix the offsets and base point
$b$ while retaining an absolute average at least $\eta/2$.
The restriction to retained tuples is now $x\in X$ for a set
$X\subseteq V$. Write $\vec y=(y_1,\ldots,y_q)$ and
$z=\sum_i y_i$. A vertex containing all $y_i$ and the directions
indexed by $I\subseteq [p]$ has argument
$b+\sum_{i\in I}a_i+z+|I|x$. Group these factors, with their
conjugations, according to $t=|I|\bmod p$. Every other vertex
omits a $y_i$ and can be assigned to one such missing coordinate.
This gives the average
\begin{equation}\label{eq:compression-average}
 \E_{x,\vec y} \mathbf1_X(x)e_p(-P(x,\vec y))
       \prod_{t\in\F}g_t(z+tx)\prod_{i=1}^q W_i(x,\vec y_{\ne i}),
\end{equation}
with all functions bounded by one and
\[
 P(x,\vec y)=S(x+a_1,\ldots,x+a_p,\vec y).
\]
For the term with $p$ copies of $x$, use its linear expression
$B(x,\vec y)=\Phi S(x,\vec y)$ from
Lemma~\ref{lem:compress-lipschitz}. Leave all other terms in their
multilinear expansions. This specifies a polynomial representative
$P_{\rm in}$ of the same function, of degree at most $p-1$ in $x$
and multilinear in $\vec y$. All formal derivatives below are
taken on this representative and the particular polynomials
constructed from it. In particular the coefficient of $t$ in
$P_{\rm in}(x_0+tv,\vec y)$ satisfies
\begin{equation}\label{eq:compression-derivative}
 d_x P_{\rm in}(x_0,\vec y)[v]
    = B(v,\vec y)+\sum_{i=1}^p S((x_0+a_j)_{j\ne i},v,\vec y).
\end{equation}
Indeed the omitted formal derivative of $S(x^{[p]},\vec y)$ is zero
by symmetry and characteristic $p$. Its replacement contributes $B$.

\paragraph{Replacing the full vertices.}
For any $t_0$ the modulus of \eqref{eq:compression-average} is at
most $\|g_{t_0}\|_{U^d}$. First apply Cauchy--Schwarz $q$ times,
duplicating $y_i$ at step $i$ to remove $W_i$. Include the indicator
in $W_1$ for this estimate. With independent differences
$\vec b=(b_1,\ldots,b_q)$, the result bounds the $2^q$-th power by
\[
 \E_{x,z,\vec b} e_p(-P(x,\vec b))
        \prod_{t\in\F} \Delta_{b_1}\cdots\Delta_{b_q}g_t(z+tx).
\]
Indeed the fully differenced $P$ is $P(x,\vec b)$ by
multilinearity and the initial sum $z$ of the $y_i$ is uniform
independently of $x,\vec b$. We use the following form of
Cauchy--Schwarz. For a subgroup $U$ of a finite abelian group,
if $|W|\le1$ and $W$ is invariant under translations by $U$, then
\[
 \big|\E_w W(w)H(w)\big|^2
 \le \E_w\big|\E_{u\in U}H(w+u)\big|^2
 = \E_w\E_{u\in U} H(w+u)\overline{H(w)} .
\]
Here $w$ is uniform on the entire group. Auxiliary variables may
be held fixed under the translations by giving them zero
increments.

For each $s\ne t_0$ take the translation subgroup
$(x,z)\mapsto (x+u,z-su)$. The factor indexed by $s$ and all
its earlier translates are invariant. On the distinguished
argument the increment $(t_0-s)u$ is uniform. Take one further
step with $W=1$ and translation
$(x,z)\mapsto(x+u,z+(1-t_0)u)$, giving increment $u$.
The phase depends only on $x,\vec b$ and now has $p$ differences
in $x$, hence disappears by its degree bound. The surviving
$d=q+p$ increments are independent and uniform. The final average
is $\|g_{t_0}\|_{U^d}^{2^d}$, as required.

If the modulus is $\rho$, let $F$ be the conditional average of all
factors except $g_{t_0}$ given $z+t_0x$. Using $\overline F$ in its
place gives an average $\E |F|^2\ge\rho^2$. Thus
$\|F\|_{U^d}\ge\rho^2$. Applying inversion to $F$ gives a
polynomial $Q_{t_0}$ of degree at most $d-1$ with
$|\E_w F(w)e(Q_{t_0}(w))|\gg_{p,d}\rho^{O_{p,d}(1)}$,
where we have negated the polynomial if necessary. Replace
$g_{t_0}$ by this phase and continue through all $t_0$. In
these replacements $P$ and $X$ stay unchanged. Each operation
of the form $\rho\mapsto c\rho^C$ increases the negative base-$p$
logarithm to at most $C\log_p(1/\rho)+\log_p(1/c)$. Only
boundedly many such operations and losses $p^{-O_{p,d}(L)}$
occur. We retain an absolute average at least $p^{-O_{p,d}(L)}$
throughout.

\paragraph{Top terms at one stage.}
Suppose $1\le j\le p-1$, $P$ is multilinear in $\vec y$,
$\deg_x P\le j$ and
$\deg Q_t\le k=q+j$ for all $t$. This holds initially for $j=p-1$.
Write $P_j(x,\vec y)=A(x^{[j]},\vec y)$ for the homogeneous degree
$j$ part in $x$, using polarization with $j!$ invertible. The tensor
$A$ is symmetric in its first $j$ slots. Apply just the first $q$
Cauchy--Schwarz steps above. We get bias at least $p^{-O_{p,d}(L)}$
for the circle-valued polynomial
\[
 H(x,z,\vec b)=\sum_{t\in\F}
       D_{b_1}\cdots D_{b_q}Q_t(z+tx)-P(x,\vec b)/p
\]
of total degree at most $k$ in $(x,z,\vec b)$. Indeed the
differences of each $Q_t$ expand into a sum of pullbacks by linear
maps, and $P$ has total degree at most $q+j$. Writing
$\omega=|\E e(H)|$, we have
\[
 b(\mathrm d^kH)=\|e(H)\|_{U^k}^{2^k}\ge\omega^{2^k}.
\]
The inequality follows by repeated Cauchy--Schwarz. Thus the
$k$th derivative has partition rank $O_{p,d}(L)$ by
\cite{CY}, since $k\ge2$. Restrict one increment to each of
the $q$ separate $b_i$ coordinates, $s$ to the $x$ coordinate
and $j-s$ to $z$.
The restrictions are
\[
 \sum_{t\in\F} t^s\,\mathrm d^k Q_t
                         -\mathbf1_{s=j}\,j!A,\qquad 0\le s\le j,
\]
with the arguments ordered accordingly. Indeed a difference in the
$b_i$ coordinate replaces $D_{b_i}$ by a translated difference in
its new increment, after which the other differences give the top
derivative. We take $t^0=1$ also for $t=0$. Restriction of
separate slots cannot increase partition rank, so all displayed
forms have rank $O_{p,d}(L)$.

Write $|t|\in\{0,\ldots,p-1\}$ for an integer representative and set
\[
 R_s=\sum_t \binom{|t|}{s} Q_t,\qquad 0\le s\le j .
\]
The leading term of the binomial polynomial in $\F$ is $t^s/s!$.
Thus
\begin{equation}\label{eq:compression-top-rank}
 \pr(\mathrm d^k R_s)\ll_{p,d} L\quad(s<j),
 \qquad \pr(A-\mathrm d^k R_j)\ll_{p,d} L .
\end{equation}
For $j=1$ this says directly that $d_xP(x_0,\cdot)$ has the desired
approximation by a nonclassical symmetric tensor, for every $x_0$.

\paragraph{Lowering $j$ while keeping a first derivative.}
Suppose $j\ge2$. We will obtain a new average of the same form with
$j$ replaced by $j-1$, $X$ replaced by a nonempty subset $X'$, and a
nonclassical symmetric tensor $N_{x_0}$ for each $x_0\in X'$ such that
\[
  \pr\big(d_xP(x_0,\cdot)-d_xP'(x_0,\cdot)-N_{x_0}\big)
                         \ll_{p,d} L\qquad(x_0\in X').
\]
Here and below $d_xP(x_0,\cdot)$ denotes the tensor in the variable
$v$ and the $q$ distinct $y_i$.

Modulo phases omitting some $y_i$, we may replace $Q_t(z+tx)$ by
$D_{y_1}\cdots D_{y_q}Q_t(tx)$. Write $D_{\vec y}$ for these
successive differences. On circle-valued functions use the
integer operator identity $\tau_x^{|t|}=(1+D_x)^{|t|}$, where
$\tau_x$ denotes translation by $x$. Since the $R_s$ use
integer binomial coefficients, this gives exactly
\[
 \sum_t D_{\vec y}Q_t(tx)
             =\sum_{s=0}^j D_x^sD_{\vec y}R_s(0).
\]
The terms of higher order vanish by the degree bound. The last term
is $\mathrm d^k R_j(x^{[j]},\vec y)/p$. Absorb it by replacing $P$
by $P-\mathrm d^k R_j(x^{[j]},\vec y)$. The corresponding change
in its first derivative at a point is a contraction of
$\mathrm d^k R_j$ multiplied by $j$. This is nonclassical symmetric,
since all defining identities persist on freezing slots.
This contraction is the summand $N_{x_0}$ in the displayed
first-derivative estimate.

For $s<j$, expand $D_x^s D_{\vec y}R_s(0)$ back into vertex phases.
Each full vertex is an integer multiple of $R_s(z+tx)$ with a
bounded integer coefficient. Every such polynomial $Q$ has top
rank $O_{p,d}(L)$ by \eqref{eq:compression-top-rank}. Hence
$\|e(Q)\|_{U^k}\ge p^{-O_{p,d}(L)}$, using the elementary bound
$b(T)\ge p^{-\pr(T)}$ for multilinear tensors. To see this bound,
orient the cuts with the last slot on the second side. The event
that all first factors vanish has probability at least
$p^{-\pr(T)}$, by successively revealing the variables and imposing
each equation at its last variable. Each step imposes homogeneous
linear conditions in the current variable, at cost at most one factor $p$ per equation.

Polynomial inversion at $U^k$ therefore gives a polynomial $Q_0$ of
degree at most $k-1$ with
$\beta=\E e(Q-Q_0)$ of modulus at least $p^{-O_{p,d}(L)}$. Use
\[
 e(Q(w))=\overline\beta^{-1}\E_a
               e\big(Q(w)-Q(w+a)+Q_0(w+a)\big).
\]
For each occurrence of such a phase choose the translate by
averaging, losing at most a factor $|\beta|^{-1}$. Its new
polynomial is $-D_a Q(w)+Q_0(w+a)$ of degree at most $k-1$.
Combine factors on each full vertex, using the zero polynomial
on any unused vertex. These replacements preserve $P$ and $X$.

The degree-$j$ part of the current $P$ is
$E(x^{[j]},\vec y)$ with $E=A-\mathrm d^k R_j$ of rank
$O_{p,d}(L)$. Choose a partition decomposition of $E$ before
identifying the first $j$ arguments with $x$. For a product
whose two sides both meet the $y$ slots, expand the exponential
using the Fourier identity of Lemma~\ref{strip}. Each summand
is a scalar times a product of two phases. Each of these two
phases omits a $y_i$ and can be absorbed into a corresponding
weight. Over all such cuts the total absolute coefficient mass
is at most $p^{O_{p,d}(L)}$, so some choice of terms incurs
only that loss. At any $x_0$ the derivative of each removed
product has rank at most two by the product rule, since both
sides retain a $y$ slot.

Orient each remaining cut as $U(x)W(x,\vec y)$, with $U$
homogeneous of positive degree in $x$. Partition $X$ by the
joint values of all these $U(x)$. There are at most
$p^{O_{p,d}(L)}$ cells. Keep a cell $X'$ retaining the
required absolute average with its indicator and replace each
$U(x)$ by its constant value $c$ there. Each term $cW$ has
degree at most $j-1$ in $x$. For $x_0\in X'$ the derivative
of $(U-c)W$ is $dU(x_0)[v]W(x_0,\vec y)$, of partition rank
at most one since $q\ge1$. The resulting polynomial $P'$ is
multilinear in $\vec y$ and has $x$-degree at most $j-1$.
Summing the derivative estimates proves the claimed comparison
at every point of $X'$.

\paragraph{Conclusion.}
At $j=1$ choose any $x_0$ in the final nonempty cell. The terminal
bound in \eqref{eq:compression-top-rank}, and the derivative
comparisons at the same point through all earlier stages, show that
$d_x P_{\rm in}(x_0,\cdot)$ differs by rank $O_{p,d}(L)$ from a
nonclassical symmetric tensor. Every summand in the sum on the right
of \eqref{eq:compression-derivative} also has this approximation by
the initial restriction on $X$ and the lower-order symmetry
hypothesis. Subtract these approximations. Nonclassical symmetric
tensors form a vector space, so the conclusion follows for $B$.
\end{proof}

\begin{cor}[Symmetric cube tests]\label{cor:strong-compression}
Assume the polynomial inverse theorems at all orders $2\le k\le d$.
If $|f|\le1$ and a symmetric $d$-linear form $S$ satisfies
$\test_d(f,S)\ge\eta>0$, then some nonclassical symmetric form $S'$
satisfies
\[
              \pr(S-S')\ll_{p,d}1+\log_p(1/\eta).
\]
\end{cor}
\begin{proof}
Induct on $d$. For $d\le p$ take $S'=S$. For $d>p$ the induction
hypothesis in arity $d-p+1$ supplies the lower-order symmetry input
of Proposition~\ref{prop:analytic-compression}. Apply that proposition,
followed by Proposition~\ref{prop:lift-all-compression}.
\end{proof}

\section{The binary rectangle test}
\label{sec:central}

Throughout this section $p=2$ and $V=\mathbb F_2^n$.
The symmetric $k$-linear form $A$ of \eqref{eq:shuffle} need
not vanish on repeated arguments. We use the same function
across many offsets to obtain a rectangle identity. An abelian
group of exponent dividing four detects the diagonal term in
that identity.

\subsection{A diagonal test allowing common full factors}
The following variant of the diagonal argument allows a list of
exceptional forms on either entire half. No regularization input is
needed in this lemma.

\begin{lem}[Extraction on two equal halves]\label{lem:halfextract}
Let $v,w$ be two ordered $m$-tuples, $m\ge1$. Let
$F=(F_0,\ldots,F_{t-1})$ be a list of $m$-linear forms on one tuple,
and $H$ a symmetric $t\times t$ binary matrix with diagonal $d$.
Let $B_1,\ldots,B_b$ be another list of $m$-linear forms.
Suppose
\[
                  F(v)^{\mathsf T}H F(w)=0
\]
whenever all $B_i$ vanish on both tuples and a list of $u$ additional
multilinear equations holds. Each additional equation is the vanishing
of a form on a nonempty set of slots meeting each half in strictly
fewer than $m$ slots. Then there is a $B\in\langle B_1,\ldots,B_b\rangle$
such that
\[
                    a(d\cdot F+B)\le 2^m(3(b+u)+t+2).
\]
For $m=1$ the conclusion is $d\cdot F+B=0$.
\end{lem}
\begin{proof}
When $m=1$ there are no additional equations. Setting $w=v$
gives $d\cdot F=0$ on the common kernel of the $B_i$, because
off-diagonal terms in $F(v)^{\mathsf T} H F(v)$ cancel.
The annihilator of this kernel is the span of the $B_i$.
This proves the unary case, using $a(0)=0$ and $a(G)=+\infty$
for a nonzero linear form $G$. Assume $m\ge2$.

Call a tuple valid if it obeys the $B_i$ equations and all equations
confined to a single tuple, imposing on it the conditions from both
halves. Let $Z$ be its indicator and let $N=b+u$. Any list of $N$
such homogeneous multilinear equations on nonempty supports holds with
probability at least $2^{-N}$. Reveal the slots in order and impose
each equation at its last slot, where it is homogeneous linear.

If $Z'$ imposes at most $u$ proper-support conditions and all the $B_i$
conditions on one tuple, then for any full form $G$,
\begin{equation}\label{eq:half-weight}
 0\le \E Z'(-1)^G\le
 \max_{B\in\langle B_i\rangle} b(G+B)^{1/2^m}.
\end{equation}
For fixed first $m-1$ slots the permitted last arguments
either form a linear subspace or there are none. The character
average on a subspace is zero or one, giving the lower bound.
For the upper bound expand the indicators of $B_i=0$ as
$(1+(-1)^{B_i})/2$, at total absolute coefficient mass one.
For each resulting $G+B$, apply Cauchy--Schwarz once in the
complement of each coordinate to remove all proper factors.
The alternating sum of $G+B$ over the box equals $G+B$
on independent differences. This gives the claimed exponent
$1/2^m$. The analytic rank modulo the span means the minimum
of $a(G+B)$ over the displayed choices of $B$.

Fix a prefix $v'=(v_1,\ldots,v_{m-1})$ satisfying all validity
conditions which omit $v_m$. Its valid completions form a subspace
in the final slot of density at least $2^{-N}$. Their $F$ values form
a linear space $U\le\mathbb F_2^t$. For any $y=F(v)\in U$ the
conditions on $w$ after fixing $v$ have density at least $2^{-N}$,
since every mixed equation retains a nonempty proper set of $w$ slots.
The hypothesis makes $(Hy)\cdot F(w)$ zero there, so
\eqref{eq:half-weight} bounds its analytic rank modulo
$\langle B_i\rangle$ by $2^m N$.

We may choose the prefix so that also every $y\in U^\perp$ has
$y\cdot F$ of analytic rank modulo $\langle B_i\rangle$ at most
$R=2^m(2N+t+2)$. Indeed fix a $y$ violating that bound.
The conditional average of $Z(v)(-1)^{y\cdot F(v)}$ over $v_m$
is always nonnegative, and at the prefixes in question with
$y\in U^\perp$ it is at least $2^{-N}$. By \eqref{eq:half-weight}
those prefixes have probability at most $2^{N-R/2^m}$.
The union over all $y$ has probability less than $2^{-N}$, while
the acceptable prefixes before this exclusion have probability at
least $2^{-N}$.

For $z\in U\cap(HU)^\perp$ we have
$d\cdot z=z^{\mathsf T}Hz=0$. Thus $d\in HU+U^\perp$.
Write $d=Hy+y'$ with $y\in U$ and $y'\in U^\perp$.
Use the two preceding estimates with their respective corrections
in the span of the $B_i$. Taking the sum of those corrections as
$B$, subadditivity of analytic rank \cite{Lov} gives
$a(d\cdot F+B)\le 2^m N+R=2^m(3N+t+2)$.
\end{proof}

\subsection{The rectangle argument}
\begin{lem}[Removing a diagonal]\label{lem:carry}
Let $W_j$ denote the space of $j$-linear forms on $V$, $j\ge2$.
Let $B\colon V\times V\to W_j$ be symmetric bilinear and
$h\mapsto q_h$ a table in $W_j$ on $E\subseteq V$. Suppose
$r\ge1$ and at least $2^{-r}|V|^3$ triples $(h,s,u)$ have
$h,h+s,h+u,h+s+u\in E$ and
\[
 \pr\big(q_h+q_{h+s}+q_{h+u}+q_{h+s+u}+B(s,u)\big)\le r .
\]
Then $L(v)=B(v,v)$, viewed as a $(j+1)$-linear form, satisfies
$a(L)\le71+46r$. In particular $\pr(L)\ll_j r$.
\end{lem}
\begin{proof}
Symmetry gives $L(v+w)=L(v)+L(w)$, hence linearity over
$\mathbb F_2$. Write $N=|V|$ and $\alpha=2^{-2r-1}$.
Freeze the first $j-1$ physical slots at $z\in V^{j-1}$,
writing $q_{h,z}, B_z(s,u),L_z(v)\in V^*$ for the resulting
functionals. For each of the given triples, the probability
that its error becomes the zero functional is the bias of
that error, hence at least $2^{-r}$. The expected number of
exact rectangles is therefore at least $2\alpha N^3$, and
at least an $\alpha$ fraction of $z$ give at least $\alpha N^3$
exact rectangles, since the count never exceeds $N^3$.

\paragraph{The graph in an abelian extension.}
Fix such a $z$. Give $V\times V^*$ the addition law
\[
 (a,v)+(b,w)=(a+b,v+w+B_z(a,b)).
\]
Bilinearity gives associativity, since
$B_z(a,b)+B_z(a+b,c)=B_z(b,c)+B_z(a,b+c)$.
Symmetry gives commutativity. The identity is $(0,0)$, the
inverse of $(a,v)$ is $(a,v+L_z(a))$, and $2(a,v)=(0,L_z(a))$.
Thus the group has exponent dividing four. Let
$\gamma(h)=(h,q_{h,z})$ for $h\in E$ and let $\Gamma=\gamma(E)$.
Then
\[
 \gamma(h)+\gamma(h+s+u)=\gamma(h+s)+\gamma(h+u)
\]
holds exactly when the contracted error is zero. Indeed the
two bilinear terms in the group law sum to $B_z(s,u)$.
The ordered quadruple determines $(h,s,u)$ by its first
coordinates. Writing $m=|\Gamma|$, we have
\[
 \alpha N^3\le
 \#\{(a,b,c,d)\in\Gamma^4:a+b=c+d\}\le m^3,
 \qquad \alpha N\le m\le N .
\]

\paragraph{Popular differences.}
We give the short counting argument in this group, following
the method of Gowers \cite[Proposition~7.3]{BSG}.
For a group element $v$ put
$m_v=\#\{(x,y)\in\Gamma^2:x-y=v\}$. We have
$\sum_v m_v=m^2$ and $\sum_v m_v^2\ge\alpha m^3$ by
rearranging the preceding quadruples. Let
$D=\{v:m_v\ge\alpha m/2\}$. Then
\[
 |D|\le 2m/\alpha,\qquad
 \sum_{v\in D}m_v\ge\alpha m^2/2.
\]
Indeed the differences outside $D$ contribute at most
$\alpha m^3/2$ to the sum of squares, and $m_v\le m$.

Join $x$ in a left copy of $\Gamma$ to $y$ in a right copy
when $x-y\in D$. Choose a uniform right vertex and let $S$
be its set of neighbors. Put $\beta=\alpha^2/128$. Call an
ordered pair of left vertices bad if it has fewer than
$\beta m$ common neighbors. If $b_S$ counts the bad pairs in
$S^2$, then
\[
 \E b_S\le\beta m^2,\qquad
 \E|S|^2\ge(\E|S|)^2\ge\alpha^2m^2/4 .
\]
The first bound follows by summing the probability that the
chosen vertex is a common neighbor of a bad pair. Choose $S$
with $|S|^2-16b_S\ge\alpha^2m^2/8$. Discard from $S$ every
vertex with more than $|S|/4$ bad partners in $S$, obtaining
a set $A$ of size at least $3|S|/4\ge\alpha m/4$.

For each pair $x,x'\in A$ there are at least $|S|/2$ choices
of $w\in S$ good for both. Each gives at least $(\beta m)^2$
choices of right vertices $a,b$ in a walk $x,a,w,b,x'$.
For each element of $A-A$ fix one pair $x,x'$ representing it.
The tuple
\[
             (x-a,\ w-a,\ w-b,\ x'-b)\in D^4
\]
determines $x-x'$ by alternating summation. With the endpoints
fixed, the tuple determines the entire walk. Using
$|S|\ge\alpha m/4$ we obtain
\[
 |A-A|\,2^{-17}\alpha^5m^3
 \le |A-A|\,(|S|/2)(\beta m)^2
 \le |D|^4,\qquad
 |A-A|\le 2^{21}\alpha^{-9}m.
\]

\paragraph{Counting doubles.}
Choose a nonempty $X\subseteq A$ minimizing
$K=|X-A|/|X|$. Taking $A$ as a competitor gives
$K\le 2^{23}\alpha^{-10}$. We use the minimal-growth
argument of Petridis \cite[Proposition~2.1]{Petridis}.
For any finite set $C$, insert the translates $X+c$ in
some order over $c\in C$. At the current step let
$Y\subseteq X$ consist of those $x$ for which $x+c$ was
not already present. For every $x\in X\setminus Y$,
$x+c-A$ is already covered by the previous translates
of $X-A$. Thus the contribution to $X-A+C$ is at most
\[
 |X-A|-|(X\setminus Y)-A|
 \le K|X|-K|X\setminus Y|=K|Y|,
\]
where the bound also holds when $X\setminus Y$ is empty.
Summation gives $|X-A+C|\le K|X+C|$. Set $C=-A$ to get
$|X-A-A|\le K^2|X|$.

The projection $\pi$ onto $V$ is injective on the graph
$\Gamma$ and kills all doubles. Consequently the map
\[
 X\times\{2a:a\in A\}\longrightarrow X-A-A,\qquad
                    (x,d)\longmapsto x-d
\]
is injective, since the projection first recovers $x$.
As $2a=(0,L_z(\pi a))$, this proves $|L_z(\pi A)|\le K^2$.
On the other hand $|\pi A|=|A|\ge\alpha^2 N/4$ and each
nonempty fiber of $L_z$ has size $N2^{-\rk L_z}$. Hence
\[
 2^{\rk L_z}\le 4\alpha^{-2}K^2\le 2^{48}\alpha^{-22}.
\]
For at least an $\alpha$ fraction of $z$ this bound holds.
Therefore
\[
 b(L)=\E_z2^{-\rk L_z}\ge2^{-48}\alpha^{23},
 \qquad a(L)\le48+23(2r+1)=71+46r.
\]
The rank claim follows from \cite{CY} at order $j+1$.
\end{proof}

\begin{thm}[Detection of the shuffle defect]\label{thm:general-shuffle}
Let $d=2k$ with $k\ge2$ and put $j=d-2$. Let $A$ be a
symmetric $k$-linear form on $V$ over $\mathbb F_2$. Let $T$
be a $d$-linear form satisfying \eqref{eq:shuffle} for this
$A$, symmetric in the last $d-1$ slots. Suppose
$\test_d(f,T)\ge\eta>0$ and $|f|\le1$. Assume the following
inputs in characteristic two.
\begin{itemize}
\item Polynomial inversion for $U^{d-1}$.
\item For every $(d-1)$-linear form $M$ and $|g|\le1$, if
$\test_{d-1}(g,M)\ge\rho>0$, then $M$ is within partition rank
$O_d(1+\log_2(1/\rho))$ of a nonclassical symmetric form.
\item Affine fitting as in Proposition~\ref{hex:fit} for
arbitrary tables of $j$-linear forms.
\end{itemize}
Then $\pr(A)\ll_d 1+\log_2(1/\eta)$.
\end{thm}

\begin{proof}
Put $R=1+\log_2(1/\eta)$. All rank costs and negative binary
logarithms of retained densities and correlations will be $O_d(R)$.
We use Proposition~\ref{hex:fit} with at least $2^{-r}|V|^3$
additive quadruples of rank error at most $r$, for $r\ge1$.
It gives rank error $O_d(r)$ on a set of ambient density
$2^{-O_d(r)}$.

\paragraph{Making the ordinary slots alternating.}
Refer to slots $2,\ldots,d$ as ordinary. Choose the last
two ordinary slots. For $z=(z_1,\ldots,z_j)$, define
\[
 C(z,x)=T(z,x,x),\qquad T_c(z,x)=T(z,x,c).
\]
Here $z_1$ occupies the distinguished first slot. The form $C$
is multilinear by Lemma~\ref{lem:compress-lipschitz}. For
$h,h'\in V$ the residual test
\[
  \test_j\big(\Delta_h\Delta_{h'} f,T(\cdot,h,h')\big)
\]
is nonnegative and has mean at least $\eta$. Its marginals
are $\test_{d-1}(\Delta_h f,T_h)$ and
$\test_{d-1}(\Delta_{h'} f,T_{h'})$ by symmetry of the last
two slots. Keep pairs for which both marginals are at least
$\eta/4$. Each discarded event costs at most $\eta/4$ in
the mean of the residual test.

Write $h=x,h'=x+c$ and fix $c$ and the base point $b$ so
that the absolute average over $z,x$ remains at least
$\eta/2$. The indicator of retained pairs depends only on $x$.
The twist is now $C+T_c$. For any retained pair,
$T_c=T_h+T_{h'}$. Apply the lower cube estimate to each
summand to obtain a nonclassical symmetric $S_c$ with
$\pr(T_c-S_c)=O_d(R)$.

We detail the full vertex of this weighted test. Write
$w=x+\sum_{i=1}^j z_i$. Vertices using all the $z_i$ and
exactly one of $h,h'$ contribute
\[
              G(w)=\overline{f(b+w)f(b+w+c)} .
\]
Each has one missing direction in the original cube, hence
the conjugation. Vertices containing neither or both of $h,h'$
miss $x$ since $h+h'=c$. Every remaining vertex misses some
$z_i$, and the indicator of retained pairs may be assigned
to a weight missing $z_1$. Choose a primitive $Q$ with
$\mathrm d^{d-1}Q=S_c$ by \cite[Proposition~3.5]{T}.
In the weighted version of Lemma~\ref{strip}, remove $S_c$
by replacing $G$ with $G e(-Q)$ and adjusting the proper
weights. Then strip the residual rank error $T_c-S_c$.
This yields
\[
 \test_{d-1}(G e(-Q),C)
 \ \ge\ \big(2^{-\pr(T_c-S_c)}\eta/2\big)^{2^{d-1}}
 \ \ge\ 2^{-O_d(R)} .
\]
The lower cube estimate now gives a nonclassical symmetric
$C_0$ with $\pr(C-C_0)=O_d(R)$.

By the basis construction of
Proposition~\ref{prop:lift-all-compression} choose a nonclassical
symmetric $U$ of order $d$ with $\Phi U=C_0$, reordering
arguments as necessary. Set $T_0=T+U$. Its exchange defect
is unchanged and its ordinary compression has rank $O_d(R)$.
Apply the descending correction in that proposition to the
ordinary slots alone. More precisely, take
$a=\lfloor(d-1)/2\rfloor$ and use only pairs in slots
$2,\ldots,d$ when forming $D_i$ and $L_i$. The first slot
is present in each contraction, so the arity stays at least
two. The orbit cancellation uses only ordinary permutations.
We thus obtain $D$ of rank $O_d(R)$, symmetric in the ordinary
slots, such that $T_1=T_0+D$ is alternating there.
For $\mathrm d^d P=U$ put $f_1=f e(-P)$. Since $-U=U$,
$\test_d(f_1,T_0)=\test_d(f,T)$. Applying
Lemma~\ref{strip} gives $\test_d(f_1,T_1)\ge2^{-O_d(R)}$.
We will use the exchange identity for $T_0$. The correction
$D$ need not preserve that identity.

\paragraph{Rows and rectangles.}
Write the slots as $s,u,z_1,\ldots,z_j$, now placing $s$ in
the distinguished slot. Fix a decomposition of $D$ at the
indicated cost. For each product with a singleton side $s$
or $u$, impose the corresponding linear equation on a common
subspace $V_0\le V$, of codimension $O_d(R)$. For $s,u\in V_0$
these products vanish. Every remaining cut either splits the
$z$ slots or separates all of them from $s,u$. In the latter
case the product is a scalar in $s,u$ times a fixed $j$-linear
form in $z$. Their span $N$ has dimension $O_d(R)$.

Choose a basis $e_1,\ldots,e_n$ of $V$. For $x=\sum_i x_i e_i$
define the binary polynomial
\[
 \theta_h(x)=\sum_{i_1<\cdots<i_{d-1}}
 T_1(h,e_{i_1},\ldots,e_{i_{d-1}})\,x_{i_1}\cdots x_{i_{d-1}}.
\]
It is linear in $h$. Its $(d-1)$st additive difference agrees
with $T_1(h,\cdot)$ on all basis tuples. For distinct labels
exactly the monomial with that set of indices contributes
once, and for repeated labels both values are zero. Thus
\[
 \E_h\|\Delta_h f_1\,(-1)^{\theta_h}\|_{U^{d-1}}^{2^{d-1}}
     = \test_d(f_1,T_1)\ge 2^{-O_d(R)} .
\]
Keep the $h$ for which the summand is at least half the
lower bound. Since every summand lies in $[0,1]$, this gives
a set $E$ of ambient density at least $2^{-O_d(R)}$. Apply
inversion for $U^{d-1}$ on each retained row to get a
circle-valued polynomial $Q_h$ of degree at most $d-2$.
By changing its constant, make each row correlation real
and nonnegative. We have
\[
 \E_{x,h}\mathbf1_E(h)\Delta_h f_1(x)(-1)^{\theta_h(x)}e(-Q_h(x))
                 \ge 2^{-O_k(R)} .
\]
Let $q_h/2$ be the $(d-2)$nd difference of $Q_h$, so $q_h$ is a
symmetric $(d-2)$-linear binary form.

\paragraph{The rectangle identity.}
Restrict $E$ to one coset of $V_0$ by pigeonholing, losing
at most $2^{\cod(V_0)}$. For independent uniform $x,y$ put
\[
 F(x,y)=\one_E(y-x)(-1)^{\theta_{y-x}(x)}e(-Q_{y-x}(x)),
\]
with $F=0$ when $y-x\notin E$. By two applications of
Cauchy--Schwarz,
\[
\begin{split}
 2^{-O_d(R)}
 &\le \big|\E_{x,y}\overline{f_1(x)}f_1(y)F(x,y)\big|^4\\
 &\le \E_{x,y,s,u}F(x,y)\overline{F(x,y+s)}
             \overline{F(x+u,y)}F(x+u,y+s).
\end{split}
\]
Set $h=y-x$. The four labels $h,h+s,h+u,h+s+u$ must all
lie in $E$. By linearity of $\theta$ in its subscript the
binary contribution to the exponent is
$\theta_s(x)+\theta_s(x+u)$. The circle-valued contribution
from the four $Q$ terms is
\[
 -Q_h(x)+Q_{h+s}(x)+Q_{h+u}(x+u)-Q_{h+s+u}(x+u).
\]
The combined phase has degree at most $j$ in $x$, with top
binary tensor
\[
 T_1(s,u,\cdot)+q_h+q_{h+s}+q_{h+u}+q_{h+s+u}.
\]
Indeed the first contribution is a derivative in direction
$u$ of $\theta_s$, and translations preserve the top
derivative of $Q$. The signs on the $Q$ terms disappear in
the binary top form.

For each admitted triple take the absolute value of its
inner phase average over $x$, assigning zero to the other
triples. The mean is at least $2^{-O_d(R)}$. Restrict to
triples where this value is at least half the lower bound.
Their number is at least $2^{-O_d(R)}|V|^3$. The $2^j$th
power of each such value is at most the bias of the displayed
tensor, by the $U^j$ inequality. As $j\ge2$, \cite{CY}
bounds its partition rank by $O_d(R)$.

All admitted rectangles have $s,u\in V_0$. Write $m=k-1$, $A_s(z_I)=A(s,z_I)$, and put
\[
 K(s,u)(z)=\sum_{\substack{I\subset[2m],\ |I|=m\\1\in I}}
                         A_s(z_I)A_u(z_{I^c}),
 \qquad B(s,u)=T_0(s,u,\cdot)+K(s,u).
\]
Exchanging $s,u$ in $K$ and relabeling $I$ by $I^c$ gives the
sum over the subsets omitting $1$. Thus $K(s,u)+K(u,s)$ is
exactly the right side of \eqref{eq:shuffle} and $B$ is
symmetric bilinear. The partition rank of $K(s,u)$ in $z$ is
at most $\binom{2m-1}{m-1}$. Write
$\delta q=q_h+q_{h+s}+q_{h+u}+q_{h+s+u}$ on a rectangle.
Since $T_1=T_0+D$, the preceding decomposition of $D$ gives
\[
 \pr(\delta q+B(s,u)+n_{h,s,u})=O_d(R)
 \qquad\text{for some }n_{h,s,u}\in N
\]
on each selected rectangle.

At most $3|V|^2$ triples have a repeated label, since a collision
requires $s=0$, $u=0$ or $s=u$. If these account for at least
half the selected triples, then $|V|\le 2^{O_d(R)}$. In this
case $\pr(A)\le\dim V=O_d(R)$ by expansion in one slot, using
$k\ge2$. Otherwise discard the repeated labels, retaining at
least $2^{-O_d(R)}|V|^3$ triples.

Choose independent uniform $\lambda_h\in N$ for $h\in E$.
On each retained rectangle $\delta\lambda$ is uniform on $N$,
since the four labels are distinct. Thus
$\delta\lambda=n_{h,s,u}$ with probability $|N|^{-1}$.
By linearity of expectation some assignment yields a table
$\widetilde q_h=q_h+\lambda_h$ with
$\pr(\delta\widetilde q+B(s,u))=O_d(R)$ on at least
$2^{-O_d(R)}|V|^3$ distinct-label rectangles. Choose $r\ge1$
of size $O_d(R)$ dominating both the rank bound and the negative
binary logarithm of this density. Lemma~\ref{lem:carry} then gives
$\pr(L)=O_d(R)$ for $L(v)=B(v,v)$.

\paragraph{Quadratic correction and affine fitting.}
The form $L(v)$ is symmetric in the $z$ variables because
$T_0$ is symmetric in the ordinary slots and $K(v,v)$ sums
over unordered complementary pairs exactly once. Let $c(s,u)$
be coordinatewise multiplication in the chosen basis and set
\[
 B_0(s,u)=B(s,u)+L(c(s,u)).
\]
This map is symmetric bilinear and $B_0(s,s)=0$. Fix a
partition decomposition of $L(v,z)$ at rank $O_d(R)$. Each
cut splitting $z$ retains rank at most one after substituting
$v=c(s,u)$ for fixed $s,u$. Each remaining cut has a
singleton $v$ side, so its other factor lies in a common
span $N'$ of dimension $O_d(R)$ on $z$. On the retained
rectangles the preceding averaging argument supplies a second
perturbation $\mu_h\in N'$. For $\widehat q_h=\widetilde q_h+\mu_h$
we have $\pr(\delta\widehat q+B_0(s,u))=O_d(R)$ on at least
$2^{-O_d(R)}|V|^3$ rectangles.

For $h=\sum_i h_i e_i$ take
\[
 P_h=\sum_{i<l}h_i h_l B_0(e_i,e_l).
\]
Expansion on a rectangle gives
\[
 \delta P=\sum_{i<l}(s_i u_l+s_l u_i)B_0(e_i,e_l)=B_0(s,u),
\]
since $B_0$ is alternating. The four labels form an additive
quadruple, and the order $(h,h+s+u,h+s,h+u)$ determines the
triple uniquely. Apply Proposition~\ref{hex:fit} to
$\widehat q_h+P_h$ in arity $j=2k-2\ge2$. Symmetry of these
rows is not required. The total perturbation
$\lambda_h+\mu_h$ lies in $N+N'$, which has size $2^{O_d(R)}$.
On the set where fitting succeeds, pigeonhole this perturbation
to one value and absorb that value in the affine constant.
We obtain an affine table $W_h$ defined on $V$ and a subset
$E'\subseteq E$ of ambient density at least $2^{-O_d(R)}$ with
\[
 D_h=q_h+P_h+W_h,\qquad \pr(D_h)=O_d(R)\quad(h\in E').
\]
In particular the $q_h$ appearing here are the original
symmetric forms.

\paragraph{A square modulo a common list.}
Let $g$ exchange the two consecutive halves of $z=(v,w)$ in order,
and put
\[
 J(B)(z)=\sum_{\substack{I\subseteq[2m],\ |I|=m\\
                          1\in I,\ m+1\notin I}}
                B(z_I) B(z_{I^c})
\]
for symmetric $m$-linear $B$. Since $g$ interchanges the conditions
$1\in I$ and $m+1\in I$, complementary terms give
\[
 (1+g)K(s,u)=J(A_s+A_u)+J(A_s)+J(A_u).
\]
Both $T_0(s,u,\cdot)+L(c(s,u))$ and $q_h$ are fixed by $g$.
Thus $(1+g)P_h$ gives precisely the terms with $i<l$ in the
quadratic expansion of $J(A_h)$. Since $h_i^2=h_i$ we get
\[
 J(A_h)=R_h+(1+g)D_h\quad (h\in E'),\qquad
 R_h=(1+g)W_h+\sum_i h_i J(A_{e_i}).
\]
In particular $R_h=R_0+R'(h,\cdot)$ is affine in $h$ on all
of $V$. On $E'$ we have
$\pr(R_h)\le\binom{2m-2}{m-1}+2\pr(D_h)=O_k(R)$, since
each summand of $J(A_h)$ is a partition product.

We claim that on a subset $E''\subseteq E'$ of ambient density
$2^{-O_k(R)}$ every $R_h$ has a decomposition into $O_k(R)$
partition products with a common list of $O_k(R)$ possible factors
on at least one side of each product. Indeed
\[
 b(R')\ge \E_h b(R_h)\ge 2^{-O_k(R)}.
\]
For the first inequality average the linear variable $h$ and discard
the sign from $R_0$ on the zero contractions. The second uses
$b(R_h)\ge 2^{-\pr(R_h)}$ on $E'$ and nonnegativity elsewhere.
By \cite{CY} decompose $R'$ into $O_k(R)$ partition products, taking
the side missing $h$ as the fixed factor. Where the other side
consists of $h$ alone, pigeonhole the values of all those linear
functionals simultaneously on $E'$ to obtain $E''$. Fix
$h_0\in E''$. Then $R_h=R_{h_0}+R'(h+h_0,\cdot)$ on $E''$.
The terms with a singleton $h$ side have vanished. Include a
decomposition of $R_{h_0}$ to complete the claim.

\paragraph{Extracting $A_h$.}
Fix $h\in E''$. Use decompositions of $D_h$ and $R_h$ as above.
Collect into $B_1,\ldots,B_b$ the common factors for $R_h$ on the
cut into the two exact halves, viewed as forms on one ordered
$m$-tuple. This list is independent of $h$. Impose their vanishing
on both tuples. In every other cut of $R_h$ and in every cut of
$D_h(v,w)$ and $D_h(w,v)$ other than the exact halves, require the
vanishing of a smaller factor, choosing either on a tie.
Its support meets each half in fewer than $m$ slots. Require also
that $A_h$ vanish on every mixed $m$-subset of the $2m$ slots.
There are $O_k(R)$ conditions.

Only $A_h(v)A_h(w)$ survives from $J(A_h)$, and only the exact
half cuts survive from $(1+g)D_h$. Consequently on these constraints
\[
 A_h(v)A_h(w)+\sum_i\big(C_i(v)C'_i(w)+C'_i(v)C_i(w)\big)=0
\]
for $O_k(R)$ pairs $C_i,C'_i$. Apply Lemma~\ref{lem:halfextract}
to the list starting with $A_h$ followed by these pairs, with
the matrix $[1]$ followed by exchange blocks on the diagonal.
This gives a form $B$ from the common span with
$a(A_h+B)=O_k(R)$. For $m=1$ it gives the exact equality
$A_h=B$. Pigeonhole the at most $2^{O_k(R)}$ possibilities
for $B$, obtaining one $B_*$ on a set of ambient density
at least $2^{-O_k(R)}$. Orthogonality in $h$ gives
\[
 \E_h b(A_h+B_*)
 =\E_v(-1)^{B_*(v)}\one_{\{A(\cdot,v)=0\}}
 \le \Pr_v[A(\cdot,v)=0]=b(A).
\]
The left side is at least $2^{-O_k(R)}$ by the density bound
and nonnegativity of each bias, including in the unary case.
Apply \cite{CY} to $A$ in arity $k\ge2$.
\end{proof}

\section{Proof of the inverse bound}\label{sec:closing}
We close the induction by interleaving a statement about a
prescribed tensor with the statement about arbitrary functions.
The former propagates information in the cube test through a
change of phase.

\begin{thm}[Cube estimate]\label{thm:cubes}
Fix a prime $p$ and $d\ge2$. If $|f|\le1$ and $M$ is a $d$-linear
form satisfying $\test_d(f,M)\ge\eta>0$, then there is a
nonclassical symmetric $d$-linear form $S$ with
\[
                 \pr(M-S)\ll_{p,d}1+\log_p(1/\eta).
\]
\end{thm}

\begin{proof}[Joint proof of Theorems~\ref{main} and~\ref{thm:cubes}]
For the scalar assertion at $s=2$, normalized Fourier transform
and Parseval give
\[
  \delta^4\le\|f\|_{U^2}^4
   =\sum_\xi|\widehat f(\xi)|^4
   \le\max_\xi|\widehat f(\xi)|^2.
\]
A linear phase therefore suffices. Fix $d\ge2$ and assume the
scalar assertion through $s=d$ and the cube estimate for arities
$2,\ldots,d-1$. We first establish the cube estimate at arity $d$,
then the scalar assertion at order $d+1$.

\paragraph{Transposition defects.}
Write $L_\eta=1+\log_p(1/\eta)$ and fix a transposition $\tau$.
Condition on all directions except the two it interchanges.
The remaining average is a parallelogram for a $1$-bounded
function $g$ with a bilinear twist $J(h,l)$ obtained by
contracting $M$ against the fixed directions. Make the invertible
change of variables
\[
        a=x,\qquad b=x+h,\qquad c=2x+h+l.
\]
Its inverse is $x=a,h=b-a,l=c-a-b$. The four vertices are
$a,b,c-b,c-a$. For fixed $c$ the function factors separate
in $a,b$ and
\[
\begin{split}
 J(b-a,c-a-b)
 &= J(a,b)-J(b,a)\\
 &\quad+J(b,c)-J(a,c)+J(a,a)-J(b,b).
\end{split}
\]
Only the first line couples $a,b$. For any bilinear $B$, define
$K_B u(a)=\E_b e_p(-B(a,b))u(b)$ on normalized $\ell^2(V)$.
Writing $U=\{v:B(v,\cdot)=0\}$, orthogonality gives
\[
 (K_B K_B^*u)(a)=\E_{a'}\one_{a-a'\in U}u(a')
               =p^{-\rk(B)}\E_{v\in U}u(a+v).
\]
The last average is an orthogonal projection, so $K_B$ has norm
$p^{-\rk(B)/2}$. The two one-variable factors have norms at most
one. Apply this bound with $B=J-J^{\mathsf T}$, average in $c$
and use Cauchy--Schwarz in the previously fixed directions.
This yields
\[
 \eta^2\le \E_{\rm fixed} p^{-\rk(J-J^{\mathsf T})}
             = b(M-\tau M).
\]
This works also for $p=2$. Rank comparison \cite{CY} and a
factorization into at most $d-1$ transpositions give
$\pr(M-\sigma M)\ll_{p,d}L_\eta$ for every permutation $\sigma$.

\paragraph{Ordinary symmetry and integration.}
Corollary~\ref{scalar-sym} gives ordinary symmetry at rank cost
$O_{p,d}(L_\eta)$ except possibly in characteristic two with
$d=2k\ge4$. In that case write $M=S_0+T_A+E$ as in that
corollary. By Lemma~\ref{strip} the tensor $S_0+T_A$ passes the
cube test at level $2^{-O_d(L_\eta)}$. It is symmetric away
from the first slot and satisfies \eqref{eq:shuffle}.
Theorem~\ref{thm:general-shuffle} uses scalar inversion at order
$d-1$, the cube estimate at arity $d-1$ and
Proposition~\ref{hex:fit} in arity $d-2$. These are available
since the binary case under consideration has $d\ge4$. Hence
$\pr(A)\ll_d L_\eta$. At this point the second assertion
\eqref{small-source} of Corollary~\ref{scalar-sym} is essential.
It supplies a symmetric $S_1$ with
$\pr(T_A-S_1)\ll_d\pr(A)$. Consequently
\[
 \pr(M-(S_0+S_1))\le \pr(E)+\pr(T_A-S_1)\ll_d L_\eta .
\]

In all cases a symmetric tensor within $O_{p,d}(L_\eta)$ of $M$
passes the test at level $p^{-O_{p,d}(L_\eta)}$ by
Lemma~\ref{strip}. Corollary~\ref{cor:strong-compression} applies
using scalar inversion through $d$. The triangle inequality for
partition rank gives Theorem~\ref{thm:cubes} at arity $d$.

\paragraph{A table of derivatives.}
Set $s=d+1$, $j=d-1$ and $L_\delta=1+\log_p(1/\delta)$.
Suppose $\|f\|_{U^s}\ge\delta$. Since
\[
 \|f\|_{U^s}^{2^s}=\E_h\|\Delta_hf\|_{U^d}^{2^d},
\]
the set $H$ on which the summand is at least $\delta^{2^s}/2$
has density at least $\delta^{2^s}/2$. By the scalar induction
hypothesis there are polynomials $Q_h$ of degree at most $j$
for $h\in H$ such that
$|\E_x\Delta_h f(x)e(-Q_h(x))|\ge p^{-O_{p,d}(L_\delta)}$.
Let $T_h=\mathrm d^j Q_h$. By repeated Cauchy--Schwarz,
\[
   \test_j(\Delta_h f,T_h)
    =\|\Delta_h f\,e(-Q_h)\|_{U^j}^{2^j}
    \ge p^{-O_{p,d}(L_\delta)} .
\]
Here $\|u\|_{U^1}=|\E u|$ when $j=1$.

\paragraph{From additive quadruples to one tensor.}
For $z=(z_1,\ldots,z_j)$ put $g_z=\Delta_{z_1}\cdots\Delta_{z_j}f$
and set $w_z(h)=\one_H(h)e_p(-T_h(z))$, extending by zero off $H$.
Use the normalization
$\widehat u(\xi)=\E_x u(x)e_p(-\xi(x))$ for $\xi\in V^*$.
By Fourier inversion and Parseval,
\[
  \E_x\Delta_h g_z(x)
    =\sum_{\xi\in V^*}|\widehat g_z(\xi)|^2e_p(\xi(h)),
  \qquad
  \sum_{\xi\in V^*}|\widehat g_z(\xi)|^2\le1 .
\]
The previous row bound and the density of $H$ imply
\[
\begin{split}
 p^{-O_{p,d}(L_\delta)}
 &\le \E_{h\in V}\one_H(h)\test_j(\Delta_h f,T_h)\\
 &=\E_z\sum_{\xi\in V^*}|\widehat g_z(\xi)|^2
                                  \widehat w_z(-\xi)\\
 &\le \E_z\|\widehat w_z\|_\infty\le \E_z\|w_z\|_{U^2},
\end{split}
\]
where terms off $H$ are taken as zero. The first inequality
after the equality uses the triangle inequality and the
nonnegative real value of the row average. The second follows
from the Fourier fourth moment. Jensen's inequality and
expansion of the fourth moment give
\[
\begin{split}
 p^{-O_{p,d}(L_\delta)}
 &\le \E_z\|w_z\|_{U^2}^4\\
 &=\frac1{|V|^3}\!
 \sum_{\substack{a,u,c,h\in H\\a+u=c+h}}
               b(T_a+T_u-T_c-T_h).
\end{split}
\]
Here the sign in the bias is immaterial. For $j\ge2$, keeping
summands at least half the lower bound gives a proportion
$p^{-O_{p,d}(L_\delta)}$ of all ambient quadruples with
rank error $O_{p,d}(L_\delta)$ by \cite{CY}.
Proposition~\ref{hex:fit} supplies an affine table
$P_0+M(h,\cdot)$ with this rank accuracy on a subset of $H$ of
ambient density at least $p^{-O_{p,d}(L_\delta)}$.
For $j=1$ the bias is the indicator of a zero linear form.
The change of variables
$(a,u,c,h)=(x+t,y,x,y+t)$ parametrizes the additive quadruples
bijectively. The condition on the rows is then
$T_{x+t}-T_x=T_{y+t}-T_y$. Applying
\cite[Theorem~9]{M3} to $h\mapsto T_h$ from $H$ to $V^*$
gives exact agreement with an affine map on a set of the same
density bound. In either case $M$ is $d$-linear because the
linear part of the fit takes values in $j$-linear forms.

For $j\ge2$ use Lemma~\ref{strip} on the retained rows. For
$j=1$ the tests there already agree. All row tests are
nonnegative. For the affine fit defined on all of $V$ this gives
\[
\begin{split}
 p^{-O_{p,d}(L_\delta)}
 &\le \E_h\test_j(\Delta_hf,P_0+M(h,\cdot))\\
 &=\E_z e_p(-P_0(z))\left|
      \E_x g_z(x)e_p(-M(x,z))\right|^2\\
 &\le \E_z\left|\E_x g_z(x)e_p(-M(x,z))\right|^2
       =\test_d(f,M).
\end{split}
\]
Indeed, for fixed $z$, averaging
$\Delta_hg_z(x)e_p(-M(h,z))$ over $x,h$ gives the square
modulus by the change to independent $x,x+h$. The same identity
gives the last equality. The intervening inequality drops the
constant part of the affine fit by taking absolute values.

\paragraph{Integration.}
By the cube estimate just proved, choose a nonclassical symmetric
$S'$ with $\pr(M-S')\ll_{p,d}L_\delta$. Write $S'=\mathrm d^d P$
by \cite[Proposition~3.5]{T}. Another application of
Lemma~\ref{strip} gives
\[
      \|f e(-P)\|_{U^d}^{2^d}=\test_d(f,S')
                          \ge p^{-O_{p,d}(L_\delta)} .
\]
Apply scalar inversion at order $d$ to $f e(-P)$ and add the
resulting polynomial of degree at most $d-1$ to $P$. The sum
has degree at most $d$, and the final correlation is at least
$p^{-C L_\delta}=p^{-C}\delta^C$ for a constant $C=C(p,d)$.
This closes both inductions.
\end{proof}

\appendix
\section{Additive approximation in mean matrix rank}\label{hex:app:mean}
We adapt the contraction and height arguments of \cite[Appendices A--B]{H}.
The symmetry used inside the contraction is imposed afresh on
each input. The output may be rectangular.

\begin{lem}[Approximation in mean rank]\label{hex:matrix}
Let $G$ be a finite $\F$-space and let $P_h(X)$, $h\in G$, be
matrices of a common rectangular size with entries over $\F$
multilinear in $\ell\ge0$ blocks $X_1,\ldots,X_\ell$. The blocks
vary independently over finite-dimensional $\F$-spaces. Write
$\delta P(a,b)=P_a+P_b-P_{a+b}$.
There is a table $L_h$ linear in $h$ and multilinear in $X$ with
\[
 \E_{h,X}\rk(P_h(X)-L_h(X))
 \ll_\ell \E_{a,b,X}\rk\delta P(a,b)(X).
\]
\end{lem}

Throughout the contraction $G$ is a finite $\F$-space and $k$ is any
field containing $\F$. We work over $k$ before returning to polynomials
in the side variables. Matrix rank over $k$ is denoted by $\rk$.
For a tensor in $V\otimes_k V$ the first factor gives the target
of its map $V^*\to V$, and the second gives its row space. If
$\pi_Z$ denotes quotient by a subspace $Z\le V$, applying $\pi_Z$
to the second factor amounts to restricting the domain to the
annihilator of $Z$.
\begin{lem}[Intersection of independent subspaces]\label{hex:meanrankframe}
For independent random subspaces $A,B$ of a finite-dimensional
$k$-space with finite sampling support, put
$R=\mathbb E\dim A+\mathbb E\dim B$. For $0<\lambda<1$ a deterministic
subspace $D$ can be chosen with
\[
 \dim D\ll \lambda^{-1}R,\qquad
 \mathbb E\dim\big((A+D)/D\cap(B+D)/D\big)\ll\lambda R .
\]
If the spaces are conditionally independent given a finite-valued
random variable $c$, the conclusions hold with $D=D_c$ chosen
deterministically for each $c$, with both bounds averaged over $c$.
\end{lem}
\begin{proof}
Take mutually independent copies $A_i,B_i$ with the respective
laws and let $D_j=\sum_{i=1}^j(A_i+B_i)$, with $D_0=0$. For fresh
independent $A,B$ put
\[
 m_j=\E\dim\pi_{D_j} A,\qquad
 e_j=\E\dim(\pi_{D_j}A\cap\pi_{D_j}B).
\]
For fixed $A,B,D_j$, adjoining $B$ reduces the dimension of the image
of $A$ by exactly the intersection dimension. Adjoining a further
independent copy of $A$ can only decrease this dimension. Hence
$e_j\le m_j-m_{j+1}$. For $t=\lceil1/\lambda\rceil$ sample
$j$ uniformly in $\{0,\ldots,t-1\}$ and then $D_j$. Its expected
dimension is at most $tR$, and the expected intersection dimension
for a fresh pair is at most $R/t$. If $R>0$, normalize both
quantities by these bounds and choose one realization of $D_j$
for which their normalized sum is at most two. Here we take the expectation over the fresh pair before
choosing the realization. If $R=0$, take $D=0$. Applying this
argument for each positive-probability value of $c$ with the
corresponding conditional $R_c$, and averaging, proves the last
assertion.

We will also use the weaker consequence
$\E\dim\pi_D(A\cap B)\ll\lambda R$, by the inclusion of the
projected intersection into the intersection of the projections.
Only this weaker consequence is asserted for every enlargement of
$D$, since projecting a fixed space further can only lower its
dimension.
\end{proof}

\begin{lem}[Contraction for a symmetric input]\label{hex:meanrankcontract}
Let $0<\lambda<1$ and let $V$ be a finite-dimensional $k$-space.
Suppose $P_h\in V\otimes_k V$ for $h\in G$ are symmetric under
interchange of the two factors and $P_{-h}=-P_h$.
Put $r=\mathbb E_{a,b}\operatorname{rank}(P_a+P_b+P_{-a-b})$.
There is a table $P^*$ with $P^*_{-h}=-P^*_h$ and
\[
 \mathbb E_h\operatorname{rank}(P_h-P^*_h)\le C\lambda^{-3}r,\qquad
 \mathbb E_{a,b}\operatorname{rank}\delta P^*(a,b)\le C_0\lambda r
\]
for absolute constants $C,C_0$.
\end{lem}
\begin{proof}
If $r=0$ take $P^*=P$. Suppose $r>0$. For independent uniform
$a,b$ set $K(a,b)=P_a+P_b+P_{-a-b}=\delta P(a,b)$.
Take independent uniform $u,a_0$ and put
\[
  F_u(a)=P_{a+u}-P_a,\quad G_u(b)=P_b-P_{b-u},\quad T=F_u(a_0).
\]
We have $F_u(a)-G_u(b)=K(a+u,b-u)-K(a,b)$ and the same identity
with $a_0$ in place of $a$. Each of the four defects has the
original marginal law. By subadditivity, $F_u(a)-G_u(b)$ and
$T-G_u(b)$ each have mean rank at most $2r$. Subtracting these
differences bounds the mean rank of $F_u(a)-T$ by $4r$.
On the common annihilator of the row supports of $F_u(a)-T$ and
$G_u(b)-T$, the maps $K(a,b)$ and $K(a+u,b-u)$ coincide.
Before fixing $u,a_0$, the full images of $K(a,b)$ and $K(a+u,b-u)$
are independent conditional on $c=-a-b$, since the two pairs are
independent uniform representations of $-c$. Their common image
on the indicated annihilator lies in the intersection of those full
images.
Apply the conditional assertion of Lemma~\ref{hex:meanrankframe} with accuracy $\lambda$ to these
images, obtaining $Y_c$ with mean dimension $O(\lambda^{-1}r)$.
Modulo $Y_c$, the mean dimension of the image of their intersection
is $O(\lambda r)$. Select one $u,a_0$ for which the sum of the two
mean row dimensions is $O(r)$ and the mean projected rank on their
common annihilator is $O(\lambda r)$, by normalized averaging.
With those choices fixed, let $R_h$ and $S_h$ be the row spaces
of $F_u(h)-T$ and $G_u(h)-T$, respectively, and put
\[
 U_h=R_h+S_h+Y_h+R_{-h}+S_{-h}+Y_{-h}.
\]
Thus $U_h=U_{-h}$ and $\E_h\dim U_h\le C_1\lambda^{-1}r$.
For a uniform triangle with edge labels $h_1,h_2,h_3$ summing to zero,
write $K=\sum_iP_{h_i}$ and $A_i=U_{h_i}$. For each nonempty
proper $S\subset[3]$ we have
\[
 \mathbb E\operatorname{rank}
   (\pi_{\sum_{i\in S}A_i}\otimes\pi_{\sum_{i\notin S}A_i})K
       \ll\lambda r.
\]
Indeed for $(h_1,h_2,h_3)=(a,b,c)$ and $S=\{3\}$ the displayed
quotient factors through $\pi_{Y_c}\otimes\pi_{R_a+S_b}$.
The latter is the map just estimated on the common annihilator.
Every permutation of the labels has the same law and transposition
supplies the reversed cuts since $K$ is symmetric.

\paragraph{Choosing a correction at one label.}
For $a,b$ independently uniform, set $A=U_a,B=U_b,C=U_{a+b}$ and
$M=(\pi_B\otimes\pi_C)K(a,b)$. Here $U_{a+b}=U_{-a-b}$.
The cut with $A+B$ on the left shows that the projection of the
first factor of $M$ away from $\pi_B A$ has mean rank $O(\lambda r)$.
The cut with $B$ on the left gives the corresponding second-factor
estimate away from $\pi_C A$. Choose any linear projections onto
$\pi_B A$ and $\pi_C A$ in the respective quotients. Applying both
projections to $M$ changes it by rank at most the sum of these two
projected ranks, by telescoping. More explicitly, if $E_B,E_C$
are the two projections then
\[
 M-(E_B\otimes E_C)M=((1-E_B)\otimes 1)M+
                  (E_B\otimes (1-E_C))M.
\]
The complementary projections factor through the corresponding
quotients. Lift the projected tensor using linear sections of
$A\to\pi_B A$ and $A\to\pi_C A$. This gives $J(a,b)\in A\otimes A$
with
\[
   \mathbb E\operatorname{rank}(\pi_B\otimes\pi_C)(K(a,b)-J(a,b))
          \ll\lambda r.
\]
Fix the projections and sections for each pair $(a,b)$. The rank of
$J(a,b)$ is at most $\dim A$.

Take an independent uniform $t$. We compare the two lifts at $a$
using the cocycle identity
\[
 K(a,b)-K(a,t)=K(b,t-b)-K(a+b,t-b).
\]
Put $L=U_b+U_t+U_{t-b}$ and $R'=U_{a+b}+U_{a+t}+U_{t-b}$.
Under $\pi_L\otimes\pi_{R'}$ each term on the right has mean rank
$O(\lambda r)$. For $K(b,t-b)$ use the cut with $U_b+U_t$ on the
left and $U_{t-b}$ on the right. For $K(a+b,t-b)$ use $U_{t-b}$ on
the left and $U_{a+b}+U_{a+t}$ on the right. Both pairs of arguments
are independent and uniform. On the left side the same quotient
factors through $\pi_{U_b}\otimes\pi_{U_{a+b}}$ and through
$\pi_{U_t}\otimes\pi_{U_{a+t}}$, respectively. The two lift
estimates therefore give
\[
 \mathbb E\operatorname{rank}(\pi_L\otimes\pi_{R'})(J(a,b)-J(a,t))
        \ll\lambda r.
\]
Let $H(b,t)=U_b+U_t+U_{t-b}$. Then
$A=U_a$, $L=H(b,t)$ and $R'=H(a+b,a+t)$. Conditional on $a$, the
pair $(b,t)$ is uniform on $G^2$, as is the translated pair
$(a+b,a+t)$. Thus $(A,L)$ and $(A,R')$ have the same product law.
All three spaces have mean dimension $O(\lambda^{-1}r)$.
Use Lemma~\ref{hex:meanrankframe} once on $(A,L)$ at accuracy $\lambda^2$.
This gives the fixed space $D$ used throughout the rest of the proof.
It has dimension $O(\lambda^{-3}r)$. Writing bars for images in
$\bar V=V/D$, its two properties used below are
\[
 \mathbb E\dim(\bar A\cap\bar L)=\mathbb E\dim(\bar A\cap\bar R')
       \ll\lambda r,\qquad
 \mathbb E\dim(\bar U_a\cap\bar U_b)\ll\lambda r .
\]
The second estimate follows from $U_b\subseteq L$.
For $M_0\in A\otimes A$ project $\overline M_0$ further by $\bar L$
and $\bar R'$ on the two factors. Its rank then does not exceed
$\operatorname{rank}(\pi_L\otimes\pi_{R'})M_0$, and the two kernels
on its supporting space $\bar A$ have dimensions
$\dim(\bar A\cap\bar L)$ and $\dim(\bar A\cap\bar R')$.
Projection on each factor can decrease rank by at most its
kernel dimension on the supporting space. Thus
\[
 \rk\overline M_0\le
 \rk\big((\pi_L\otimes\pi_{R'})M_0\big)
   +\dim(\bar A\cap\bar L)+\dim(\bar A\cap\bar R').
\]
Applying this to $M_0=J(a,b)-J(a,t)$ gives
$\mathbb E\operatorname{rank}(\overline{J(a,b)}-\overline{J(a,t)})\ll\lambda r$.

\paragraph{Recovering the triangle defect.}
Put $B_t(h)=\overline{J(h,t)}\in\bar U_h\otimes\bar U_h$.
For $(h_1,h_2,h_3)=(a,b,-a-b)$, the original lift estimate
and the bound on $\overline{J(a,b)}-B_t(a)$ give
\[
 \mathbb E\operatorname{rank}(\pi_{\bar A_2}\otimes\pi_{\bar A_3})
       (\bar K-B_t(h_1))\ll\lambda r .
\]
Conditional on $t$ the triple of labels is uniform on
$h_1+h_2+h_3=0$, a law invariant under every permutation.
Thus the same estimate, still averaged over $t$, holds with
$(1,2,3)$ replaced by any ordering $(i,j,k)$. In each ordering
the two other terms $B_t(h_j),B_t(h_k)$ vanish in that quotient.
Consequently $E=\bar K-\sum_i B_t(h_i)$ satisfies, for every $j\ne k$,
\[
  \mathbb E\operatorname{rank}(\pi_{\bar A_j}\otimes\pi_{\bar A_k})E
       \ll\lambda r.
\]
Each pair of edge labels is independent and uniform. Thus
$\mathbb E\dim(\bar A_i\cap\bar A_j)\ll\lambda r$ for $i\ne j$ by
the second property of $D$. For any map $T_0$ and subspaces $B,C$
of its target,
\[
 \operatorname{rank}T_0\le \operatorname{rank}\pi_BT_0+
   \operatorname{rank}\pi_CT_0+\dim(B\cap C).
\]
Indeed the quotient by $B\cap C$ embeds in the direct sum of the
two quotients. Put $r_{jk}=\rk((\pi_{\bar A_j}\otimes
\pi_{\bar A_k})E)$ and $s_{jk}=\dim(\bar A_j\cap\bar A_k)$.
Apply the inequality to $E$ viewed as a map into its first factor
with $B=\bar A_1$, $C=\bar A_2$. For $j=1,2$ apply it again to
$(\pi_{\bar A_j}\otimes 1)E$ as a map into its second factor,
using the two spaces with indices other than $j$. This gives the
pointwise estimate
\[
 \rk E\le r_{12}+r_{13}+r_{21}+r_{23}+s_{12}+s_{13}+s_{23}.
\]
Taking expectations gives $\E\rk E\ll\lambda r$ without any
independence assumption on $E$ and its supporting spaces.
In other words,
\[
 \mathbb E_{h_1,h_2,t}\operatorname{rank}
     \textstyle\sum_i(\bar P_{h_i}-B_t(h_i))\ll\lambda r .
\]
Here $t$ is independent of the base triangle. Select one $t$ by
averaging, and use a linear section $\sigma:V/D\to V$ to define
$F_h=(\sigma\otimes\sigma)(\bar P_h-B_t(h))$.
The triple sum has the same bound after lifting. For
$E_0=\sigma\pi_D$ the difference
$P_h-(E_0\otimes E_0)P_h$ has rank at most $2\dim D$ by
telescoping, and $B_t(h)$ has rank at most $\dim U_h$. Hence
\[
 \mathbb E_h\operatorname{rank}(P_h-F_h)
  \le 2\dim D+\mathbb E\dim U_h\ll\lambda^{-3}r .
\]
For $p=2$ take $P^*_h=F_h$. Every table has $F_{-h}=-F_h$
and the triangle sum is the additive defect. For odd $p$ take
$P^*_h=(F_h-F_{-h})/2$. The mean distance to $P$ increases by
at most a factor two and the additive defect becomes half the
difference of the sums for the two opposite triangles.
There is no need to symmetrize the output.
All the rank inequalities have absolute constants. The second
application of Lemma~\ref{hex:meanrankframe} uses accuracy $\lambda^2$
for spaces of mean dimension $O(\lambda^{-1}r)$. The resulting
coefficient of $\lambda r$ is absolute.

\end{proof}

\subsection{Heights and return to the base field}
Write $X=(X_1,\ldots,X_\ell)$ for the blocks, $k=\F(X)$ and
$r(M)$ for rank over $k$.

\begin{lem}\label{hex:pencilrankcompare}
Let $K$ be any extension of $\F$, and let $M$ have homogeneous
linear polynomial entries in one block of indeterminates over $K$.
With $r(M)$ denoting rank over the rational function field of that
block and $x$ sampled uniformly from its base-field points, we have
\[
  (1-1/p)r(M)\le \mathbb E_x\operatorname{rank} M(x)\le r(M).
\]
\end{lem}
\begin{proof}
The upper bound follows by specializing the identities asserting
that all larger minors vanish. If $r(M)=0$ this suffices.
Otherwise choose a nonzero minor $g$ of order $s=r(M)$. Its degree is at most
$s$. At any $x$ its multiplicity is at least $s-\operatorname{rank}M(x)$,
by constant row and column reduction at $x$.

The multiplicity at a point is the least degree of a nonzero term in the Taylor expansion there. A nonzero polynomial of
degree $D$ over a field containing $\mathbb F_q$ has mean multiplicity
at most $D/q$ on $\mathbb F_q^n$. Indeed, let its degree in the last
variable be $j$. At a point in the remaining variables choose a
nonzero Taylor coefficient of the leading coefficient at order equal
to its multiplicity $u$. The corresponding Taylor coefficient of the
full polynomial has univariate degree $j$. Its root multiplicity plus
$u$ bounds the original multiplicity. Average first in the last
variable and apply induction to the leading coefficient, of degree
at most $D-j$. The univariate base case counts roots with
multiplicities. Applying this with $q=p$ to $g$ gives
$s-\E_x\rk M(x)\le s/p$.
\end{proof}

\paragraph{A height for subspaces and matrices.}
For a subspace $B$ over $k=\F(X)$ take a matrix with columns a
basis of $B$ and list its maximal minors. A basis change scales
this list by a common nonzero scalar in $k$. Clear denominators
and divide by the polynomial gcd. The resulting primitive
Pl\"ucker coordinates are polynomials, unique up to a common
nonzero constant. Let $H(B)$ be their greatest total degree,
using the single coordinate $1$ for the zero space. For a
rational matrix $M$ put $H(M)=H(\operatorname{graph}M)$, where
$\operatorname{graph}M=\{(v,Mv)\}$. The column matrix
$\binom{1}{M}$, with the identity in its upper block, gives as
coordinates all minors of $M$, up to signs and zeros. This
includes the empty minor $1$. In particular
\[
 H(M)\le\ell\,r(M)
 \quad\text{if the entries of $M$ are polynomials of total degree at most $\ell$.}
\]
Indeed the graph coordinates in this case are already primitive
and only minors of size at most $r(M)$ can be nonzero.
A coordinate complement to a subspace is a complementary space
spanned by a subset of the coordinate vectors. Such a complement
exists by extending a basis with coordinate vectors. Although its
choice depends on the subspace, its height is zero.

\begin{lem}\label{hex:pencilrankheight}
Suppose the input matrices $P_h$ of Lemma~\ref{hex:meanrankcontract} have
entries multilinear in the $\ell\ge1$ blocks of $X$. With
$r_0=\mathbb E r(\delta P)$ the output $Q=P^*$ may be chosen so that
\[
 \mathbb E r(\delta Q)\le C_0\lambda r_0,\qquad
 \mathbb E \big[r(P-Q)+H(P-Q)\big]+\mathbb E H(\delta Q)
          \le F(\lambda)r_0 .
\]
Here $C_0$ is absolute, with an absolute enlargement allowed in
Lemma~\ref{hex:meanrankcontract}, and $F(\lambda)\ll_\ell\lambda^{-3}$.
\end{lem}
\begin{proof}
If $r_0=0$ take $Q=P$. Otherwise use the construction of
Lemma~\ref{hex:meanrankcontract}. In the height estimates all
implicit constants may depend on $\ell$. A constant linear map
below has its coefficients in the ground field, independently of
the indeterminates.

Orthogonal complements permute the signed Pl\"ucker coordinates.
Intersecting with constant hyperplanes does not raise height. Keep
a maximal independent set of the restrictions of their covectors and
contract the Pl\"ucker vector by them. Exterior multiplication gives
$H(A\oplus B)\le H(A)+H(B)$ for disjoint spaces. For an arbitrary
sum choose a coordinate complement $J$ to $A\cap B$ and use
$A+B=A\oplus(B\cap J)$. Duality then gives the same bound for
$A\cap B$. Taking a constant linear image does not increase height,
as one first takes a coordinate complement to the intersection with
the kernel, restricting the source subspace to this complement
and applying the exterior power of the constant map there.
For a sum of matrices start with the direct sum of their graphs,
impose equality of the two inputs and add the outputs. For a
composition instead equate the intermediate output and input and
project to the first input and final output. Transposition preserves
the list of minors. Hence
\[
 H(M+N),\ H(MN)\le H(M)+H(N),\qquad H(M^\top)=H(M).
\]
The row and column spaces of $M$ have height at most $H(M)$.

For a matrix $P$ with polynomial entries of total degree at most
$\ell$ and a rational matrix $N$ of rank $b$ we need the following
sharper estimates, each when the corresponding product is defined.
\[
                     H(PN),H(NP)\le 2H(N)+\ell b.
\]
Split the graph of $N$ into $\{(v,0):v\in\ker N\}$ and its
restriction to a coordinate complement to $\ker N$ in the input.
Each part is obtained by constant linear equations and so has
height at most $H(N)$.
On the second, of dimension $b$, apply $(v,w)\mapsto(v,Pw)$.
The entries of its $b$th exterior power have degree at most $\ell b$.
Adding back the kernel proves the bound for $PN$, and transposing
proves it for $NP$.

\paragraph{Bounds for the choices in the contraction.}
The defects $K(a,b)$ and the two differences
$F_u(a)-T,G_u(b)-T$ in Lemma~\ref{hex:meanrankcontract} are
polynomial matrices of degree at most $\ell$ of mean rank $O(r_0)$,
so their mean heights are $O_\ell(r_0)$. For a sum of $j$ sampled
spaces its expected height is at most the sum of the expected
heights. In the construction of Lemma~\ref{hex:meanrankframe},
with accuracy $\alpha$, if $\E H(A)+\E H(B)=H_0$, the expected
height of the random $D_j$ there is at most
$\lceil1/\alpha\rceil H_0$. Include this third quantity in the
normalized sum in that proof. Zero expectations can be omitted,
since the corresponding quantities vanish almost surely. The
selected space then meets all three bounds with absolute factors.
For the conditional selection do this for each conditioning value
before averaging.

The first selection, at accuracy $\lambda$, thus gives $Y_c$ of
mean height $O_\ell(\lambda^{-1}r_0)$. When fixing $u,a_0$ the two
row-space heights are already bounded by $\ell$ times their
corresponding ranks. It follows that the spaces $U_h$ have mean
height $O_\ell(\lambda^{-1}r_0)$. The second selection, at accuracy
$\lambda^2$ with $L$ a sum of three such spaces, gives
$H(D)=O_\ell(\lambda^{-3}r_0)$ at the stated dimension cost.

For a quotient by a space $B$ choose a coordinate complement $C_B$.
The projection onto it along $B$ has graph $(B,0)+(C_B)_{\mathrm{diag}}$
of height at most $H(B)$. The image of $A$ is represented by
$I_B=(A+B)\cap C_B$, of height at most $H(A)+H(B)$.
For each triangular lift, take a coordinate complement $J$ to
$A\cap B$. The section $I_B\to A\cap J$ has graph
\[
      \{(b,a)\in C_B\oplus(A\cap J):a-b\in B\}.
\]
Indeed $A=(A\cap B)\oplus(A\cap J)$, so the second coordinate is
uniquely determined by the first, whose domain is $I_B$.
For the height bound intersect $C_B\oplus(A\cap J)\oplus B$
with the constant equation $a-b=z$ on triples $(b,a,z)$ and project
to $(b,a)$. Thus this graph has height at most $H(A)+H(B)$.
Extend this section by zero on
a coordinate complement to $I_B$ in $C_B$. Do the same for the
other tensor factor. The lift $J(a,b)$ obtained by applying these
sections and the quotient projections to the triangle defect $K$
has height $O(H(K)+H(A)+H(B)+H(C))$. Projecting both factors along
the fixed $D$ costs at most $2H(D)$. With the coordinate section
of $V/D$, the resulting lift of $B_t(h)$ thus has mean height
$O(\lambda^{-3}r_0)$ over $h,t$. Select $t$ preserving this bound
and the mean rank bound for the corrected triangle sums together.

The final correction involves the high-rank input $P_h$ through
$P_h-E P_hE^\top$, where $E$ is projection along $D$ onto a
coordinate complement. Put $\Pi=1-E$. We have $\rk\Pi=\dim D$
and $H(\Pi)\le H(D)$. Now
\[
 P_h-E P_h E^\top=\Pi P_h + E(P_h\Pi^\top).
\]
Both $\Pi P_h$ and $P_h\Pi^\top$ have height at most
$2H(D)+\ell\dim D$ by the sharper product bound. Multiplying the
latter by $E$ increases its height by at most $H(D)$. The other pieces of
the correction are the triangular lifts just bounded. At odd primes
the final odd projection uses the two corrections at $h,-h$.
At $p=2$ no projection is made. Finally $\delta Q$ is the sum of
$\delta P$ and three signed corrections. All three labels are
uniform, so the same height estimate in mean holds for $\delta Q$.
Together with Lemma~\ref{hex:meanrankcontract} this proves the
claim. The extra selections used an absolute number of normalized
quantities, keeping the constant in the rank contraction absolute.
\end{proof}

\begin{lem}[Rank of a constant coefficient]\label{hex:constantpivot}
Let $B(t)$ be a rectangular matrix over $K(t)$ for a field $K$, and let
$r$ be its rank over $K(t)$. Let $L$ be the largest pole order at $t=0$
among its minors, counting the pole order of a regular minor as zero
and including the empty minor $1$. Then
\[
             \operatorname{rank}_K [t^0]B(t)\le r+L .
\]
Here $[t^0]$ takes the constant Laurent coefficient of each entry.
\end{lem}
\begin{proof}
For example, $t^{-1}(1,t)^\top(t,1)$ has rank one, but its constant
coefficient is the two-by-two identity. A pole of order one can thus
contribute one extra rank. We bound the total contribution by following
the pivots of Gaussian elimination.

Whenever some entry has a pole, move an entry $a$ of largest pole
order $k>0$ to the upper left by row and column permutations. Split off
the pivot by the identity
\[
 \begin{pmatrix}a&b\\ c&D\end{pmatrix}
  =a\binom{1}{c/a}\begin{pmatrix}1&b/a\end{pmatrix}
       +\begin{pmatrix}0&0\\0&D-cb/a\end{pmatrix}.
\]
Every entry of $c/a$ and $b/a$ is regular at zero by the choice of $a$.
Absorbing the regular scalar $t^k a$ into the first vector writes
the first summand as $t^{-k}v(t)w(t)^\top$ with both vectors regular.
Its constant coefficient is $\sum_{i=0}^{k}v_iw_{k-i}^\top$, where
subscripts denote Taylor coefficients. Its rank is at most $k+1$.
The remaining block has rational rank one less.

Continue in that block until every entry is regular. If the successive
pivot orders are $k_1,\ldots,k_m$, the selected rows and columns give
an $m$-by-$m$ minor of the original matrix. Order them by pivot time.
Elimination on this square submatrix produces exactly the same pivots.
The update of a retained entry uses only that entry, the pivot, and the
two entries in its pivot row and column. Its determinant is therefore
the product of the pivots, up to sign. This single minor has pole
order $\sum_i k_i$, so $\sum_i k_i\le L$.

The final regular block has rational rank $r-m$. Its value at zero
has rank at most $r-m$, since every larger minor vanishes identically.
Reinsert the split-off terms in their original row and column positions
and use rank subadditivity on constant coefficients. The bound is
$(r-m)+\sum_i(k_i+1)\le r+L$, including when there were no pivots.
\end{proof}

\begin{lem}\label{hex:pencilrankreturn}
Suppose $\ell\ge1$ and $q=p^m$ with $m\ge1$. Given a finite
list of rational matrices $M$ over $k$ of the same size, there
is a random $\F$-linear operation $\Phi$ on their $\F$-span.
The outputs have polynomial entries over $\F$, multilinear in
$\ell$ fresh blocks $Y$ of the same sizes as $X$. The operation
fixes multilinear polynomial inputs up to renaming. For each
matrix on the list,
\[
 \E r(\Phi M)\le 2^\ell m\big(r(M)+2H(M)/(q-1)\big),
\]
where rank on the left is over $\F(Y)$.
\end{lem}
\begin{proof}
We first isolate the part of degree one in each block by mixed
differentiation. We then evaluate its rational coefficients by
the same Laurent series substitution for every matrix on the list.

\paragraph{Differentiation.}
Differentiate once in each block $X_i$ along a new direction $Y_i$.
The mixed derivative $S(X,Y)$ is multilinear in the $Y_i$ with
rational coefficients in $X$. Each differentiation at most doubles
rational rank and graph height. To see this, for an intermediate
matrix $M'$ form the difference quotient
\[
 \frac{M'(\ldots,X_i+uY_i,\ldots)-M'(\ldots,X_i,\ldots)}{u}.
\]
Regard $u$ as a parameter in the coefficient field $\F(u)$ and
measure total degree in $X,Y$. The substitution is linear in
these indeterminates and multiplication by $u^{-1}$ has height
zero. The asserted bounds for this quotient follow from
subadditivity of rank and the graph height inequalities.

Each entry of the quotient is regular at $u=0$ over $\F(X,Y)$.
Specialization cannot increase the rank, by considering vanishing
minors. For height choose polynomial graph coordinates in $X,Y$
over $\F(u)$ and multiply the entire list by a power of $u$ so
that all scalar coefficients are regular at zero and at least one
is a unit there. The coordinate of the empty minor cannot specialize
to the zero polynomial, since the other coordinates are products
of this one with minors regular at $u=0$. The specialization
therefore represents the graph of the derivative. Dividing by any
new common polynomial factor can only decrease the degree. Thus
$r(S)\le 2^\ell r(M)$ and $H(S)\le 2^\ell H(M)$.

\paragraph{Finite random evaluation.}
We use finite random polynomials to evaluate the rational coefficients.
Let $n$ be the total number of scalar coordinates in $X$. For $N\ge1$ choose $a_0,\ldots,a_{N-1}$ independently and uniformly
in $\mathbb F_q^n$ and put $A(t)=\sum_{j<N}a_jt^j$. For any nonzero
polynomial $g$ of degree $D$ in $X$, with coefficients in a field
containing $\mathbb F_q$, one has
\[
 \mathbb E\min\{N,\operatorname{ord}_{t=0}g(A(t))\}\le D/(q-1),
 \tag{**}
\]
where the order of zero is infinite. To see this, initially keep
the remaining coefficients formal. After the first $i$ digits,
substitute $X=a_0+\cdots+a_{i-1}t^{i-1}+t^i Z$ in $g$ and remove
the common power of $t$ from its coefficients in $Z$. Suppose the
reduction at $t=0$ has degree $D_i$, with $D_0=D$. On substituting
$Z=a_i+tZ'$ the additional common order $j_i$ is at most the
multiplicity of that reduction at $a_i$. Its lowest nonzero homogeneous
Taylor term survives in the coefficient of the corresponding monomial,
regardless of terms originally divisible by $t$. The new reduction
has degree at most $j_i$, since a monomial of degree $b$ in $Z'$
carries a factor $t^b$. By the grid multiplicity bound,
$\mathbb E[j_i\mid a_0,\ldots,a_{i-1}]\le D_i/q$.
Since $D_{i+1}\le j_i$, induction gives $\E j_i\le D/q^{i+1}$.
Thus the expected total order removed in $N$ steps is at most
$\sum_{i=1}^N D/q^i$. Modulo $t^N$ the final substitution is
independent of $Z$. In particular
$\min(N,\operatorname{ord}_t g(A(t)))=\min(N,\sum_{i=0}^{N-1}j_i)$,
since $g(A(t)+t^N Z)\equiv g(A(t))\pmod{t^N}$. This proves $(**)$.

For each $M$ include in a finite list the denominators in $X$ of the
coefficients of $S(X,Y)$, and the coordinate $g_M(X,Y)$ of its empty
minor in its primitive graph vector. The latter is a common denominator
for all minors of $S$, of degree at most $H(S)$. Choose $N$ greater
than twice the sum of the $X$-degrees in this finite list divided by
$q-1$, and at least one. Apply $(**)$ with $Y$ formal. For a
listed polynomial of $X$-degree $D$, the probability that its order
is at least $N$ is bounded by $D/(N(q-1))$. By a union bound, with
probability at least $1/2$ all the listed polynomials have order
less than $N$. Condition on this single event for the entire list. Each $S(A(t),Y)$
is now a matrix of rational functions over $\mathbb F_q(Y)(t)$ and
\[
   \mathbb E\operatorname{ord}_{t=0}g_M(A(t),Y)
             \le 2H(S)/(q-1).
\]

Let $S_0(Y)$ denote the constant coefficient at $t=0$ of
$S(A(t),Y)$. This requires only division of univariate polynomials
to finite order. Since the denominators of the coefficients of all monomials in $Y$
are nonzero, $S_0$ is multilinear in the blocks of $Y$ over $\mathbb F_q$. Apply Lemma~\ref{hex:constantpivot} over $K=\mathbb F_q(Y)$ to
$B(t)=S(A(t),Y)$. Its rational rank is at most $r(S)$ because all
larger minors were identically zero before the substitution. Moreover,
$g_M(A(t),Y)$ is nonzero on the retained event and clears the
denominators of all minors of $B(t)$. Its order at zero therefore
bounds the pole order of every minor. The lemma and the preceding
expectation bound give
\[
 \mathbb E\operatorname{rank}_{\mathbb F_q(Y)}S_0
       \le r(S)+\mathbb E\operatorname{ord}_{t=0}g_M(A(t),Y)
       \le r(S)+2H(S)/(q-1).
\]

\paragraph{One common map.}
Choose an $\F$-basis of $\mathbb F_q$ containing $1$ and let
$L\colon\mathbb F_q\to\F$ be the coordinate of $1$. Apply $L$
coefficientwise to $S_0$. This multiplies rank by at most $m$.
Indeed the basis also serves for $\mathbb F_q(Y)$ over $\F(Y)$.
Extend $L$ by $\F(Y)$-linearity. For a rank-one summand $vw^\top$
over $\mathbb F_q(Y)$, write $v=\sum_{i=1}^m \alpha_i v_i$ on
this basis with $v_i$ over $\F(Y)$. Its projection is
$\sum_i v_i L(\alpha_i w)^\top$ of rank at most $m$.

The same choices define $\Phi$ on the entire $\F$-span. Any
base-linear relation among the inputs is preserved by differentiation,
then by the common substitution, since the finitely many denominators
are simultaneously nonzero. Laurent coefficient extraction and field
projection are base-linear as well. This proves well-definedness
independently of an expression in the listed matrices. For a
multilinear polynomial input the mixed derivative is $M(Y)$,
so evaluation, extraction and projection return $M(Y)$ unchanged.
Combining the estimates proves the assertion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{hex:matrix}]
Use rational rank in the side variables when $\ell\ge1$ and
ordinary rank over $\F$ when $\ell=0$. For a rectangular table $M$
write $\rho(M)=\E_{a,b}r(\delta M(a,b))$ and
$d(M,N)=\E_h r(M_h-N_h)$. We will approximate the input $P$ by
a linear table at distance $O_\ell(\rho(P))$.

\paragraph{Oddness and symmetric embedding.}
At odd primes the identity
\[
 P_h+P_{-h}=\delta P(h,z)+\delta P(-h,h+z)
\]
and the uniformity of both pairs for independent uniform $h,z$
show that the odd part $M_h=(P_h-P_{-h})/2$ satisfies
$d(P,M)\le2\rho(P)$. Also
$\delta M(a,b)=(\delta P(a,b)-\delta P(-a,-b))/2$ gives
$\rho(M)\le2\rho(P)$. For $p=2$ take $M=P$.

Starting with an odd table $M$ with $\rho=\rho(M)>0$, embed its
entries as symmetric matrices
\[
  \begin{pmatrix}0&M_h\\M_h^\top&0\end{pmatrix}.
\]
This doubles defect ranks since the two off-diagonal blocks have
disjoint target spaces and depend on disjoint input spaces. Apply
Lemma~\ref{hex:meanrankcontract}, using the choices in
Lemma~\ref{hex:pencilrankheight} when $\ell\ge1$. Take the upper
right block $Q_h$ of the output. This preserves oddness and cannot
increase rank or height, being precomposition and postcomposition
by constant maps. We obtain
$\rho(Q)\le 2C_0\lambda\rho$, $d(M,Q)\le 2C\lambda^{-3}\rho$,
and for $\ell\ge1$,
\[
 \E_h H(M_h-Q_h)+\E_{a,b}H(\delta Q(a,b))
              \le 2F(\lambda)\rho .
\]
If $\ell=0$, choose a fixed $\lambda$ with $2C_0\lambda\le1/2$.
The next table is $Q$.

\paragraph{Returning to polynomial entries.}
For $\ell\ge1$ apply Lemma~\ref{hex:pencilrankreturn} simultaneously
to the finite list of all $M_h,Q_h,M_h-Q_h,\delta Q(a,b)$.
Rename the new variables back to $X$ and put $N_h=\Phi Q_h$.
The same linear operation fixes $M_h$, preserves oddness, and maps
all the displayed differences and defects to the corresponding
ones for $M,N$. Consequently
\[
 \begin{aligned}
  \E_\Phi \rho(N)&\le
   2^{\ell+1}m\left(C_0\lambda+
               \frac{2F(\lambda)}{p^m-1}\right)\rho,\\
  \E_\Phi d(M,N)&\ll_\ell m\lambda^{-3}\rho .
 \end{aligned}
\]
For each $\lambda$ take the least $m\ge1$ such that
$2^m-1\ge 2F(\lambda)/\lambda$. Then
$m=O_\ell(1+\log(1/\lambda))$ and the fraction above is bounded
by $\lambda$ uniformly in $p$. Since $m\lambda\to0$ as
$\lambda\to0$, fix $\lambda$ depending only on $\ell$ so that the
first expectation is at most $\rho/8$. The event
$\rho(N)>\rho/2$ has probability at most $1/4$. The distance exceeds
four times its expectation with probability at most $1/4$, also
when that expectation is zero. Thus a choice exists with
$\rho(N)\le\rho/2$ and $d(M,N)=O_\ell(\rho)$.

\paragraph{Termination.}
Embed the current rectangular table afresh at every step, stopping
as soon as its mean defect rank is below $|G|^{-2}$. This also
covers zero initial defect. Integrality of the sum over $|G|^2$
pairs then implies exact additivity. The result $L$ is linear in
$h$ over the prime field and multilinear in the side blocks.
Subadditivity and the geometric series give
$d(P,L)\ll_\ell\rho(P)$, including the initial odd correction.

Finally, for a multilinear polynomial matrix $M(X)$ specialize the
blocks one at a time. With the remaining blocks formal,
Lemma~\ref{hex:pencilrankcompare} applies over their rational
function field. Iterated conditioning gives
\[
  (1-1/p)^\ell r(M)\le\E_X \rk M(X)\le r(M).
\]
Use the upper bound for the final change and the lower bound for
the initial defects. Since $(1-1/p)^{-\ell}\le2^\ell$, this
gives the asserted numerical estimate.
\end{proof}

\section*{AI use declaration}
\phantomsection\addcontentsline{toc}{section}{AI use declaration}
OpenAI ChatGPT and Codex, working under the author's direction,
generated the proposed arguments and drafted the manuscript.
Their mathematical contributions include the modifications of the
tensor induction and affine fitting in
Sections~\ref{hex:section}--\ref{sec:fit} and
Appendix~\ref{hex:app:mean}, the filtration and the computation
of its successive differentials in
Sections~\ref{sec:sym}--\ref{sec:close-sym}, the repeated-direction
and rectangle arguments in Sections~\ref{sec:compression}
and~\ref{sec:central}, and their assembly in
Section~\ref{sec:closing}. They also generated and ran finite
checks of selected identities. Additional AI sessions reviewed
the arguments and proposed revisions, including the treatment
of simultaneous families and the direct counting argument in
Lemma~\ref{lem:carry}. A separate Lean project verifies
selected lemmas and a conditional reduction. The two structural
inputs to that reduction are unproved in Lean. Neither the
computations nor the partial formalization is used as a premise
in the proposed proof.

\medskip
\noindent\textit{Attribution.}
Sections~\ref{hex:section}--\ref{sec:fit} and
Appendix~\ref{hex:app:mean} reproduce and adapt substantial portions
of Anonymous \cite{H} under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International license}. The changes include the
matrix compressions, the treatment of polar coefficients on
distinct blocks, and the use of rectangular matrices. The extension
to small characteristic is proposed here. The cited work concerns
the high-characteristic range.

\begingroup
\small
\phantomsection
\endgroup
\end{document}